\documentclass[leqno]{article}

\usepackage[english]{babel}
\usepackage[utf8]{inputenc}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{enumerate}
\usepackage{vmargin}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=blue,pagebackref=true]{hyperref}%
\setmarginsrb{3cm}{3cm}{3.5cm}{3cm}{0cm}{0cm}{1.5cm}{3cm}

\newcommand{\Cbb}{\ensuremath{\mathbb{C}}}

\newcommand{\Z}{\ensuremath{\mathbb{Z}}}
\newcommand{\R}{\ensuremath{\mathbb{R}}}
\let\L\relax 
\newcommand{\L}{\mathrm{L}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\cb}{\mathrm{cb}}
\newcommand{\diag}{\mathrm{diag}} 
\newcommand{\sgn}{\mathrm{sgn}}
\newcommand{\flip}{\mathrm{flip}}
\let\cal\relax
\newcommand{\cal}{\mathcal}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\renewcommand{\leq}{\ensuremath{\leqslant}}
\renewcommand{\geq}{\ensuremath{\geqslant}}
\newcommand{\qed}{\hfill \vrule height6pt  width6pt depth0pt}
\newcommand{\bnorm}[1]{ \big\| #1  \big\|}
\newcommand{\norm}[1]{\left\Vert#1\right\Vert}
\newcommand{\co}{\colon}
\newcommand{\ot}{\otimes}
\newcommand{\ovl}{\overline}
\let\i\relax 
\newcommand{\i}{\mathrm{i}}
\newcommand{\ov}{\overset}
\newcommand{\sa}{\mathrm{sa}}
\newcommand{\epsi}{\varepsilon}
\renewcommand{\d}{\mathop{}\mathopen{}\mathrm{d}} 
\newcommand{\e}{\mathrm{e}} 
\DeclareMathOperator{\Tr}{Tr} 
\DeclareMathOperator{\Ad}{Ad} 
\let\ker\relax 
\DeclareMathOperator{\ker}{Ker} 
\let\Re\relax 
\DeclareMathOperator{\Re}{Re} 
\DeclareMathOperator{\supp}{supp} 
\DeclareMathOperator{\Span}{span} 
\newcommand{\E}{\mathbb{E}} 
\newtheorem{thm}{Theorem}[section]

\newtheorem{prop}[thm]{Proposition}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{remark}[thm]{Remark}
\newtheorem{example}[thm]{Example}

\newenvironment{proof}[1][]{\noindent {\it Proof #1} : }{\hbox{~}\qed
\smallskip
}

\usepackage{tocloft}
\numberwithin{equation}{section}
\usepackage[nottoc,notlot,notlof]{tocbibind}

\let\OLDthebibliography\thebibliography
\renewcommand\thebibliography[1]{
  \OLDthebibliography{#1}
  \setlength{\parskip}{0pt}
  \setlength{\itemsep}{0pt plus 0.3ex}
}

\allowdisplaybreaks[2]
\begin{document}
\selectlanguage{english}
\title{\bfseries{Rotated Bellman functions and optimal-angle multipliers on Schatten classes}}
\date{}
\author{\bfseries{C\'edric Arhancet and Christoph Kriegler}}%
\maketitle


\begin{abstract}
We construct a family of trace Bellman functions on pairs of conjugate Schatten classes. The correction term is an integral over a scale parameter, and a positive moment matrix controls the mixed terms arising from noncommuting spectral subspaces. We deduce a bilinear embedding in complex time with a loss of one inverse power of the angular margin. For any $1 < r < \infty$ with $r \neq 2$, this yields a completely bounded holomorphic H\"ormander multiplier estimate of order $J > \frac{3}{2}$ at the angle $\arcsin|1-\frac{2}{r}|$ for trace-symmetric quantum Markov semigroups on matrix algebras. The constants are independent of the dimension and of the semigroup. Tensor powers of a two-point channel show that no smaller angle admits a uniform estimate. We also obtain a time-dependent estimate, an estimate for Schur multipliers and an approximation principle for semifinite von Neumann algebras.
\end{abstract}


\makeatletter
 \renewcommand{\@makefntext}[1]{#1}
 \makeatother
 \begin{NoHyper}
 \end{NoHyper}

{
  \hypersetup{linkcolor=blue}
 \tableofcontents
}

\section{Introduction}
\label{sec:Introduction}

The theorem of Carbonaro and Dragi\v{c}evi\'c \cite{CD17} on symmetric contraction semigroups relates the optimal angle of a holomorphic multiplier theorem to the convexity of a scalar Bellman function along pairs of oppositely rotated directions. For a symmetric contraction semigroup on a space $\L^p(\Omega)$, this angle is $\arcsin|1-\frac{2}{p}|$. In this paper, we consider the corresponding problem for Schatten classes and quantum Markov semigroups on matrix algebras, with constants independent of the dimension and with completely bounded norms. For background on noncommutative functional calculi and on the analyticity angle of noncommutative diffusion semigroups, we refer to \cite{JMX06} and \cite{Kri11}.

Even in finite dimensions, there is a difficulty with the passage from scalars to matrices. An entrywise construction depends on a choice of basis, whereas the transfer to a quantum Markov map uses invariance under simultaneous unitary conjugation. Replacing the scalar variables by their singular values inside a trace preserves the relevant symmetries. It also introduces products of spectral projections of two matrices which need not commute. The order of these factors is essential in the second variation, and the mixed terms of this second variation are the main obstacle.

\paragraph{Notation and main result}
We denote by $M_n$ the algebra $M_n(\Cbb)$ of complex $n \times n$ matrices, equipped with the unnormalized trace $\Tr$, and we use the sesquilinear pairing
\begin{equation}
\label{pairing}
\la Z,W \ra
\ov{\mathrm{def}}{=} \Tr(ZW^*),
\quad Z,W \in M_n.
\end{equation}
For $1 \leq r < \infty$, the Schatten class $S^r_n$ is $M_n$ equipped with the norm $\norm{Z}_r \ov{\mathrm{def}}{=} (\Tr |Z|^r)^{\frac{1}{r}}$, where $|Z| \ov{\mathrm{def}}{=} (Z^*Z)^{\frac{1}{2}}$. We equip $S^r_n$ with its canonical operator space structure \cite{Pis98}.

By a trace-symmetric quantum Markov semigroup on $M_n$, we mean a family $(T_t)_{t \geq 0}$ of unital completely positive maps $T_t \co M_n \to M_n$ such that $T_0 = \Id_{M_n}$, $T_{t+t'} = T_tT_{t'}$ for any $t,t' \geq 0$, the map $t \mapsto T_t$ is continuous and
\begin{equation}
\label{symmetry}
\la T_t(Z),W \ra
= \la Z,T_t(W) \ra,
\quad Z,W \in M_n,\ t \geq 0.
\end{equation}
Since $(T_t)_{t \geq 0}$ is a continuous semigroup of linear maps on the finite-dimensional space $M_n$, there exists a unique linear map $A \co M_n \to M_n$ such that $T_t = \e^{-tA}$ for any $t \geq 0$. Thus the generator of the semigroup is $-A$. We will see in Section \ref{sec:preliminaries} that $A$ is a positive selfadjoint operator on the Hilbert space $S^2_n$. For any bounded function $m \co [0,\infty) \to \Cbb$, the operator $m(A)$ is defined by the spectral calculus of $A$. Explicitly, if $A = \sum_{\lambda} \lambda P_\lambda$ is the spectral decomposition of $A$, then $m(A) \ov{\mathrm{def}}{=} \sum_{\lambda} m(\lambda)P_\lambda$, where the sum is finite and where the value $m(0)$ is used on the kernel of $A$.

For any $1 < r < \infty$, we put
\begin{equation}
\label{angles}
\theta_r
\ov{\mathrm{def}}{=} \arcsin\bigg|1-\frac{2}{r}\bigg|
\quad \text{and} \quad
\phi_r
\ov{\mathrm{def}}{=} \frac{\pi}{2}-\theta_r.
\end{equation}
Note that $\cos \phi_r = |1-\frac{2}{r}|$ and that $\theta_r = \theta_{r^*}$, where $r^* \ov{\mathrm{def}}{=} \frac{r}{r-1}$ is the conjugate exponent. For any $0 < \theta < \pi$, we consider the open sector
$$
\Sigma_\theta
\ov{\mathrm{def}}{=} \big\{z \in \Cbb \backslash \{0\} : |\arg z| < \theta\big\}.
$$
We denote by $H^\infty(\Sigma_\theta)$ the space of bounded holomorphic functions on $\Sigma_\theta$. Any $m \in H^\infty(\Sigma_\theta)$ with $0 < \theta < \frac{\pi}{2}$ admits nontangential boundary values almost everywhere on the two rays $\R_+ \e^{\pm \i\theta}$, see Section \ref{sec:Mellin}. We fix a real smooth function $\psi \co \R \to [0,1]$ supported in the open interval $(\frac{1}{4},4)$ and equal to one on $[\frac{1}{2},2]$. For any $J \geq 0$ and any $m \in H^\infty(\Sigma_\theta)$, we put
\begin{equation}
\label{boundary}
\norm{m}_{\theta;J}
\ov{\mathrm{def}}{=} \sum_{\pm} \sup_{R > 0}
\bnorm{\psi(\cdot)m(R\e^{\pm \i\theta}\cdot)}_{H^J(\R)},
\end{equation}
where the function $x \mapsto \psi(x)m(R\e^{\pm \i\theta}x)$ is extended by zero on $(-\infty,0]$, and where $H^J(\R)$ is the inhomogeneous $\L^2$-Sobolev space with norm $\norm{g}_{H^J(\R)} \ov{\mathrm{def}}{=} (\frac{1}{2\pi}\int_\R (1+\xi^2)^J |\hat{g}(\xi)|^2 \d \xi)^{\frac{1}{2}}$. We denote by $H^\infty(\Sigma_\theta;J)$ the space of functions $m \in H^\infty(\Sigma_\theta)$ such that $\norm{m}_{\theta;J} < \infty$. The value $m(0)$ is an arbitrary complex number, which is assigned separately. Our main result is the following theorem.

\begin{thm}
\label{thm:multiplier}
Let $1 < r < \infty$ with $r \neq 2$ and let $J > \frac{3}{2}$. There exists a constant $C_{r,J} > 0$, depending only on $r$, $J$, the fixed function $\psi$ of \eqref{boundary} and the auxiliary functions fixed once and for all in Section \ref{sec:correction} and Section \ref{subsec:Mellin-estimate}, such that for any integer $n \geq 1$, any trace-symmetric quantum Markov semigroup $(\e^{-tA})_{t \geq 0}$ on $M_n$, any function $m \in H^\infty(\Sigma_{\theta_r};J)$ and any value $m(0) \in \Cbb$, we have
\begin{equation}
\label{main-estimate}
\norm{m(A)}_{\cb(S^r_n)}
\leq C_{r,J}\big(\norm{m}_{\theta_r;J}+|m(0)|\big).
\end{equation}
Moreover, for any $\theta_r < \theta < \frac{\pi}{2}$, there exists a constant $C_{r,\theta} > 0$ such that for any $n$, any semigroup as above, any $m \in H^\infty(\Sigma_\theta)$ and any $m(0) \in \Cbb$, we have $\norm{m(A)}_{\cb(S^r_n)} \leq C_{r,\theta}(\sup_{z \in \Sigma_\theta}|m(z)|+|m(0)|)$. Finally, for any $0 < \theta < \theta_r$, there exists no constant $C > 0$ such that $\norm{m(A)}_{S^r_n \to S^r_n} \leq C(\sup_{z \in \Sigma_\theta}|m(z)|+|m(0)|)$ for any $n$, any semigroup as above, any $m \in H^\infty(\Sigma_\theta)$ and any $m(0) \in \Cbb$. For $r = 2$, we have $\norm{m(A)}_{\cb(S^2_n)} \leq \max\{\sup_{\lambda > 0} |m(\lambda)|,|m(0)|\}$ for any bounded Borel function $m \co [0,\infty) \to \Cbb$.
\end{thm}

Consequently, the infimum of the angles $\theta$ for which a uniform bounded $H^\infty(\Sigma_\theta)$ calculus holds is equal to $\theta_r$, already for the ordinary operator norms. We do not know whether the uniform estimate with the supremum norm holds at the angle $\theta_r$ itself when $r \neq 2$. We make no claim of necessity for the threshold $J > \frac{3}{2}$. At $r = 4$ and $r = \frac{4}{3}$, the angle is $\theta_4 = \arcsin \frac{1}{2} = \frac{\pi}{6}$.

\paragraph{Approach of the paper}
Our strategy follows the scalar approach of Carbonaro and Dragi\v{c}evi\'c \cite{CD17}: a Bellman function with a rotated convexity property gives a bilinear embedding in complex time, which leads to bounds for Laplace transform type multipliers and imaginary powers, and a Mellin argument, which goes back to Meda (see \cite{CD17}), then gives the boundary multiplier estimate. The new ingredients are the construction of a Bellman function $Q$ on pairs of matrices, with constants independent of the dimension, and the treatment of completely bounded norms. Fix $p > 2$ and put $q \ov{\mathrm{def}}{=} \frac{p}{p-1}$. For any $1 < r < \infty$, consider the function
\begin{equation}
\label{def-Fr}
F_r \co M_n \to \R, \quad Z \mapsto \Tr |Z|^r.
\end{equation}
For any pair $h = (a,b) \in M_n \times M_n$ and any $\phi \in \R$, we put $R_\phi h \ov{\mathrm{def}}{=} (\e^{\i\phi}a,\e^{-\i\phi}b)$. We regard $M_n \times M_n$ as a real vector space, and we denote by $DQ$ and $D^2Q$ the real derivatives of a function $Q \co M_n \times M_n \to \R$. We seek a function $Q$ comparable to $F_p(Z)+F_q(W)$ whose rotated second derivative $D^2Q(Z,W)[h,R_\phi h]$ is bounded below by a positive multiple of $|\Tr(ab^*)|$ in the range $|\phi| \leq \phi_p-\eta$ of angles, where $\eta > 0$ is a margin.

The sum $F_p(Z)+F_q(W)$ alone has a nonnegative rotated second derivative in this range of angles, see Lemma \ref{lemma:margin}, but it contains no term coupling $a$ and $b$. In the scalar setting of \cite{CD17}, the Bellman function of Nazarov and Treil provides such a coupling: on the region $|z|^p \leq |w|^q$, its correction term is a multiple of $|z|^2|w|^{2-q}$. For matrices, we use the hermitian dilations
$$
X \ov{\mathrm{def}}{=}
\begin{bmatrix}
0 & Z \\
Z^* & 0
\end{bmatrix}
\quad \text{and} \quad
Y \ov{\mathrm{def}}{=}
\begin{bmatrix}
0 & W \\
W^* & 0
\end{bmatrix}
$$
and our correction is the integral over a scale parameter $s > 0$
\begin{equation}
\label{cor}
\cal{C}(Z,W)
\ov{\mathrm{def}}{=} \int_0^\infty s^p \Tr\bigg(f\bigg(\frac{X}{s}\bigg)G\bigg(\frac{Y}{s^{p-1}}\bigg)\bigg)\frac{\d s}{s},
\quad \text{where} \quad
G(y) \ov{\mathrm{def}}{=} \frac{y^2}{1+y^2}
\end{equation}
and where $f$ is an even smooth function with compact support, equal to an explicit even polynomial of degree $2N_0$ on the interval $[-1,1]$, see Section \ref{sec:correction}. The coefficients of this polynomial are the moments $\frac{1}{2}\int_{-1}^1 u^{j-2} \d u$, and the positivity of the associated Hankel matrix is the key to the control of the mixed terms. The integer $N_0$ is the smallest integer such that $N_0 > \frac{p-2}{2}$. This threshold enters only in the integration in the scale variable. Our second main result is the following theorem, where $\cal{C}$ is the function of \eqref{cor} with the choices of Section \ref{sec:correction}.

\begin{thm}
\label{thm:main}
Let $p > 2$ and put $q \ov{\mathrm{def}}{=} \frac{p}{p-1}$. There exist constants $\gamma_p,c_p,C_p^{\mathrm{up}} > 0$, depending only on $p$ and on the fixed cutoff function of Section \ref{sec:correction}, such that for any integer $n \geq 1$ and any $0 < \eta \leq \frac{\phi_p}{2}$, the function
$$
Q \co M_n \times M_n \to \R,
\quad (Z,W) \mapsto F_p(Z)+F_q(W)+\gamma_p\eta\cal{C}(Z,W)
$$
is nonnegative, continuously differentiable and satisfies $Q(Z,W) \leq (1+C_p^{\mathrm{up}}\eta)(F_p(Z)+F_q(W))$. Moreover, for any $\zeta \in M_n \times M_n$, any $h = (a,b) \in M_n \times M_n$ and any $\phi \in \R$ with $|\phi| \leq \phi_p-\eta$, we have
\begin{equation}
\label{inc}
\big(DQ(\zeta+h)-DQ(\zeta)\big)[R_\phi h]
\geq c_p\eta|\Tr(ab^*)|.
\end{equation}
Finally, the function $Q$ is twice continuously differentiable on the open set of pairs $(Z,W)$ with $W$ invertible, and at such pairs, we have $D^2Q(Z,W)[h,R_\phi h] \geq c_p\eta|\Tr(ab^*)|$.
\end{thm}

The proof of Theorem \ref{thm:main} first isolates, at each scale $s > 0$, a finite Gram matrix on a low spectral block of $\frac{X}{s}$. A Taylor remainder then controls the interaction of this block with its complement. Integration in the scale variable recovers the Schatten energies, and the strict inequality $2N_0 > p-2$ is precisely what makes the remainder integrable. The rotated lower bound \eqref{inc} for $Q$ leads, by a transference argument which uses only the invariance of $Q$ under simultaneous unitary conjugation, to a bilinear embedding in complex time with a loss of $\eta^{-1}$, see Theorem \ref{thm:embedding}. We deduce estimates of imaginary powers, and we obtain the boundary multiplier estimate by a scalar Mellin argument. The optimality of the angle is proved with tensor powers of a two-point channel.

\paragraph{Structure of the paper}
Section \ref{sec:preliminaries} contains preliminaries on quantum Markov semigroups, real derivatives of matrix functions and hermitian dilations. In Section \ref{sec:energy}, we compute the second variations of the functions $F_r$ and we prove the rotation margin. In Section \ref{sec:correction}, we define the correction $\cal{C}$ and we prove its elementary properties and its regularity. Section \ref{sec:one-scale} contains the estimates at a fixed scale, which are integrated in Section \ref{sec:Bellman}, where we prove Theorem \ref{thm:main}. Section \ref{sec:transfer} contains the transference to quantum Markov semigroups and the bilinear embedding. In Section \ref{sec:imaginary}, we bound Laplace transform type multipliers and imaginary powers. In Section \ref{sec:Mellin}, we prove a Mellin estimate and the upper estimates of Theorem \ref{thm:multiplier}. Section \ref{sec:sharpness} is devoted to the optimality of the angle. Section \ref{sec:applications} contains a time-dependent estimate, an estimate for Schur multipliers and an approximation principle for semifinite von Neumann algebras. Finally, in Section \ref{sec:questions}, we show that a single power correction cannot replace the integral \eqref{cor} when $p > 4$, and we state some open questions.

\section{Preliminaries}
\label{sec:preliminaries}

\subsection{Schatten classes, duality and complete boundedness}
\label{subsec:Schatten}

Let $N \geq 1$ be an integer. We denote by $\norm{\cdot}$ or $\norm{\cdot}_\infty$ the operator norm on $M_N$ and by $\norm{\cdot}_2$ the Hilbert--Schmidt norm. For any $1 \leq r \leq \infty$, we denote by $r^* \ov{\mathrm{def}}{=} \frac{r}{r-1}$ the conjugate exponent, with the usual conventions $1^* = \infty$ and $\infty^* = 1$. By H\"older's inequality and the polar decomposition, we have for any $Z \in M_N$
\begin{equation}
\label{duality}
\norm{Z}_r
= \sup\big\{|\la Z,W \ra| : W \in M_N,\ \norm{W}_{r^*} \leq 1\big\}.
\end{equation}
For any linear map $T \co M_N \to M_N$, we denote by $T^\dagger \co M_N \to M_N$ its adjoint for the pairing \eqref{pairing}, that is $\la T(Z),W \ra = \la Z,T^\dagger(W) \ra$ for any $Z,W \in M_N$. By \eqref{duality}, we have
\begin{equation}
\label{norm-adjoint}
\norm{T}_{S^r_N \to S^r_N}
= \sup_{\norm{Z}_r \leq 1,\ \norm{W}_{r^*} \leq 1} |\la T(Z),W \ra|
= \sup_{\norm{Z}_r \leq 1,\ \norm{W}_{r^*} \leq 1} |\la Z,T^\dagger(W) \ra|
= \norm{T^\dagger}_{S^{r^*}_N \to S^{r^*}_N}.
\end{equation}
We also use the following inequality of Cauchy--Schwarz type. For any $X_1,X_2 \in M_N$ and any $M \in M_N$, we have
\begin{equation}
\label{CS-trace}
|\Tr(X_1^*MX_2)|
\leq \norm{X_1}_2 \norm{M}_\infty \norm{X_2}_2.
\end{equation}
Indeed $|\Tr(X_1^*MX_2)| = |\la MX_2,X_1 \ra| \leq \norm{MX_2}_2\norm{X_1}_2 \leq \norm{M}_\infty\norm{X_2}_2\norm{X_1}_2$.

We equip each Schatten class $S^r_N$, $1 \leq r \leq \infty$, with its canonical operator space structure in the sense of \cite{Pis98}. For any integer $k \geq 1$, any Hilbert space $H$ and any operator space $E$, we denote by $S^r_k[E]$ and $S^r[H;E]$ the vector-valued Schatten spaces of \cite[Chapter 1]{Pis98}, so that $S^r_k[E] = S^r[\Cbb^k;E]$. We will use the following two results of Pisier. Let $1 \leq r \leq \infty$.
\begin{enumerate}
\item According to \cite[Lemma 1.7, formula (1.7)$'$ p.~23]{Pis98}, for any operator spaces $E$ and $F$ and any linear map $u \co E \to F$, we have
\begin{equation}
\label{Pisier-cb}
\norm{u}_{\cb(E,F)}
= \sup_{k \geq 1} \bnorm{\Id_{S^r_k} \ot u}_{S^r_k[E] \to S^r_k[F]}.
\end{equation}

\item According to \cite[Theorem 1.9 p.~25]{Pis98}, for any Hilbert spaces $H$ and $K$ and any operator space $E$, we have a complete isometry $S^r[H;S^r[K;E]] = S^r[H \ot_2 K;E]$.
\end{enumerate}
We apply the second result with $H = \Cbb^k$, $K = \Cbb^n$ and $E = \Cbb$. We obtain an isometry $S^r_k[S^r_n] = S^r_{kn}$, where, as in the identifications preceding \cite[Theorem 1.9 p.~25]{Pis98}, the matrix $[x_{ij}]$ with entries $x_{ij} \in S^r_n$ corresponds to the element $\sum_{i,j=1}^k e_{ij} \ot x_{ij}$ of $M_k \ot M_n = M_{kn}$. Here $(e_{ij})$ denotes the matrix units of $M_k$. Under this identification, the map $\Id_{S^r_k} \ot u$ of \eqref{Pisier-cb} with $E = F = S^r_n$ is the map $\Id_{M_k} \ot u$ acting on $M_{kn}$. Consequently, for any linear map $u \co M_n \to M_n$, we have
\begin{equation}
\label{cb-amplification}
\norm{u}_{\cb(S^r_n)}
= \sup_{k \geq 1} \bnorm{\Id_{M_k} \ot u}_{S^r_{kn} \to S^r_{kn}}.
\end{equation}

\subsection{Trace-symmetric quantum Markov semigroups}
\label{subsec:QMS}

Recall that a linear map $T \co M_n \to M_n$ is completely positive if the map $\Id_{M_k} \ot T \co M_k \ot M_n \to M_k \ot M_n$ is positive for any integer $k \geq 1$, and unital if $T(I) = I$. We start with the Kadison--Schwarz inequality, in the form which we need.

\begin{lemma}
\label{lemma:Schwarz}
Let $T \co M_n \to M_n$ be a unital completely positive map. For any $z \in M_n$, we have $T(z)^*T(z) \leq T(z^*z)$.
\end{lemma}

\begin{proof}
Consider the matrix
$$
\begin{bmatrix}
I & z \\
z^* & z^*z
\end{bmatrix}
=
\begin{bmatrix}
I & z
\end{bmatrix}^*
\begin{bmatrix}
I & z
\end{bmatrix}
$$
of $M_2(M_n)$, which is the Gram matrix of $I$ and $z$, hence positive. Since $T$ is completely positive, the matrix $[T(x_{ij})]$ obtained by applying $T$ entrywise is positive. Since $T$ is positive, it preserves adjoints, so $T(z^*) = T(z)^*$. Using $T(I) = I$, we obtain
$$
\begin{bmatrix}
I & T(z) \\
T(z)^* & T(z^*z)
\end{bmatrix}
\geq 0.
$$
For any $\xi \in \Cbb^n$, applying this positivity to the vector $(-T(z)\xi,\xi)$ of $\Cbb^n \oplus \Cbb^n$ gives $\la T(z)\xi,T(z)\xi \ra-2\la T(z)\xi,T(z)\xi \ra+\la T(z^*z)\xi,\xi \ra \geq 0$, that is $\la T(z)^*T(z)\xi,\xi \ra \leq \la T(z^*z)\xi,\xi \ra$.
\end{proof}

The next lemma collects the properties of trace-symmetric quantum Markov semigroups which we use. Recall that the pairing \eqref{pairing} is the inner product of the Hilbert space $S^2_n$.

\begin{lemma}
\label{lemma:QMS}
Let $(T_t)_{t \geq 0}$ be a trace-symmetric quantum Markov semigroup on $M_n$ with $T_t = \e^{-tA}$.
\begin{enumerate}
\item For any $t \geq 0$ and any $1 \leq r \leq \infty$, the map $T_t$ is a contraction on $S^r_n$. Moreover $\Tr T_t(Z) = \Tr Z$ for any $Z \in M_n$.

\item The operator $A$ is selfadjoint and positive on the Hilbert space $S^2_n$, and $A(I) = 0$.

\item Let $A = \sum_{\lambda \in \sigma(A)} \lambda P_\lambda$ be the spectral decomposition of $A$ on $S^2_n$, where each $P_\lambda$ is an orthogonal projection. For any $z \in \Cbb$, put $T_z \ov{\mathrm{def}}{=} \sum_{\lambda} \e^{-z\lambda}P_\lambda$. Then $T_z^\dagger = T_{\ovl{z}}$ and $T_{z+w} = T_zT_w$ for any $z,w \in \Cbb$. For any $\phi \in \R$ and any $Z \in M_n$, the map $t \mapsto T_{t\e^{\i\phi}}(Z)$ is differentiable on $\R$ with derivative $-\e^{\i\phi}AT_{t\e^{\i\phi}}(Z)$.

\item Denote by $P_0$ the orthogonal projection of $S^2_n$ onto $\ker A$. Then $P_0 = \lim_{t \to \infty} T_t$, the map $P_0$ is a contraction on $S^r_n$ for any $1 \leq r \leq \infty$ and $P_0(I) = I$.

\item For any integer $k \geq 1$, the family $(\Id_{M_k} \ot T_t)_{t \geq 0}$ is a trace-symmetric quantum Markov semigroup on $M_k \ot M_n = M_{kn}$ with $\Id_{M_k} \ot T_t = \e^{-t(\Id_{M_k} \ot A)}$. For any function $m \co [0,\infty) \to \Cbb$, we have $m(\Id_{M_k} \ot A) = \Id_{M_k} \ot m(A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. Fix $t \geq 0$ and put $T \ov{\mathrm{def}}{=} T_t$. For any $Z \in M_n$, we have
$$
\Tr T(Z)
\ov{\eqref{pairing}}{=} \la T(Z),I \ra
\ov{\eqref{symmetry}}{=} \la Z,T(I) \ra
= \la Z,I \ra
= \Tr Z.
$$
We first consider the case $r = \infty$. Since $T$ is positive and unital, the inequalities $0 \leq x \leq \norm{x}I$ imply $0 \leq T(x) \leq \norm{x}I$ for any positive $x \in M_n$. With Lemma \ref{lemma:Schwarz}, we deduce that $\norm{T(z)}^2 = \norm{T(z)^*T(z)} \leq \norm{T(z^*z)} \leq \norm{z^*z} = \norm{z}^2$ for any $z \in M_n$. Now, we turn to the case $r = 1$. Using \eqref{duality}, the symmetry \eqref{symmetry} and the case $r = \infty$, we obtain
$$
\norm{T(Z)}_1
= \sup_{\norm{W}_\infty \leq 1} |\la T(Z),W \ra|
= \sup_{\norm{W}_\infty \leq 1} |\la Z,T(W) \ra|
\leq \norm{Z}_1.
$$
By complex interpolation between $S^1_n$ and $S^\infty_n$ (the Riesz--Thorin theorem for Schatten classes), we conclude that $T$ is a contraction on $S^r_n$ for any $1 \leq r \leq \infty$.

2. For any $t \geq 0$, the map $T_t$ is selfadjoint on $S^2_n$ by \eqref{symmetry}. Since $A = -\frac{\d}{\d t}T_t|_{t=0}$, the operator $A$ is selfadjoint on $S^2_n$. If $\lambda \in \R$ is an eigenvalue of $A$, then $\e^{-t\lambda}$ is an eigenvalue of $T_t$, hence $\e^{-t\lambda} \leq \norm{T_t}_{S^2_n \to S^2_n} \leq 1$ for any $t > 0$ by the first point. Thus $\lambda \geq 0$. Finally, $T_t(I) = I$ for any $t \geq 0$ gives $A(I) = 0$ by differentiation at $t = 0$.

3. Since the projections $P_\lambda$ are orthogonal for the pairing \eqref{pairing} and the eigenvalues $\lambda$ are real, we have $T_z^\dagger = \sum_\lambda \ovl{\e^{-z\lambda}}P_\lambda = \sum_\lambda \e^{-\ovl{z}\lambda}P_\lambda = T_{\ovl{z}}$. The relation $T_{z+w} = T_zT_w$ follows from $P_\lambda P_\mu = \delta_{\lambda\mu}P_\lambda$. Finally, for any $Z \in M_n$, we have $T_{t\e^{\i\phi}}(Z) = \sum_\lambda \e^{-t\e^{\i\phi}\lambda}P_\lambda(Z)$, and the derivative of this finite sum is $-\e^{\i\phi}\sum_\lambda \lambda\e^{-t\e^{\i\phi}\lambda}P_\lambda(Z) = -\e^{\i\phi}AT_{t\e^{\i\phi}}(Z)$.

4. By the second point, $\e^{-t\lambda} \to 0$ as $t \to \infty$ for any eigenvalue $\lambda > 0$, hence $T_t = \sum_\lambda \e^{-t\lambda}P_\lambda \to P_0$. Since each $T_t$ is a contraction on $S^r_n$ and the space is finite-dimensional, the limit $P_0$ is a contraction on $S^r_n$. Since $A(I) = 0$, we have $I \in \ker A$, hence $P_0(I) = I$.

5. The map $\Id_{M_k} \ot T_t$ is unital. It is completely positive since $\Id_{M_l} \ot (\Id_{M_k} \ot T_t) = \Id_{M_{lk}} \ot T_t$ is positive for any $l \geq 1$. For any $\alpha,\beta \in M_k$ and any $Z,W \in M_n$, we have
\begin{align*}
\big\la (\Id_{M_k} \ot T_t)(\alpha \ot Z),\beta \ot W \big\ra
&= \Tr(\alpha\beta^*)\la T_t(Z),W \ra \\
&\ov{\eqref{symmetry}}{=} \Tr(\alpha\beta^*)\la Z,T_t(W) \ra \\
&= \big\la \alpha \ot Z,(\Id_{M_k} \ot T_t)(\beta \ot W) \big\ra.
\end{align*}
By linearity, the semigroup $(\Id_{M_k} \ot T_t)_{t \geq 0}$ is trace-symmetric. The relations $\Id_{M_k} \ot T_0 = \Id_{M_{kn}}$ and $(\Id_{M_k} \ot T_t)(\Id_{M_k} \ot T_{t'}) = \Id_{M_k} \ot T_{t+t'}$ and the continuity of $t \mapsto \Id_{M_k} \ot T_t$ follow from the corresponding properties of $(T_t)_{t \geq 0}$. We have $\Id_{M_k} \ot \e^{-tA} = \e^{-t(\Id_{M_k} \ot A)}$, and the spectral decomposition of $\Id_{M_k} \ot A$ is $\sum_\lambda \lambda(\Id_{M_k} \ot P_\lambda)$. This gives $m(\Id_{M_k} \ot A) = \sum_\lambda m(\lambda)(\Id_{M_k} \ot P_\lambda) = \Id_{M_k} \ot m(A)$.
\end{proof}

\begin{remark}
\label{rem:complex-time}
\normalfont
For a nonreal complex number $z$, the map $T_z$ of Lemma \ref{lemma:QMS} is in general not positive. For $1 < r < \infty$, the analyticity of symmetric Markov semigroups on noncommutative $\L^r$-spaces in the sector $|\arg z| < \phi_r$ is studied in \cite{Kri11}. We do not use such results: the estimates of the paper in complex time are obtained from the Bellman function of Theorem \ref{thm:main}, and not from properties of the maps $T_z$.
\end{remark}

\subsection{Real derivatives of matrix functions}
\label{subsec:derivatives}

In this paper, every complex matrix space is regarded as a real vector space when taking derivatives. If $\cal{V}$ and $\cal{F}$ are finite-dimensional real vector spaces, $\cal{U}$ is an open subset of $\cal{V}$ and $\Psi \co \cal{U} \to \cal{F}$ is a map of class $C^2$, we put for any $v \in \cal{U}$ and any $h,k \in \cal{V}$
\begin{equation}
\label{def-real-derivatives}
D\Psi(v)[h]
\ov{\mathrm{def}}{=} \frac{\d}{\d t}\Psi(v+th)\Big|_{t=0},
\quad
D^2\Psi(v)[h,k]
\ov{\mathrm{def}}{=} \frac{\partial^2}{\partial t \partial u}\Psi(v+th+uk)\Big|_{t=u=0}.
\end{equation}
The map $D^2\Psi(v) \co \cal{V} \times \cal{V} \to \cal{F}$ is real bilinear and symmetric. In general, a complex factor cannot be pulled out of $D^2\Psi(v)$. For instance, for any $\phi \in \R$, real bilinearity only gives
\begin{equation}
\label{rotation-bilinear}
D^2\Psi(v)[h,\e^{\i\phi}h]
= \cos\phi D^2\Psi(v)[h,h]+\sin\phi D^2\Psi(v)[h,\i h],
\end{equation}
since $\e^{\i\phi}h = \cos(\phi) h+\sin(\phi) \i h$.

Let $\cal{I} \subset \R$ be an open interval and let $f \co \cal{I} \to \Cbb$ be a function of class $C^1$. The first divided difference of $f$ is the function defined for any $\lambda,\mu \in \cal{I}$ by
\begin{equation}
\label{divided-1}
f^{[1]}(\lambda,\mu)
\ov{\mathrm{def}}{=} \int_0^1 f'\big((1-t)\lambda+t\mu\big) \d t.
\end{equation}
If $f$ is of class $C^2$, the second divided difference of $f$ is the function defined for any $\lambda,\mu,\nu \in \cal{I}$ by
\begin{equation}
\label{divided-2}
f^{[2]}(\lambda,\mu,\nu)
\ov{\mathrm{def}}{=} \int_{\Delta_2} f''(t_0\lambda+t_1\mu+t_2\nu) \d t_1 \d t_2,
\end{equation}
where $\Delta_2 \ov{\mathrm{def}}{=} \{(t_1,t_2) \in [0,1]^2 : t_1+t_2 \leq 1\}$ and $t_0 \ov{\mathrm{def}}{=} 1-t_1-t_2$. These functions are continuous and symmetric in their arguments. By the fundamental theorem of calculus, we have $f^{[1]}(\lambda,\mu) = \frac{f(\lambda)-f(\mu)}{\lambda-\mu}$ if $\lambda \neq \mu$, and $f^{[1]}(\lambda,\lambda) = f'(\lambda)$. Integrating first with respect to $t_2$, we obtain in the same way
\begin{equation}
\label{divided-2-quotient}
f^{[2]}(\lambda,\mu,\nu)
= \frac{f^{[1]}(\lambda,\mu)-f^{[1]}(\mu,\nu)}{\lambda-\nu}
\quad \text{if } \lambda \neq \nu,
\quad
f^{[2]}(\lambda,\lambda,\lambda)
= \frac{f''(\lambda)}{2}.
\end{equation}
For example, for the monomial $f(x) = x^k$ with $k \geq 2$, these formulas give
\begin{equation}
\label{divided-monomial}
f^{[1]}(\lambda,\mu)
= \sum_{a+b=k-1} \lambda^a\mu^b,
\quad
f^{[2]}(\lambda,\mu,\nu)
= \sum_{a+b+c=k-2} \lambda^a\mu^b\nu^c,
\end{equation}
where the sums are over nonnegative integers. Indeed, both sides of each equality are continuous functions which coincide at pairwise distinct points by the quotient formulas.

Let $N \geq 1$ be an integer. We denote by $(M_N)_\sa$ the real vector space of selfadjoint matrices of $M_N$. For any $f \co \cal{I} \to \Cbb$, the spectral calculus defines the map
$$
\Phi_f \co \big\{x \in (M_N)_\sa : \sigma(x) \subset \cal{I}\big\} \to M_N,
\quad x \mapsto f(x).
$$
Thus $f$ has scalar input and output, $\Phi_f$ has matrix input and output, and $\Tr \circ \Phi_f$ has matrix input and scalar output. The domain of $\Phi_f$ is an open convex subset of $(M_N)_\sa$. The following lemma contains the classical formulas for the derivatives of $\Phi_f$. We give a proof for the convenience of the reader.

\begin{lemma}
\label{lemma:DK}
Let $\cal{I} \subset \R$ be an open interval and let $f \co \cal{I} \to \Cbb$ be a function of class $C^1$. Then $\Phi_f$ is of class $C^1$. Let $x$ be a selfadjoint matrix with $\sigma(x) \subset \cal{I}$ and let $(e_i)$ be an orthonormal basis of $\Cbb^N$ with $xe_i = \lambda_ie_i$. For any $h \in (M_N)_\sa$, the entries of $D\Phi_f(x)[h]$ in this basis are
\begin{equation}
\label{DK-1}
D\Phi_f(x)[h]_{ij}
= f^{[1]}(\lambda_i,\lambda_j)h_{ij}.
\end{equation}
If $f$ is of class $C^2$, then $\Phi_f$ is of class $C^2$ and for any $h,k \in (M_N)_\sa$, we have
\begin{equation}
\label{DK-2}
D^2\Phi_f(x)[h,k]_{ij}
= \sum_{l=1}^N f^{[2]}(\lambda_i,\lambda_l,\lambda_j)(h_{il}k_{lj}+k_{il}h_{lj}).
\end{equation}
Moreover, in this case, we have
\begin{equation}
\label{DK-trace}
D(\Tr \circ \Phi_f)(x)[h]
= \Tr(f'(x)h)
\quad \text{and} \quad
D^2(\Tr \circ \Phi_f)(x)[h,k]
= \sum_{i,j=1}^N (f')^{[1]}(\lambda_i,\lambda_j)h_{ij}k_{ji}.
\end{equation}
\end{lemma}

\begin{proof}
We first consider the case of a monomial $f(x) = x^k$ with $k \geq 2$. For any $h,h' \in (M_N)_\sa$, the product rule gives
$$
D\Phi_f(x)[h]
= \sum_{a+b=k-1} x^ahx^b,
\quad
D^2\Phi_f(x)[h,h']
= \sum_{a+b+c=k-2} \big(x^ahx^bh'x^c+x^ah'x^bhx^c\big).
$$
Since $(x^ahx^b)_{ij} = \lambda_i^a\lambda_j^bh_{ij}$ and $(x^ahx^bh'x^c)_{ij} = \sum_l \lambda_i^a\lambda_l^b\lambda_j^c h_{il}h'_{lj}$, the formulas \eqref{divided-monomial} give \eqref{DK-1} and \eqref{DK-2}. These formulas are also true for $k = 0$ and $k = 1$, with vanishing divided differences of the appropriate orders. By linearity, they hold for any polynomial.

Now, we consider a function $f$ of class $C^2$ on $\cal{I}$. Let $\cal{K} = [\alpha,\beta]$ be a compact interval contained in $\cal{I}$ and fix $c \in \cal{K}$. By the Weierstrass theorem, there exist polynomials $g_m$ such that $g_m \to f''$ uniformly on $\cal{K}$. Let $p_m$ be the polynomial satisfying $p_m'' = g_m$, $p_m(c) = f(c)$ and $p_m'(c) = f'(c)$. Then $p_m \to f$, $p_m' \to f'$ and $p_m'' \to f''$ uniformly on $\cal{K}$. By \eqref{divided-1} and \eqref{divided-2}, the divided differences $p_m^{[1]}$ and $p_m^{[2]}$ converge uniformly to $f^{[1]}$ and $f^{[2]}$ on $\cal{K}^2$ and $\cal{K}^3$. Consider the open convex set $\cal{U}_{\cal{K}} \ov{\mathrm{def}}{=} \{y \in (M_N)_\sa : \alpha I < y < \beta I\}$. Since $\norm{\Phi_g(y)} \leq \sup_{\cal{K}}|g|$ for any continuous function $g$ on $\cal{K}$ and any $y \in \cal{U}_{\cal{K}}$, the maps $\Phi_{p_m}$ converge uniformly to $\Phi_f$ on $\cal{U}_{\cal{K}}$. By the polynomial case, the derivatives $D\Phi_{p_m}(y)$ and $D^2\Phi_{p_m}(y)$ are given by \eqref{DK-1} and \eqref{DK-2} with $p_m$. The entries of these matrices are controlled by the uniform norms of the divided differences, hence these derivatives converge uniformly on $\cal{U}_{\cal{K}}$ to the maps defined by the right-hand sides of \eqref{DK-1} and \eqref{DK-2} with $f$. As uniform limits of continuous maps, these limit maps are continuous on $\cal{U}_{\cal{K}}$. By the theorem on uniform convergence of derivatives, applied twice on the convex open set $\cal{U}_{\cal{K}}$, we conclude that $\Phi_f$ is of class $C^2$ on $\cal{U}_{\cal{K}}$ with derivatives given by \eqref{DK-1} and \eqref{DK-2}. Since the domain of $\Phi_f$ is the union of the sets $\cal{U}_{\cal{K}}$, this proves the assertion for $f$ of class $C^2$. The case of a function $f$ of class $C^1$ is identical, with first derivatives only.

Finally, taking the trace in \eqref{DK-1}, we obtain
$$
D(\Tr \circ \Phi_f)(x)[h]
= \sum_i f^{[1]}(\lambda_i,\lambda_i)h_{ii}
= \sum_i f'(\lambda_i)h_{ii}
= \Tr(f'(x)h).
$$
The function $f'$ is of class $C^1$. Applying \eqref{DK-1} to $f'$, we obtain
$$
D^2(\Tr \circ \Phi_f)(x)[h,k]
= \Tr\big(D\Phi_{f'}(x)[k]h\big)
\ov{\eqref{DK-1}}{=} \sum_{i,j} (f')^{[1]}(\lambda_i,\lambda_j)k_{ij}h_{ji}.
$$
Since $(f')^{[1]}$ is symmetric, this is the second formula of \eqref{DK-trace}.
\end{proof}

In particular, for any selfadjoint matrix $h$ with entries $h_{ij}$ in an orthonormal eigenbasis of $x$, we have $h_{ji} = \ovl{h_{ij}}$ and
\begin{equation}
\label{DK-trace-diagonal}
D^2(\Tr \circ \Phi_f)(x)[h,h]
= \sum_{i,j=1}^N (f')^{[1]}(\lambda_i,\lambda_j)|h_{ij}|^2.
\end{equation}

\subsection{Hermitian dilations}
\label{subsec:dilations}

For any $Z \in M_n$, we put
\begin{equation}
\label{def-dilation}
\widehat{Z}
\ov{\mathrm{def}}{=}
\begin{bmatrix}
0 & Z \\
Z^* & 0
\end{bmatrix}
\in (M_{2n})_\sa.
\end{equation}
The map $M_n \to (M_{2n})_\sa$, $Z \mapsto \widehat{Z}$ is real linear and injective. For any $\phi \in \R$, we put
\begin{equation}
\label{def-Uphi}
U_\phi
\ov{\mathrm{def}}{=}
\begin{bmatrix}
\e^{\i\phi}I_n & 0 \\
0 & \e^{-\i\phi}I_n
\end{bmatrix}.
\end{equation}
We say that a matrix of $M_{2n}$ is block diagonal, respectively off-diagonal, if its two off-diagonal, respectively diagonal, blocks of size $n$ vanish.

\begin{lemma}
\label{lemma:dilation}
Let $Z \in M_n$.
\begin{enumerate}
\item We have $\widehat{Z}^2 = \diag(ZZ^*,Z^*Z)$ and $|\widehat{Z}| = \diag(|Z^*|,|Z|)$.

\item Let $Z = \sum_{j=1}^n s_ju_jv_j^*$ be a singular value decomposition, where $(u_j)$ and $(v_j)$ are orthonormal bases of $\Cbb^n$ and $s_j \geq 0$. Then the vectors $\frac{1}{\sqrt{2}}(u_j,\pm v_j)$, $1 \leq j \leq n$, form an orthonormal basis of $\Cbb^{2n}$ of eigenvectors of $\widehat{Z}$, with eigenvalues $\pm s_j$. In particular, for any function $g \co \R \to \Cbb$, we have $\Tr g(\widehat{Z}) = \sum_{j=1}^n (g(s_j)+g(-s_j))$, and for any $r > 0$, we have $\Tr|\widehat{Z}|^r = 2\Tr|Z|^r$.

\item For any unitaries $U,V \in M_n$, we have $\widehat{UZV} = \cal{U}\widehat{Z}\cal{U}^*$, where $\cal{U} \ov{\mathrm{def}}{=} \diag(U,V^*)$.

\item For any $\phi \in \R$, we have $U_\phi\widehat{Z} = \widehat{\e^{\i\phi}Z}$ and $\widehat{Z}U_\phi = U_\phi^*\widehat{Z}$. More generally, $KU_\phi = U_\phi^*K$ for any off-diagonal matrix $K$, and $U_\phi$ commutes with any block diagonal matrix.

\item For any even function $g \co \R \to \Cbb$, the matrix $g(\widehat{Z})$ is block diagonal. More generally, any spectral projection of $|\widehat{Z}|$ is block diagonal.
\end{enumerate}
\end{lemma}

\begin{proof}
1. The first formula is a direct computation. Since $\diag(|Z^*|,|Z|)$ is positive with square $\diag(ZZ^*,Z^*Z)$, it is equal to $|\widehat{Z}| = (\widehat{Z}^2)^{\frac{1}{2}}$.

2. We have $Zv_j = s_ju_j$ and $Z^*u_j = s_jv_j$. Hence $\widehat{Z}(u_j,\pm v_j) = (\pm Zv_j,Z^*u_j) = (\pm s_ju_j,s_jv_j) = \pm s_j(u_j,\pm v_j)$. The orthonormality of the vectors $\frac{1}{\sqrt{2}}(u_j,\pm v_j)$ follows from the orthonormality of $(u_j)$ and $(v_j)$. The formula for $\Tr g(\widehat{Z})$ follows, and with $g(x) = |x|^r$, we obtain $\Tr|\widehat{Z}|^r = 2\sum_j s_j^r = 2\Tr|Z|^r$.

3. We have
$$
\cal{U}\widehat{Z}\cal{U}^*
=
\begin{bmatrix}
U & 0 \\
0 & V^*
\end{bmatrix}
\begin{bmatrix}
0 & Z \\
Z^* & 0
\end{bmatrix}
\begin{bmatrix}
U^* & 0 \\
0 & V
\end{bmatrix}
=
\begin{bmatrix}
0 & UZV \\
V^*Z^*U^* & 0
\end{bmatrix}
= \widehat{UZV}.
$$

4. For any off-diagonal matrix $K = \begin{bmatrix} 0 & K_{12} \\ K_{21} & 0 \end{bmatrix}$, we have $U_\phi K = \begin{bmatrix} 0 & \e^{\i\phi}K_{12} \\ \e^{-\i\phi}K_{21} & 0 \end{bmatrix}$ and $KU_\phi = \begin{bmatrix} 0 & \e^{-\i\phi}K_{12} \\ \e^{\i\phi}K_{21} & 0 \end{bmatrix} = U_\phi^*K$. With $K = \widehat{Z}$, the first relation gives $U_\phi\widehat{Z} = \widehat{\e^{\i\phi}Z}$. The last assertion holds since the diagonal blocks of $U_\phi$ are scalar.

5. If $g$ is even, then $g(\widehat{Z}) = \tilde{g}(\widehat{Z}^2)$ where $\tilde{g}(t) \ov{\mathrm{def}}{=} g(\sqrt{t})$ for $t \geq 0$, since both sides coincide on each eigenvector of $\widehat{Z}$. By the first point, $\widehat{Z}^2$ is block diagonal, hence $\tilde{g}(\widehat{Z}^2)$ is block diagonal. A spectral projection of $|\widehat{Z}|$ is of the form $g(\widehat{Z})$ for an even indicator function $g$.
\end{proof}

\section{Energies and the rotation angle}
\label{sec:energy}

Let $1 < r < \infty$. Recall the function $F_r(Z) = \Tr|Z|^r$ of \eqref{def-Fr} and put $g_r(x) \ov{\mathrm{def}}{=} |x|^r$ for $x \in \R$. By Lemma \ref{lemma:dilation}, we have
\begin{equation}
\label{Fr-dilation}
F_r(Z)
= \frac{1}{2}\Tr g_r(\widehat{Z}),
\quad Z \in M_n.
\end{equation}
The function $g_r$ is of class $C^1$ on $\R$ with $g_r'(x) = r\sgn(x)|x|^{r-1}$. If $r \geq 2$, it is of class $C^2$ on $\R$ with $g_r''(x) = r(r-1)|x|^{r-2}$. If $1 < r < 2$, it is of class $C^2$ on $\R \backslash \{0\}$.

\begin{lemma}
\label{lemma:Fr-regularity}
Let $1 < r < \infty$. The function $F_r \co M_n \to \R$ is of class $C^1$. If $r \geq 2$, it is of class $C^2$ on $M_n$. If $1 < r < 2$, it is of class $C^2$ on the open set of invertible matrices.
\end{lemma}

\begin{proof}
The map $Z \mapsto \widehat{Z}$ is real linear. The first two assertions follow from \eqref{Fr-dilation} and Lemma \ref{lemma:DK} applied with $\cal{I} = \R$. Suppose that $1 < r < 2$ and that $Z_0 \in M_n$ is invertible. Let $\epsi > 0$ be smaller than the least singular value of $Z_0$. By Lemma \ref{lemma:dilation}, the spectrum of $\widehat{Z_0}$ does not meet $[-\epsi,\epsi]$, and by continuity of the eigenvalues the same holds for $\widehat{Z}$ for any $Z$ in a neighbourhood $\cal{N}$ of $Z_0$. Let $\tilde{g} \co \R \to \R$ be a function of class $C^2$ equal to $g_r$ outside $(-\epsi,\epsi)$. Then $F_r(Z) = \frac{1}{2}\Tr\tilde{g}(\widehat{Z})$ for any $Z \in \cal{N}$, and Lemma \ref{lemma:DK} applied to $\tilde{g}$ gives the regularity of $F_r$ on $\cal{N}$.
\end{proof}

For any $Z,a \in M_n$, with $Z$ invertible if $1 < r < 2$, we put
\begin{equation}
\label{def-energy}
\cal{E}_r(Z;a)
\ov{\mathrm{def}}{=} D^2F_r(Z)[a,a].
\end{equation}
Let $X \ov{\mathrm{def}}{=} \widehat{Z}$ and $H \ov{\mathrm{def}}{=} \widehat{a}$. Let $(e_i)_{1 \leq i \leq 2n}$ be an orthonormal basis of $\Cbb^{2n}$ with $Xe_i = \lambda_ie_i$, and denote by $H_{ij}$ the entries of $H$ in this basis. Since $Z \mapsto \widehat{Z}$ is real linear, \eqref{Fr-dilation} and \eqref{DK-trace-diagonal} give
\begin{equation}
\label{energy-formula}
\cal{E}_r(Z;a)
= \frac{1}{2}\sum_{i,j=1}^{2n} (g_r')^{[1]}(\lambda_i,\lambda_j)|H_{ij}|^2.
\end{equation}
In the case $1 < r < 2$, the function $g_r$ is replaced by a function $\tilde{g}$ as in the proof of Lemma \ref{lemma:Fr-regularity}, and the divided differences of $\tilde{g}'$ and of $g_r'$ coincide at the nonzero eigenvalues $\lambda_i$. In this case, for nonzero real numbers $\lambda,\mu$ of opposite signs, the symbol $(g_r')^{[1]}(\lambda,\mu)$ denotes the quotient $\frac{g_r'(\lambda)-g_r'(\mu)}{\lambda-\mu}$. It is equal to the integral in \eqref{divided-1}, which converges absolutely since $g_r'' = r(r-1)|x|^{r-2}$ is locally integrable on $\R$. We put
\begin{equation}
\label{def-Mij}
M_{ij}
\ov{\mathrm{def}}{=} \max\{|\lambda_i|,|\lambda_j|\},
\quad 1 \leq i,j \leq 2n,
\end{equation}
with the convention $0^{r-2} \ov{\mathrm{def}}{=} 0$ if $r > 2$ and $0^0 \ov{\mathrm{def}}{=} 1$.

\begin{lemma}
\label{lemma:energy}
Let $1 < r < \infty$ and put $c_r^\flat \ov{\mathrm{def}}{=} \frac{r}{2}\min\{\frac{1}{2},r-1\}$ and $c_r^\sharp \ov{\mathrm{def}}{=} \frac{r}{2}\max\{2,r-1\}$. For any $Z,a \in M_n$, with $Z$ invertible if $1 < r < 2$, we have
\begin{equation}
\label{energy}
c_r^\flat \sum_{i,j=1}^{2n} M_{ij}^{r-2}|H_{ij}|^2
\leq \cal{E}_r(Z;a)
\leq c_r^\sharp \sum_{i,j=1}^{2n} M_{ij}^{r-2}|H_{ij}|^2.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{energy-formula}, it suffices to show that for any real numbers $\lambda,\mu$, which are nonzero if $r < 2$, we have
\begin{equation}
\label{divided-gr}
r\min\Big\{\frac{1}{2},r-1\Big\}M^{r-2}
\leq (g_r')^{[1]}(\lambda,\mu)
\leq r\max\{2,r-1\}M^{r-2},
\quad \text{where } M \ov{\mathrm{def}}{=} \max\{|\lambda|,|\mu|\}.
\end{equation}
If $\lambda = \mu$, we have $(g_r')^{[1]}(\lambda,\lambda) = g_r''(\lambda) = r(r-1)|\lambda|^{r-2}$, which satisfies \eqref{divided-gr}, also when $\lambda = 0$ and $r \geq 2$. Since $g_r'$ is odd, we have $(g_r')^{[1]}(-\lambda,-\mu) = (g_r')^{[1]}(\lambda,\mu)$, and $(g_r')^{[1]}$ is symmetric. Thus it suffices to consider two cases.

We first consider the case $0 \leq \mu < \lambda$. Put $t \ov{\mathrm{def}}{=} \frac{\mu}{\lambda} \in [0,1)$. By \eqref{divided-1} applied to $g_r'$ on the half-line $(0,\infty)$, and by continuity at $\mu = 0$, we have
\begin{align*}
(g_r')^{[1]}(\lambda,\mu)
&= r\frac{\lambda^{r-1}-\mu^{r-1}}{\lambda-\mu} \\
&= r(r-1)\int_0^1 \big((1-u)\mu+u\lambda\big)^{r-2} \d u \\
&= r\lambda^{r-2}(r-1)\int_0^1 \big((1-u)t+u\big)^{r-2} \d u.
\end{align*}
For any $u \in (0,1]$, we have $u \leq (1-u)t+u \leq 1$. If $r \geq 2$, the integrand lies between $u^{r-2}$ and $1$, and the last integral multiplied by $r-1$ lies between $(r-1)\int_0^1 u^{r-2} \d u = 1$ and $r-1$. If $1 < r < 2$, the integrand lies between $1$ and $u^{r-2}$, and we obtain the bounds $r-1$ and $1$. In both cases \eqref{divided-gr} holds with $M = \lambda$.

Now, we turn to the case $\mu < 0 < \lambda$. Put $\nu \ov{\mathrm{def}}{=} -\mu$, $M = \max\{\lambda,\nu\}$ and $m \ov{\mathrm{def}}{=} \min\{\lambda,\nu\}$. We have
$$
(g_r')^{[1]}(\lambda,\mu)
= r\frac{\lambda^{r-1}+\nu^{r-1}}{\lambda+\nu}
= r\frac{M^{r-1}+m^{r-1}}{M+m}.
$$
If $r \geq 2$, then $m^{r-1} \leq mM^{r-2}$, hence $\frac{M^{r-1}+m^{r-1}}{M+m} \leq M^{r-2}$, and $\frac{M^{r-1}+m^{r-1}}{M+m} \geq \frac{M^{r-1}}{2M} = \frac{M^{r-2}}{2}$. If $1 < r < 2$, then $m^{r-1} \geq mM^{r-2}$, hence $\frac{M^{r-1}+m^{r-1}}{M+m} \geq M^{r-2}$, and $\frac{M^{r-1}+m^{r-1}}{M+m} \leq \frac{2M^{r-1}}{M} = 2M^{r-2}$. In both cases \eqref{divided-gr} holds.
\end{proof}

Now, we compute the second variation of $F_r$ in a basis adapted to $Z$. Let $Z \in M_n$ and let $Z = U_0SV_0^*$ be a singular value decomposition, where $U_0,V_0$ are unitaries and $S = \diag(s_1,\ldots,s_n)$ with $s_j \geq 0$. We put
\begin{equation}
\label{def-dij-eij}
d_{ij}
\ov{\mathrm{def}}{=} \frac{1}{r}(g_r')^{[1]}(s_i,s_j),
\quad
e_{ij}
\ov{\mathrm{def}}{=} \frac{1}{r}(g_r')^{[1]}(s_i,-s_j),
\quad 1 \leq i,j \leq n.
\end{equation}
Explicitly, we have $d_{ij} = \frac{s_i^{r-1}-s_j^{r-1}}{s_i-s_j}$ if $s_i \neq s_j$, $d_{ij} = (r-1)s_i^{r-2}$ if $s_i = s_j$ (in particular $d_{ii} = (r-1)s_i^{r-2}$), and $e_{ij} = \frac{s_i^{r-1}+s_j^{r-1}}{s_i+s_j}$ if $s_i+s_j > 0$, with $d_{ij} = e_{ij} = 0$ if $s_i = s_j = 0$ and $r > 2$. If $r = 2$, then $d_{ij} = e_{ij} = 1$ for any $i,j$. For any $a \in M_n$, we write
\begin{equation}
\label{def-a1-a2}
a_1 \ov{\mathrm{def}}{=} \frac{a+a^*}{2},
\quad
a_2 \ov{\mathrm{def}}{=} \frac{a-a^*}{2\i},
\quad \text{so that } a = a_1+\i a_2,
\end{equation}
where $a_1$ and $a_2$ are selfadjoint.

\begin{lemma}
\label{lemma:energy-SVD}
Let $1 < r < \infty$ and let $Z \in M_n$ be diagonal with nonnegative diagonal entries $s_1,\ldots,s_n$, invertible if $1 < r < 2$. For any $a,a' \in M_n$, we have
\begin{equation}
\label{energy-SVD}
D^2F_r(Z)[a,a']
= r\sum_{i,j=1}^n \Big(d_{ij}\Re\big((a_1)_{ij}\ovl{(a_1')_{ij}}\big)+e_{ij}\Re\big((a_2)_{ij}\ovl{(a_2')_{ij}}\big)\Big).
\end{equation}
In particular $\cal{E}_r(Z;a) = r\sum_{i,j}(d_{ij}|(a_1)_{ij}|^2+e_{ij}|(a_2)_{ij}|^2)$.
\end{lemma}

\begin{proof}
Write $S = Z = Z^*$. Consider the selfadjoint unitary
$$
\Pi
\ov{\mathrm{def}}{=} \frac{1}{\sqrt{2}}
\begin{bmatrix}
I_n & I_n \\
I_n & -I_n
\end{bmatrix}
\in M_{2n},
$$
whose columns are the eigenvectors $\frac{1}{\sqrt{2}}(e_j,\pm e_j)$ of Lemma \ref{lemma:dilation}. We have
$$
\begin{bmatrix}
I & I \\
I & -I
\end{bmatrix}
\begin{bmatrix}
0 & S \\
S & 0
\end{bmatrix}
\begin{bmatrix}
I & I \\
I & -I
\end{bmatrix}
=
\begin{bmatrix}
S & S \\
-S & S
\end{bmatrix}
\begin{bmatrix}
I & I \\
I & -I
\end{bmatrix}
=
\begin{bmatrix}
2S & 0 \\
0 & -2S
\end{bmatrix},
$$
hence $\Pi\widehat{Z}\Pi = \diag(S,-S)$. In the same way, with $H = \widehat{a}$, we obtain
$$
\begin{bmatrix}
I & I \\
I & -I
\end{bmatrix}
\begin{bmatrix}
0 & a \\
a^* & 0
\end{bmatrix}
\begin{bmatrix}
I & I \\
I & -I
\end{bmatrix}
=
\begin{bmatrix}
a^* & a \\
-a^* & a
\end{bmatrix}
\begin{bmatrix}
I & I \\
I & -I
\end{bmatrix}
=
\begin{bmatrix}
a+a^* & a^*-a \\
a-a^* & -a-a^*
\end{bmatrix},
$$
hence
\begin{equation}
\label{Hadamard-H}
\Pi H\Pi
=
\begin{bmatrix}
a_1 & -\i a_2 \\
\i a_2 & -a_1
\end{bmatrix}.
\end{equation}
We apply \eqref{energy-formula} in the eigenbasis given by the columns of $\Pi$, where the eigenvalues are $s_1,\ldots,s_n,-s_1,\ldots,-s_n$. The upper left block of \eqref{Hadamard-H} contributes $\frac{1}{2}\sum_{i,j}(g_r')^{[1]}(s_i,s_j)|(a_1)_{ij}|^2$. The lower right block contributes $\frac{1}{2}\sum_{i,j}(g_r')^{[1]}(-s_i,-s_j)|(a_1)_{ij}|^2$, which is the same quantity since $g_r'$ is odd. The two off-diagonal blocks contribute $\frac{1}{2}\sum_{i,j}(g_r')^{[1]}(s_i,-s_j)|(a_2)_{ij}|^2$ and $\frac{1}{2}\sum_{i,j}(g_r')^{[1]}(-s_i,s_j)|(a_2)_{ij}|^2$, which are equal by symmetry and oddness. With \eqref{def-dij-eij}, we obtain
$$
\cal{E}_r(Z;a)
= r\sum_{i,j=1}^n \big(d_{ij}|(a_1)_{ij}|^2+e_{ij}|(a_2)_{ij}|^2\big).
$$
Since $a \mapsto (a_1,a_2)$ is real linear, the symmetric real bilinear form $D^2F_r(Z)$ is recovered from this quadratic form by the polarization identity $D^2F_r(Z)[a,a'] = \frac{1}{4}(\cal{E}_r(Z;a+a')-\cal{E}_r(Z;a-a'))$, which gives \eqref{energy-SVD}.
\end{proof}

The next lemma quantifies the angle of rotation for which the second variation of $F_r$ stays coercive. We put
\begin{equation}
\label{def-kappa}
\kappa_r
\ov{\mathrm{def}}{=} \frac{|r-2|}{2\sqrt{r-1}},
\quad 1 < r < \infty.
\end{equation}

\begin{lemma}
\label{lemma:margin}
Let $p > 2$, $q = \frac{p}{p-1}$ and $0 < \eta \leq \frac{\phi_p}{2}$. Let $r \in \{p,q\}$. For any $Z,a \in M_n$, with $Z$ invertible if $r = q$, and any $\phi \in \R$ with $|\phi| \leq \phi_p-\eta$, we have
\begin{equation}
\label{margin}
D^2F_r(Z)[a,\e^{\pm \i\phi}a]
\geq \sin(\eta)\cal{E}_r(Z;a).
\end{equation}
\end{lemma}

\begin{proof}
For any unitaries $U,V \in M_n$, we have $F_r(UZV) = F_r(Z)$ for any $Z \in M_n$. Differentiating twice, we obtain $D^2F_r(UZV)[UaV,Ua'V] = D^2F_r(Z)[a,a']$ for any $a,a' \in M_n$. Since $U(\e^{\i\phi}a)V = \e^{\i\phi}UaV$, we can assume, by a singular value decomposition $Z = U_0SV_0^*$ and with $U \ov{\mathrm{def}}{=} U_0^*$ and $V \ov{\mathrm{def}}{=} V_0$, that $Z = S$ is diagonal with nonnegative entries.

We first bound the quantity $D^2F_r(Z)[a,\i a]$. By \eqref{def-a1-a2}, we have $(\i a)_1 = \frac{\i a-\i a^*}{2} = -a_2$ and $(\i a)_2 = \frac{\i a+\i a^*}{2\i} = a_1$. Hence \eqref{energy-SVD} gives
\begin{equation}
\label{mixed-ia}
D^2F_r(Z)[a,\i a]
= r\sum_{i,j=1}^n (e_{ij}-d_{ij})\Re\big((a_1)_{ij}\ovl{(a_2)_{ij}}\big).
\end{equation}
We claim that for any $i,j$, we have
\begin{equation}
\label{AM-GM-claim}
|e_{ij}-d_{ij}||(a_1)_{ij}||(a_2)_{ij}|
\leq \kappa_r\big(d_{ij}|(a_1)_{ij}|^2+e_{ij}|(a_2)_{ij}|^2\big).
\end{equation}
If $d_{ij} = e_{ij}$, there is nothing to prove. This covers the case $s_i = s_j = 0$, and also the case where exactly one of $s_i,s_j$ is zero, since then $d_{ij} = e_{ij} = \max\{s_i,s_j\}^{r-2}$. Suppose now that $s_i,s_j > 0$. Then $d_{ij},e_{ij} > 0$, and by the inequality between arithmetic and geometric means, we have
$$
|(a_1)_{ij}||(a_2)_{ij}|
\leq \frac{d_{ij}|(a_1)_{ij}|^2+e_{ij}|(a_2)_{ij}|^2}{2\sqrt{d_{ij}e_{ij}}}.
$$
Thus it suffices to show that $\frac{|d_{ij}-e_{ij}|}{2\sqrt{d_{ij}e_{ij}}} \leq \kappa_r$. Put $\rho \ov{\mathrm{def}}{=} \frac{d_{ij}}{e_{ij}}$, so that $\frac{|d_{ij}-e_{ij}|}{2\sqrt{d_{ij}e_{ij}}} = \frac{1}{2}|\sqrt{\rho}-\frac{1}{\sqrt{\rho}}|$, which is an increasing function of $|\log\rho|$. If $s_i = s_j$, then $\rho = r-1$. If $s_i \neq s_j$, write $s_i = c\e^{v}$ and $s_j = c\e^{-v}$ with $c \ov{\mathrm{def}}{=} \sqrt{s_is_j}$ and $v \ov{\mathrm{def}}{=} \frac{1}{2}\log\frac{s_i}{s_j}$. A direct computation gives
$$
\rho
= \frac{(s_i^{r-1}-s_j^{r-1})(s_i+s_j)}{(s_i-s_j)(s_i^{r-1}+s_j^{r-1})}
= \frac{\e^{(r-1)v}-\e^{-(r-1)v}}{\e^{(r-1)v}+\e^{-(r-1)v}} \cdot \frac{\e^v+\e^{-v}}{\e^v-\e^{-v}}
= \frac{\tanh((r-1)v)}{\tanh(v)}.
$$
This ratio is even in $v$. Since $\tanh$ is increasing and concave on $[0,\infty)$ with $\tanh(0) = 0$, we have $\tanh(v) \leq \tanh(\lambda v) \leq \lambda\tanh(v)$ for any $\lambda \geq 1$ and any $v \geq 0$. With $\lambda = r-1$ if $r \geq 2$ and $\lambda = \frac{1}{r-1}$ applied to $(r-1)v$ if $r < 2$, we deduce that $\rho$ lies between $1$ and $r-1$. Consequently, $|\log\rho| \leq |\log(r-1)|$ and
$$
\frac{|d_{ij}-e_{ij}|}{2\sqrt{d_{ij}e_{ij}}}
\leq \frac{1}{2}\bigg|\sqrt{r-1}-\frac{1}{\sqrt{r-1}}\bigg|
= \frac{|r-2|}{2\sqrt{r-1}}
\ov{\eqref{def-kappa}}{=} \kappa_r.
$$
This proves \eqref{AM-GM-claim}. Summing \eqref{AM-GM-claim} and using \eqref{mixed-ia} and Lemma \ref{lemma:energy-SVD}, we obtain
\begin{equation}
\label{bound-ia}
\big|D^2F_r(Z)[a,\i a]\big|
\leq \kappa_r\cal{E}_r(Z;a).
\end{equation}

Now, we compute $\kappa_r$ for $r \in \{p,q\}$. Recall that $\cos\phi_p = 1-\frac{2}{p} = \frac{p-2}{p}$ and $\sin\phi_p = \sqrt{1-\frac{(p-2)^2}{p^2}} = \frac{2\sqrt{p-1}}{p}$. Hence $\cot\phi_p = \frac{p-2}{2\sqrt{p-1}} = \kappa_p$. Since $q-1 = \frac{1}{p-1}$ and $2-q = \frac{p-2}{p-1}$, we also have $\kappa_q = \frac{p-2}{p-1} \cdot \frac{\sqrt{p-1}}{2} = \kappa_p$. Thus $\kappa_r = \cot\phi_p$ for $r \in \{p,q\}$.

Finally, by \eqref{rotation-bilinear}, \eqref{bound-ia} and the nonnegativity of $\cal{E}_r(Z;a)$ given by Lemma \ref{lemma:energy}, we obtain
$$
D^2F_r(Z)[a,\e^{\pm \i\phi}a]
= \cos(\phi)\cal{E}_r(Z;a) \pm \sin(\phi)D^2F_r(Z)[a,\i a]
\geq \big(\cos\phi-\cot(\phi_p)|\sin\phi|\big)\cal{E}_r(Z;a).
$$
We have $\cos\phi-\cot(\phi_p)|\sin\phi| = \frac{\sin(\phi_p)\cos(\phi)-\cos(\phi_p)\sin|\phi|}{\sin\phi_p} = \frac{\sin(\phi_p-|\phi|)}{\sin\phi_p}$. Since $\eta \leq \phi_p-|\phi| \leq \phi_p < \frac{\pi}{2}$ and $0 < \sin\phi_p \leq 1$, this quantity is at least $\sin(\phi_p-|\phi|) \geq \sin\eta$. This proves \eqref{margin}.
\end{proof}

\section{The correction}
\label{sec:correction}

\subsection{Definition and elementary properties}
\label{subsec:def-correction}

Throughout this section and the next two sections, we fix $p > 2$ and we put $q \ov{\mathrm{def}}{=} \frac{p}{p-1}$, so that $1 < q < 2$. We denote by $N_0$ the smallest integer such that $N_0 > \frac{p-2}{2}$. We fix a smooth even function $\chi \co \R \to [0,1]$ equal to one on $[-1,1]$ and equal to zero outside $[-2,2]$. For any integer $2 \leq j \leq 2N_0$, we put
\begin{equation}
\label{def-cj}
c_j
\ov{\mathrm{def}}{=} \frac{1}{2}\int_{-1}^1 u^{j-2} \d u.
\end{equation}
We have $c_j = \frac{1}{j-1}$ if $j$ is even and $c_j = 0$ if $j$ is odd. We consider the functions $f,G \co \R \to \R$ defined by
\begin{equation}
\label{def-f}
f(x)
\ov{\mathrm{def}}{=} \chi(x)\sum_{j=2}^{2N_0} c_jx^j
\quad \text{and} \quad
G(y)
\ov{\mathrm{def}}{=} \frac{y^2}{1+y^2}.
\end{equation}
The function $f$ is smooth, even, nonnegative, supported in $[-2,2]$ and equal to the polynomial $\sum_{j=2}^{2N_0} c_jx^j$ on $[-1,1]$. For example, if $p = 6$, then $N_0 = 3$ and $f(x) = x^2+\frac{1}{3}x^4+\frac{1}{5}x^6$ on $[-1,1]$. The function $G$ is smooth, even and takes values in $[0,1)$. The higher terms of the polynomial will control the transport of a low spectral subspace in Section \ref{sec:one-scale}. Constants denoted by $C_p$, $c_p$ or $k_p$ depend only on $p$ and on the fixed function $\chi$. Each of them is fixed at the place where it is introduced.

For any $Z,W \in M_n$, we put $X \ov{\mathrm{def}}{=} \widehat{Z}$ and $Y \ov{\mathrm{def}}{=} \widehat{W}$, and for any $s > 0$, we put
\begin{equation}
\label{def-integrand}
I_s(Z,W)
\ov{\mathrm{def}}{=} s^p\Tr\bigg(f\bigg(\frac{X}{s}\bigg)G\bigg(\frac{Y}{s^{p-1}}\bigg)\bigg).
\end{equation}
The correction of \eqref{cor} is $\cal{C}(Z,W) = \int_0^\infty I_s(Z,W) \frac{\d s}{s}$.

\begin{lemma}
\label{lemma:correction-elementary}
\begin{enumerate}
\item For any $Z,W \in M_n$ and any $s > 0$, we have $I_s(Z,W) \geq 0$.

\item Put $K_p \ov{\mathrm{def}}{=} \int_0^\infty \frac{u^{p-1}}{1+u^{2p-2}} \d u$, which is finite since $p > 2$. For any $Z,W \in M_n$, the integral defining $\cal{C}(Z,W)$ converges and
\begin{equation}
\label{correction-upper}
0
\leq \cal{C}(Z,W)
\leq 2K_p\norm{f}_\infty F_q(W).
\end{equation}

\item For any $Z,W \in M_n$ and any $\lambda > 0$, we have $\cal{C}(\lambda Z,\lambda^{p-1}W) = \lambda^p\cal{C}(Z,W)$.

\item For any unitaries $U,V \in M_n$ and any $Z,W \in M_n$, we have $\cal{C}(UZV,UWV) = \cal{C}(Z,W)$.
\end{enumerate}
\end{lemma}

\begin{proof}
1. The matrices $f(\frac{X}{s})$ and $G(\frac{Y}{s^{p-1}})$ are positive since $f$ and $G$ are nonnegative. The trace of a product of two positive matrices $P_1,P_2$ is nonnegative since $\Tr(P_1P_2) = \Tr(P_1^{\frac{1}{2}}P_2P_1^{\frac{1}{2}})$.

2. Since $0 \leq f(\frac{X}{s}) \leq \norm{f}_\infty I$ and $G(\frac{Y}{s^{p-1}}) \geq 0$, we have $0 \leq I_s(Z,W) \leq \norm{f}_\infty s^p\Tr G(\frac{Y}{s^{p-1}})$. Let $\mu_1,\ldots,\mu_{2n}$ be the eigenvalues of $Y$. We have $\Tr G(\frac{Y}{s^{p-1}}) = \sum_k G(\frac{\mu_k}{s^{p-1}})$. If $\mu_k = 0$, the corresponding term vanishes. If $\mu_k \neq 0$, the change of variables $s = |\mu_k|^{\frac{1}{p-1}}u$ gives
$$
\int_0^\infty s^pG\bigg(\frac{\mu_k}{s^{p-1}}\bigg)\frac{\d s}{s}
= \int_0^\infty \frac{s^p\mu_k^2}{\mu_k^2+s^{2p-2}}\frac{\d s}{s}
= |\mu_k|^{\frac{p}{p-1}}\int_0^\infty \frac{u^p}{1+u^{2p-2}}\frac{\d u}{u}
= K_p|\mu_k|^q.
$$
The integral $K_p$ converges since $u^{p-1}$ is integrable near zero and since $u^{p-1-(2p-2)} = u^{1-p}$ is integrable near infinity, because $p > 2$. By Lemma \ref{lemma:dilation}, we have $\sum_k |\mu_k|^q = \Tr|Y|^q = 2F_q(W)$. This proves \eqref{correction-upper}.

3. The dilation of $\lambda Z$ is $\lambda X$ and the dilation of $\lambda^{p-1}W$ is $\lambda^{p-1}Y$. With the change of variables $s = \lambda\sigma$, we obtain
\begin{align*}
\cal{C}(\lambda Z,\lambda^{p-1}W)
&= \int_0^\infty s^p\Tr\bigg(f\bigg(\frac{\lambda X}{s}\bigg)G\bigg(\frac{\lambda^{p-1}Y}{s^{p-1}}\bigg)\bigg)\frac{\d s}{s} \\
&= \lambda^p\int_0^\infty \sigma^p\Tr\bigg(f\bigg(\frac{X}{\sigma}\bigg)G\bigg(\frac{Y}{\sigma^{p-1}}\bigg)\bigg)\frac{\d\sigma}{\sigma}.
\end{align*}

4. By Lemma \ref{lemma:dilation}, we have $\widehat{UZV} = \cal{U}X\cal{U}^*$ and $\widehat{UWV} = \cal{U}Y\cal{U}^*$ with the same unitary $\cal{U} = \diag(U,V^*)$. The spectral calculus commutes with unitary conjugation, and the trace is invariant under unitary conjugation.
\end{proof}

\subsection{Derivatives of the two matrix functions}
\label{subsec:derivatives-f-G}

Since $f$ is smooth with compact support, its Fourier transform $\hat{f}(\xi) \ov{\mathrm{def}}{=} \int_\R f(x)\e^{-\i x\xi} \d x$ is a Schwartz function. Indeed, $k$ integrations by parts give $|\xi|^k|\hat{f}(\xi)| \leq \norm{f^{(k)}}_{\L^1(\R)}$ for any integer $k \geq 0$. In particular, for any integer $k \geq 0$, the quantity
\begin{equation}
\label{def-mk}
m_k
\ov{\mathrm{def}}{=} \frac{1}{2\pi}\int_\R (1+|\xi|)^k|\hat{f}(\xi)| \d \xi
\end{equation}
is finite. By Fourier inversion, we have $f(x) = \frac{1}{2\pi}\int_\R \hat{f}(\xi)\e^{\i\xi x} \d \xi$ for any $x \in \R$, hence, by the spectral calculus,
\begin{equation}
\label{Fourier-f}
f(x)
= \frac{1}{2\pi}\int_\R \hat{f}(\xi)\e^{\i\xi x} \d \xi
\end{equation}
for any selfadjoint matrix $x$. For any $\xi \in \R$, let $\e_\xi$ be the function $t \mapsto \e^{\i\xi t}$ on $\R$.

\begin{lemma}
\label{lemma:Duhamel}
Let $N \geq 1$ and let $x,K_1,K_2 \in (M_N)_\sa$. For any $\xi \in \R$, we have
\begin{align}
D\Phi_{\e_\xi}(x)[K_1]
&= \i\xi\int_0^1 \e^{\i\xi tx}K_1\e^{\i\xi(1-t)x} \d t,
\label{Duhamel-1}
\\
D^2\Phi_{\e_\xi}(x)[K_1,K_2]
&= (\i\xi)^2\int_{\Delta_2} \big(\e^{\i\xi t_0x}K_1\e^{\i\xi t_1x}K_2\e^{\i\xi t_2x}+\e^{\i\xi t_0x}K_2\e^{\i\xi t_1x}K_1\e^{\i\xi t_2x}\big) \d t_1 \d t_2,
\label{Duhamel-2}
\end{align}
with the notation of \eqref{divided-2}. Consequently, the map $\Phi_f$ is of class $C^2$ on $(M_N)_\sa$, its derivatives of order at most two are obtained by differentiating under the integral in \eqref{Fourier-f}, and
\begin{equation}
\label{bound-Phi-f}
\norm{D\Phi_f(x)[K_1]} \leq m_1\norm{K_1},
\quad
\norm{D^2\Phi_f(x)[K_1,K_2]} \leq m_2\norm{K_1}\norm{K_2}.
\end{equation}
\end{lemma}

\begin{proof}
By the power series of the exponential and by the formulas for the derivatives of monomials in the proof of Lemma \ref{lemma:DK}, we have
$$
D\Phi_{\e_\xi}(x)[K_1]
= \sum_{k \geq 1} \frac{(\i\xi)^k}{k!}\sum_{a+b=k-1} x^aK_1x^b
= \i\xi\sum_{a,b \geq 0} \frac{(\i\xi)^{a+b}}{(a+b+1)!}x^aK_1x^b,
$$
where the series converges absolutely in norm, uniformly for $x$ in bounded sets, which justifies the term by term differentiation. Using the Beta integral $\int_0^1 t^a(1-t)^b \d t = \frac{a!b!}{(a+b+1)!}$, the last series is equal to
$$
\i\xi\int_0^1 \sum_{a,b \geq 0} \frac{(\i\xi t)^ax^a}{a!}K_1\frac{(\i\xi(1-t))^bx^b}{b!} \d t
= \i\xi\int_0^1 \e^{\i\xi tx}K_1\e^{\i\xi(1-t)x} \d t.
$$
In the same way, the second derivative is $\sum_{a,b,c \geq 0} \frac{(\i\xi)^{a+b+c+2}}{(a+b+c+2)!}(x^aK_1x^bK_2x^c+x^aK_2x^bK_1x^c)$, and \eqref{Duhamel-2} follows from the Dirichlet integral
$$
\int_{\Delta_2} t_0^at_1^bt_2^c \d t_1 \d t_2
= \frac{a!b!c!}{(a+b+c+2)!}.
$$
The integrands in \eqref{Duhamel-1} and \eqref{Duhamel-2} have norms at most $|\xi|\norm{K_1}$ and $|\xi|^2\norm{K_1}\norm{K_2}$, the area of $\Delta_2$ being $\frac{1}{2}$. Since $\int_\R (1+|\xi|)^k|\hat{f}(\xi)| \d \xi < \infty$ for any $k$, the derivatives of order at most two of the map $x \mapsto \hat{f}(\xi)\Phi_{\e_\xi}(x)$ are dominated by integrable functions of $\xi$, uniformly in $x$. Hence we can differentiate under the integral in \eqref{Fourier-f}, and \eqref{bound-Phi-f} follows.
\end{proof}

Now, we turn to the function $G$. For any $y \in (M_N)_\sa$, the matrices $I \pm \i y$ are invertible, and we put
\begin{equation}
\label{def-resolvents}
\cal{G}_\pm
\ov{\mathrm{def}}{=} (I \pm \i y)^{-1},
\quad
\omega
\ov{\mathrm{def}}{=} (I+y^2)^{-\frac{1}{2}}.
\end{equation}
These matrices are functions of $y$, hence commute with each other. We have $\cal{G}_+ + \cal{G}_- = 2(I+y^2)^{-1}$, hence
\begin{equation}
\label{G-resolvents}
G(y)
= I-(I+y^2)^{-1}
= I-\frac{1}{2}(\cal{G}_++\cal{G}_-)
= I-\omega^2.
\end{equation}
Moreover, $\cal{G}_\pm$ is normal with $|\cal{G}_\pm| = (\cal{G}_\pm^*\cal{G}_\pm)^{\frac{1}{2}} = ((I+y^2)^{-1})^{\frac{1}{2}} = \omega$, and we have $\norm{\cal{G}_\pm} \leq 1$ and $\norm{\omega} \leq 1$.

\begin{lemma}
\label{lemma:derivatives-G}
Let $y,B,B' \in (M_N)_\sa$. We have
\begin{align}
D\Phi_G(y)[B]
&= \omega^2(yB+By)\omega^2
= \frac{\i}{2}\big(\cal{G}_+B\cal{G}_+-\cal{G}_-B\cal{G}_-\big),
\label{DG-1}
\\
D^2\Phi_G(y)[B,B']
&= \frac{1}{2}\sum_{\epsi \in \{+,-\}} \big(\cal{G}_\epsi B\cal{G}_\epsi B'\cal{G}_\epsi+\cal{G}_\epsi B'\cal{G}_\epsi B\cal{G}_\epsi\big).
\label{DG-2}
\end{align}
In particular $\norm{D\Phi_G(y)[B]} \leq \norm{\omega}^2\norm{B}$ and $\norm{D^2\Phi_G(y)[B,B']} \leq 2\norm{\omega}^3\norm{B}\norm{B'}$.
\end{lemma}

\begin{proof}
For an invertible matrix $V$ depending differentiably on a real parameter, we have $(V^{-1})' = -V^{-1}V'V^{-1}$. Applying this to $V = I+y^2$ and using $\frac{\d}{\d t}(y+tB)^2|_{t=0} = yB+By$, we obtain the first equality of \eqref{DG-1} from the identity $G(y) = I-(I+y^2)^{-1}$. Applying it to $V = I \pm \i y$, we obtain
$$
D\Phi_{\cal{G}_+}(y)[B]
= -\cal{G}_+(\i B)\cal{G}_+
\quad \text{and} \quad
D\Phi_{\cal{G}_-}(y)[B]
= -\cal{G}_-(-\i B)\cal{G}_-
= \i\cal{G}_-B\cal{G}_-,
$$
where $\Phi_{\cal{G}_\pm}(y)$ denotes the matrix $\cal{G}_\pm$ seen as a function of $y$. By \eqref{G-resolvents}, we have $D\Phi_G(y)[B] = -\frac{1}{2}(D\Phi_{\cal{G}_+}(y)[B]+D\Phi_{\cal{G}_-}(y)[B])$, which gives the second equality of \eqref{DG-1}. Differentiating again, we obtain
\begin{align*}
D^2\Phi_{\cal{G}_+}(y)[B,B']
&= -\i\big(D\Phi_{\cal{G}_+}(y)[B']B\cal{G}_++\cal{G}_+BD\Phi_{\cal{G}_+}(y)[B']\big) \\
&= -\big(\cal{G}_+B'\cal{G}_+B\cal{G}_++\cal{G}_+B\cal{G}_+B'\cal{G}_+\big)
\end{align*}
and in the same way $D^2\Phi_{\cal{G}_-}(y)[B,B'] = \i(\i\cal{G}_-B'\cal{G}_-B\cal{G}_-+\i\cal{G}_-B\cal{G}_-B'\cal{G}_-) = -(\cal{G}_-B'\cal{G}_-B\cal{G}_-+\cal{G}_-B\cal{G}_-B'\cal{G}_-)$. Hence $D^2\Phi_G(y)[B,B'] = -\frac{1}{2}\sum_\epsi D^2\Phi_{\cal{G}_\epsi}(y)[B,B']$ is given by \eqref{DG-2}. The norm bounds follow from $\norm{\cal{G}_\pm} = \norm{\omega} \leq 1$, since $\cal{G}_\pm$ is normal with $|\cal{G}_\pm| = \omega$.
\end{proof}

\subsection{Regularity}
\label{subsec:regularity}

For any $Z,W,a,b \in M_n$, we put $H \ov{\mathrm{def}}{=} \widehat{a}$ and $B \ov{\mathrm{def}}{=} \widehat{b}$. By the chain rule, the derivatives of the integrand $I_s$ of \eqref{def-integrand} are, for any $s > 0$,
\begin{equation}
\label{chain-rule-Is}
\begin{split}
&D_Z^iD_W^jI_s(Z,W)[a_1,\ldots,a_i;b_1,\ldots,b_j] \\
&\qquad = s^{p-i-(p-1)j}\Tr\Big(D^i\Phi_f(x)[H_1,\ldots,H_i]D^j\Phi_G(y)[B_1,\ldots,B_j]\Big),
\end{split}
\end{equation}
where $x \ov{\mathrm{def}}{=} \frac{X}{s}$, $y \ov{\mathrm{def}}{=} \frac{Y}{s^{p-1}}$, $H_l \ov{\mathrm{def}}{=} \widehat{a_l}$, $B_l \ov{\mathrm{def}}{=} \widehat{b_l}$, $0 \leq i+j \leq 2$, and where $D^0\Phi$ denotes the function itself. Indeed $\frac{\d}{\d t}\frac{X+tH}{s} = \frac{H}{s}$ and $\frac{\d}{\d t}\frac{Y+tB}{s^{p-1}} = \frac{B}{s^{p-1}}$.

\begin{lemma}
\label{lem:regularity}
The integral \eqref{cor} defines a function $\cal{C} \co M_n \times M_n \to \R$ of class $C^1$. It is of class $C^2$ on the open set of pairs $(Z,W)$ with $W$ invertible, including pairs where $Z$ is singular. On these sets, the derivatives of $\cal{C}$ are obtained by differentiating under the integral.
\end{lemma}

\begin{proof}
Fix $\varrho \geq 1$ and consider the set $\cal{B}_\varrho$ of pairs $(Z,W)$ with $\norm{Z} \leq \varrho$ and $\norm{W} \leq \varrho$. We consider directions $a_l,b_l$ of operator norm at most one, so that $\norm{H_l},\norm{B_l} \leq 1$. Note that $\norm{\widehat{Z}} = \norm{Z}$ for any $Z \in M_n$ by Lemma \ref{lemma:dilation}. We use the trace bound $|\Tr(M)| \leq 2n\norm{M}$ for any $M \in M_{2n}$. Throughout the proof, $C$ denotes a constant depending on $n$, $p$, $\varrho$ and $\chi$, and on $\kappa$ where indicated.

\emph{Small scales $0 < s \leq 1$.} By Lemma \ref{lemma:Duhamel} and Lemma \ref{lemma:derivatives-G}, the derivatives of order at most two of $\Phi_f$ and $\Phi_G$ are bounded on all selfadjoint matrices, with bounds $\norm{f}_\infty,m_1,m_2$ and $1,1,2$. With \eqref{chain-rule-Is}, we obtain $|D_Z^iD_W^jI_s| \leq Cs^{p-i-(p-1)j}$, which gives the bounds $s^p$, $s^{p-1}$, $s$ and $s^{p-2}$ for $(i,j) = (0,0),(1,0),(0,1),(2,0)$. These four functions are integrable on $(0,1]$ against $\frac{\d s}{s}$ since $p > 2$. For the orders $(1,1)$ and $(0,2)$, the factor $s^{p-i-(p-1)j}$ is $1$ and $s^{2-p}$, which are not integrable. Assume therefore in addition that $|W| \geq \kappa I$ for some $\kappa > 0$. By Lemma \ref{lemma:dilation}, the eigenvalues $\mu$ of $Y$ then satisfy $|\mu| \geq \kappa$, hence the eigenvalues of $y = \frac{Y}{s^{p-1}}$ have modulus at least $\frac{\kappa}{s^{p-1}}$ and $\norm{\omega} = \max_\mu (1+\frac{\mu^2}{s^{2p-2}})^{-\frac{1}{2}} \leq \frac{s^{p-1}}{\kappa}$. By Lemma \ref{lemma:derivatives-G}, we obtain $\norm{D\Phi_G(y)[B]} \leq \frac{s^{2p-2}}{\kappa^2}$ and $\norm{D^2\Phi_G(y)[B_1,B_2]} \leq \frac{2s^{3p-3}}{\kappa^3}$. With \eqref{chain-rule-Is}, the orders $(1,1)$ and $(0,2)$ are bounded by $Cs^{2p-2}$ and $Cs^{2-p+3p-3} = Cs^{2p-1}$, which are integrable on $(0,1]$.

\emph{Large scales $s \geq s_\varrho$.} Put $s_\varrho \ov{\mathrm{def}}{=} (2\varrho)^{\frac{1}{p-1}}+2\varrho$. For $s \geq s_\varrho$, we have $\norm{x} \leq \frac{\varrho}{s} \leq \frac{1}{2}$ and $\norm{y} \leq \frac{\varrho}{s^{p-1}} \leq \frac{1}{2}$. On the set of selfadjoint matrices of norm less than one, $\Phi_f$ coincides with the polynomial $x \mapsto \sum_{j=2}^{2N_0} c_jx^j$, whose derivative of order $i \leq 2$ in directions of norm at most one has norm at most $\sum_j c_jj^i\norm{x}^{j-i} \leq C\norm{x}^{2-i}$, since $j \geq 2$ and $\norm{x} \leq 1$. On the set of selfadjoint matrices of norm at most $\frac{1}{2}$, we have the norm convergent expansion $G(y) = \sum_{l \geq 1} (-1)^{l+1}y^{2l}$, whose derivative of order $j \leq 2$ has norm at most $\sum_l (2l)^j\norm{y}^{2l-j} \leq C\norm{y}^{2-j}$. With \eqref{chain-rule-Is}, we obtain for $0 \leq i+j \leq 2$
$$
|D_Z^iD_W^jI_s|
\leq Cs^{p-i-(p-1)j}\Big(\frac{\varrho}{s}\Big)^{2-i}\Big(\frac{\varrho}{s^{p-1}}\Big)^{2-j}
= Cs^{p-2-2(p-1)}
= Cs^{-p},
$$
which is integrable on $[s_\varrho,\infty)$ against $\frac{\d s}{s}$. On the compact interval $[1,s_\varrho]$, all these derivatives are bounded.

\emph{Conclusion.} For each $s > 0$, the function $I_s$ is of class $C^2$ on $M_n \times M_n$ by Lemma \ref{lemma:Duhamel} and Lemma \ref{lemma:derivatives-G}, and its derivatives are continuous functions of $(s,Z,W)$. On $\cal{B}_\varrho$, the derivatives of order at most one are dominated by a function of $s$ which is integrable against $\frac{\d s}{s}$ on $(0,\infty)$. By the theorem of differentiation under the integral and by dominated convergence for the continuity of the derivatives, $\cal{C}$ is of class $C^1$ on the interior of $\cal{B}_\varrho$, for any $\varrho$. On the intersection of $\cal{B}_\varrho$ with the open set $\{|W| > \kappa I\}$, the same argument applies to the derivatives of order two. Since every pair with $W$ invertible has a neighbourhood of this form, $\cal{C}$ is of class $C^2$ on the set of such pairs.
\end{proof}

The dependence of the constants on the dimension $n$ in the previous proof is confined to the regularity assertion. It does not enter the estimates of Sections \ref{sec:one-scale} and \ref{sec:Bellman}.

\section{Estimates at a fixed scale}
\label{sec:one-scale}

\subsection{Setting}
\label{subsec:setting}

In this section, we fix $Z,W,a,b \in M_n$, a real number $\phi$ with $\cos\phi \geq 1-\frac{2}{p}$, that is $|\phi| \leq \phi_p$ modulo $2\pi$, and a scale $s > 0$. We put $h \ov{\mathrm{def}}{=} (a,b)$, so that $R_\phi h = (\e^{\i\phi}a,\e^{-\i\phi}b)$. We use the following notation.
\begin{itemize}
\item $X \ov{\mathrm{def}}{=} \widehat{Z}$, $Y \ov{\mathrm{def}}{=} \widehat{W}$, $H \ov{\mathrm{def}}{=} \widehat{a}$ and $B \ov{\mathrm{def}}{=} \widehat{b}$ are the hermitian dilations of \eqref{def-dilation}.
\item $x \ov{\mathrm{def}}{=} \frac{X}{s}$, $y \ov{\mathrm{def}}{=} \frac{Y}{s^{p-1}}$, $G_0 \ov{\mathrm{def}}{=} G(y)$ and $\omega \ov{\mathrm{def}}{=} (I+y^2)^{-\frac{1}{2}}$.
\item $H_\phi \ov{\mathrm{def}}{=} U_\phi H$ and $B_{-\phi} \ov{\mathrm{def}}{=} U_\phi^*B$, where $U_\phi$ is defined in \eqref{def-Uphi}. By Lemma \ref{lemma:dilation}, we have $H_\phi = \widehat{\e^{\i\phi}a}$ and $B_{-\phi} = \widehat{\e^{-\i\phi}b}$. In particular, these matrices are selfadjoint.
\end{itemize}
By Lemma \ref{lemma:dilation}, the matrices $G_0$ and $\omega$ are block diagonal, since they are even functions of $y$. Hence they commute with $U_\phi$. By \eqref{chain-rule-Is} with $(i,j) = (2,0),(1,1),(0,2)$, we have
\begin{align}
D^2I_s(Z,W)[h,R_\phi h]
={}& s^{p-2}\Tr\big(G_0D^2\Phi_f(x)[H,H_\phi]\big)
\label{second-variation-Is}
\\
&+\Tr\big(D\Phi_f(x)[H]D\Phi_G(y)[B_{-\phi}]\big)+\Tr\big(D\Phi_f(x)[H_\phi]D\Phi_G(y)[B]\big) \nonumber\\
&+s^{2-p}\Tr\big(f(x)D^2\Phi_G(y)[B,B_{-\phi}]\big). \nonumber
\end{align}
Indeed, the mixed terms have the factor $s^{p-1-(p-1)} = 1$ and the last term has the factor $s^{p-2(p-1)} = s^{2-p}$.

Let $0 < \delta < 1$ be a number which will be fixed in Lemma \ref{lemma:low} depending only on $p$. We denote by $L$ the spectral projection of $|x|$ associated with the interval $[0,\delta]$, and we put
\begin{equation}
\label{def-low-high}
H_0
\ov{\mathrm{def}}{=} LHL,
\quad
H_1
\ov{\mathrm{def}}{=} H-H_0,
\quad
V_j
\ov{\mathrm{def}}{=} H_0x^jG_0^{\frac{1}{2}} \ (j \geq 0),
\end{equation}
\begin{equation}
\label{def-T-R-N}
\mathscr{T}
\ov{\mathrm{def}}{=} \bigg(\sum_{j=0}^{N_0-1} \norm{V_j}_2^2\bigg)^{\frac{1}{2}},
\quad
\mathscr{R}
\ov{\mathrm{def}}{=} \norm{H_1}_2+\norm{H_0x^{N_0}}_2,
\quad
\mathscr{N}
\ov{\mathrm{def}}{=} \bnorm{\omega^{\frac{1}{2}}B\omega^{\frac{1}{2}}}_2.
\end{equation}
The quantity $\mathscr{T}$ measures the low spectral block of $H$ with respect to $x$, weighted by $G_0$, and the quantity $\mathscr{R}$ measures the remainder. We record some elementary facts.
\begin{enumerate}
\item[(a)] The projection $L$ commutes with $x$. By Lemma \ref{lemma:dilation}, it is block diagonal, hence it commutes with $U_\phi$. Since $H$ is off-diagonal and selfadjoint, the matrix $H_0$ is off-diagonal and selfadjoint. Consequently, $U_\phi H_0 = LU_\phi HL$ is selfadjoint by Lemma \ref{lemma:dilation}, and $H_0U_\phi = U_\phi^*H_0$. Moreover $H_\phi = U_\phi H_0+U_\phi H_1$ and $U_\phi H_1$ is selfadjoint.

\item[(b)] For any integer $b \geq 0$, we have $\norm{Lx^bL} = \norm{(xL)^b} \leq \delta^b$, since the eigenvalues of $xL$ have modulus at most $\delta$.

\item[(c)] For any integer $j \geq N_0$, we have $H_0x^j = H_0x^{N_0}Lx^{j-N_0}$ since $H_0 = H_0L$ and $L$ commutes with $x$. Since $\norm{G_0} \leq 1$, we deduce that
\begin{equation}
\label{high-moments}
\norm{V_j}_2
\leq \norm{H_0x^{N_0}}_2\norm{Lx^{j-N_0}}\norm{G_0^{\frac{1}{2}}}
\leq \delta^{j-N_0}\mathscr{R}.
\end{equation}

\item[(d)] Since $x$ is off-diagonal, Lemma \ref{lemma:dilation} gives $x^lU_\phi = U_{(-1)^l\phi}x^l$ for any integer $l \geq 0$.
\end{enumerate}

\subsection{The moment estimate on the low spectral block}
\label{subsec:low}

Consider the real symmetric Hankel matrix
\begin{equation}
\label{def-Gamma}
\Gamma
\ov{\mathrm{def}}{=} \big[c_{l_1+l_2+2}\big]_{0 \leq l_1,l_2 \leq N_0-1}
= \bigg[\frac{1}{2}\int_{-1}^1 u^{l_1+l_2} \d u\bigg]_{0 \leq l_1,l_2 \leq N_0-1}.
\end{equation}
For any $\xi \in \Cbb^{N_0}$, we have $\xi^*\Gamma\xi = \frac{1}{2}\int_{-1}^1 |\sum_{l=0}^{N_0-1} \xi_lu^l|^2 \d u$, which is positive if $\xi \neq 0$ by the linear independence of the monomials on $[-1,1]$. We denote by $\gamma_{N_0} > 0$ the least eigenvalue of $\Gamma$. We also put
\begin{equation}
\label{def-KN0}
K_{N_0}
\ov{\mathrm{def}}{=} \sum_{j=2}^{2N_0} c_jj(j-1).
\end{equation}

\begin{lemma}
\label{lemma:low}
Put $k_p \ov{\mathrm{def}}{=} (1-\frac{2}{p})\gamma_{N_0}$, $\delta \ov{\mathrm{def}}{=} \min\{\frac{1}{2},\frac{k_p}{2K_{N_0}}\}$ and $C_p^{\mathrm{low}} \ov{\mathrm{def}}{=} K_{N_0}+\frac{K_{N_0}^2}{2k_p}$. With the notation of Section \ref{subsec:setting}, we have
\begin{equation}
\label{low}
\Tr\big(G_0D^2\Phi_f(x)[H_0,U_\phi H_0]\big)
\geq k_p\mathscr{T}^2-C_p^{\mathrm{low}}\mathscr{R}^2.
\end{equation}
\end{lemma}

\begin{proof}
Put $K_0 \ov{\mathrm{def}}{=} U_\phi H_0$. Let $(e_i)$ be an orthonormal basis of eigenvectors of $x$ with eigenvalues $\lambda_i$. By (a), the entries $(H_0)_{il}$ and $(K_0)_{il}$ vanish unless $|\lambda_i| \leq \delta$ and $|\lambda_l| \leq \delta$. Hence, in the formula \eqref{DK-2} for $D^2\Phi_f(x)[H_0,K_0]_{ij}$, only the divided differences $f^{[2]}(\lambda_i,\lambda_l,\lambda_j)$ with $\lambda_i,\lambda_l,\lambda_j \in [-\delta,\delta]$ contribute. On the open interval $(-1,1)$, the function $f$ coincides with the polynomial $P \ov{\mathrm{def}}{=} \sum_{j=2}^{2N_0} c_jx^j$, hence by \eqref{divided-2} these divided differences of $f$ and $P$ coincide. Consequently $D^2\Phi_f(x)[H_0,K_0] = D^2\Phi_P(x)[H_0,K_0]$, and by the proof of Lemma \ref{lemma:DK}, we obtain
\begin{equation}
\label{low-expansion}
\Tr\big(G_0D^2\Phi_f(x)[H_0,K_0]\big)
= \sum_{j=2}^{2N_0} c_j\sum_{j_1+j_2+j_3=j-2} \tau(j_1,j_2,j_3),
\end{equation}
where for nonnegative integers $j_1,j_2,j_3$, we put
$$
\tau(j_1,j_2,j_3)
\ov{\mathrm{def}}{=} \Tr\big(G_0x^{j_1}H_0x^{j_2}K_0x^{j_3}\big)+\Tr\big(G_0x^{j_1}K_0x^{j_2}H_0x^{j_3}\big).
$$

\emph{The terms with $j_2 = 0$.} By (a), we have $H_0K_0+K_0H_0 = H_0U_\phi H_0+U_\phi H_0H_0 = U_\phi^*H_0^2+U_\phi H_0^2 = 2\cos(\phi)H_0^2$, since $U_\phi+U_\phi^* = 2\cos(\phi) I$. Hence
$$
\tau(j_1,0,j_3)
= 2\cos(\phi)\Tr\big(G_0x^{j_1}H_0^2x^{j_3}\big)
= 2\cos(\phi)\Tr\big(V_{j_1}^*V_{j_3}\big),
$$
where we used $V_{j_1}^*V_{j_3} = G_0^{\frac{1}{2}}x^{j_1}H_0H_0x^{j_3}G_0^{\frac{1}{2}}$ and the cyclicity of the trace. In the double sum of \eqref{low-expansion}, each pair $(j_1,j_3)$ with $0 \leq j_1,j_3 \leq N_0-1$ appears exactly once with $j_2 = 0$, namely for $j = j_1+j_3+2 \leq 2N_0$. The sum of the corresponding terms is
\begin{align*}
2\cos(\phi)\sum_{l_1,l_2=0}^{N_0-1} c_{l_1+l_2+2}\Tr\big(V_{l_1}^*V_{l_2}\big)
&= 2\cos(\phi)\sum_{\alpha,\beta} \sum_{l_1,l_2=0}^{N_0-1} \Gamma_{l_1l_2}\ovl{(V_{l_1})_{\alpha\beta}}(V_{l_2})_{\alpha\beta} \\
&\geq 2\cos(\phi)\gamma_{N_0}\sum_{l=0}^{N_0-1} \norm{V_l}_2^2,
\end{align*}
where $(V_l)_{\alpha\beta}$ denote the entries of $V_l$ and where we applied, for each pair of indices $(\alpha,\beta)$, the inequality $\xi^*\Gamma\xi \geq \gamma_{N_0}\norm{\xi}^2$ to the vector $\xi = ((V_l)_{\alpha\beta})_{0 \leq l \leq N_0-1}$. Since $\cos\phi \geq 1-\frac{2}{p}$, this sum is at least $2k_p\mathscr{T}^2$.

\emph{The other terms.} Consider integers $j_1,j_2,j_3 \geq 0$. Since $H_0 = H_0L = LH_0$ and $L$ commutes with $x$ and $U_\phi$, we have
$$
\Tr\big(G_0x^{j_1}H_0x^{j_2}K_0x^{j_3}\big)
= \Tr\big(G_0^{\frac{1}{2}}x^{j_1}H_0 \cdot Lx^{j_2}L \cdot U_\phi H_0x^{j_3}G_0^{\frac{1}{2}}\big)
= \Tr\big(V_{j_1}^* \cdot Lx^{j_2}L \cdot U_\phi V_{j_3}\big).
$$
By \eqref{CS-trace} and (b), the modulus of this trace is at most $\delta^{j_2}\norm{V_{j_1}}_2\norm{V_{j_3}}_2$. For the second trace in $\tau(j_1,j_2,j_3)$, we use (d) and the fact that $G_0^{\frac{1}{2}}$ commutes with $U_{\pm\phi}$, which give $G_0^{\frac{1}{2}}x^{j_1}K_0 = U_{(-1)^{j_1}\phi}G_0^{\frac{1}{2}}x^{j_1}H_0 = U_{(-1)^{j_1}\phi}V_{j_1}^*$. In the same way, we obtain $|\Tr(G_0x^{j_1}K_0x^{j_2}H_0x^{j_3})| \leq \delta^{j_2}\norm{V_{j_1}}_2\norm{V_{j_3}}_2$. Hence
$$
|\tau(j_1,j_2,j_3)|
\leq 2\delta^{j_2}\norm{V_{j_1}}_2\norm{V_{j_3}}_2.
$$
Put $v_l \ov{\mathrm{def}}{=} \norm{V_l}_2$ for $l \geq 0$. If $l \leq N_0-1$, then $v_l \leq \mathscr{T}$, and if $l \geq N_0$, then $v_l \leq \mathscr{R}$ by \eqref{high-moments}. Consider a triple $(j_1,j_2,j_3)$ which does not satisfy both $j_2 = 0$ and $j_1,j_3 \leq N_0-1$. If $j_2 \geq 1$ and $j_1,j_3 \leq N_0-1$, then $\delta^{j_2}v_{j_1}v_{j_3} \leq \delta\mathscr{T}^2$. If exactly one of $j_1,j_3$ is at least $N_0$, then $\delta^{j_2}v_{j_1}v_{j_3} \leq \mathscr{R}\mathscr{T}$. If both are at least $N_0$, then $\delta^{j_2}v_{j_1}v_{j_3} \leq \mathscr{R}^2$. Since the number of triples $(j_1,j_2,j_3)$ of nonnegative integers with $j_1+j_2+j_3 = j-2$ is $\frac{j(j-1)}{2}$, the sum of the remaining terms of \eqref{low-expansion} has modulus at most
$$
\sum_{j=2}^{2N_0} c_j\frac{j(j-1)}{2}2\big(\delta\mathscr{T}^2+\mathscr{R}\mathscr{T}+\mathscr{R}^2\big)
\ov{\eqref{def-KN0}}{=} K_{N_0}\big(\delta\mathscr{T}^2+\mathscr{R}\mathscr{T}+\mathscr{R}^2\big).
$$

\emph{Conclusion.} We obtain $\Tr(G_0D^2\Phi_f(x)[H_0,K_0]) \geq 2k_p\mathscr{T}^2-K_{N_0}(\delta\mathscr{T}^2+\mathscr{R}\mathscr{T}+\mathscr{R}^2)$. By the choice of $\delta$, we have $K_{N_0}\delta \leq \frac{k_p}{2}$. By Young's inequality, we have $K_{N_0}\mathscr{R}\mathscr{T} \leq \frac{k_p}{2}\mathscr{T}^2+\frac{K_{N_0}^2}{2k_p}\mathscr{R}^2$. This gives \eqref{low}.
\end{proof}

From now on, $\delta$ is fixed as in Lemma \ref{lemma:low}. It depends only on $p$.

\subsection{Mixed spectral blocks}
\label{subsec:mixed}

The next lemma controls the transport of the low block by the unitary group of $x$.

\begin{lemma}
\label{lemma:transport}
For any $v \in \R$, we have
\begin{equation}
\label{transport}
\bnorm{H_0\e^{\i vx}G_0^{\frac{1}{2}}}_2
\leq \sum_{j=0}^{N_0-1} \frac{|v|^j}{j!}\norm{V_j}_2+\frac{|v|^{N_0}}{N_0!}\norm{H_0x^{N_0}}_2
\leq (1+|v|)^{N_0}\big(\sqrt{N_0}\mathscr{T}+\mathscr{R}\big).
\end{equation}
Consequently, for any $K \in \{H,H_\phi\}$, we have $\norm{K\e^{\i vx}G_0^{\frac{1}{2}}}_2 \leq 2\sqrt{N_0}(1+|v|)^{N_0}(\mathscr{T}+\mathscr{R})$, and the same bound holds for $\norm{K_0\e^{\i vx}G_0^{\frac{1}{2}}}_2$ with $K_0 \in \{H_0,U_\phi H_0\}$.
\end{lemma}

\begin{proof}
For any real number $t$, put $\rho(t) \ov{\mathrm{def}}{=} \e^{\i t}-\sum_{j=0}^{N_0-1} \frac{(\i t)^j}{j!}$. By Taylor's formula with integral remainder, we have $|\rho(t)| \leq \frac{|t|^{N_0}}{N_0!}$. Hence the function $\sigma(t) \ov{\mathrm{def}}{=} t^{-N_0}\rho(t)$ for $t \neq 0$, extended by continuity with $\sigma(0) \ov{\mathrm{def}}{=} \frac{\i^{N_0}}{N_0!}$, satisfies $|\sigma(t)| \leq \frac{1}{N_0!}$ for any $t \in \R$. By the spectral calculus, we have
$$
\e^{\i vx}
= \sum_{j=0}^{N_0-1} \frac{(\i v)^j}{j!}x^j+v^{N_0}x^{N_0}\sigma(vx).
$$
Multiplying by $H_0$ on the left and by $G_0^{\frac{1}{2}}$ on the right, we obtain
$$
H_0\e^{\i vx}G_0^{\frac{1}{2}}
= \sum_{j=0}^{N_0-1} \frac{(\i v)^j}{j!}V_j+v^{N_0}H_0x^{N_0}\sigma(vx)G_0^{\frac{1}{2}}.
$$
Since $\norm{\sigma(vx)} \leq \frac{1}{N_0!}$ and $\norm{G_0^{\frac{1}{2}}} \leq 1$, the Hilbert--Schmidt norm of the last term is at most $\frac{|v|^{N_0}}{N_0!}\norm{H_0x^{N_0}}_2$. This gives the first inequality of \eqref{transport}. The second follows from $\frac{|v|^j}{j!} \leq (1+|v|)^{N_0}$ for $0 \leq j \leq N_0$ and from the Cauchy--Schwarz inequality $\sum_{j=0}^{N_0-1} \norm{V_j}_2 \leq \sqrt{N_0}\mathscr{T}$.

The left multiplication by the unitary $U_\phi$ does not change Hilbert--Schmidt norms, which gives the bound for $K_0 = U_\phi H_0$. Moreover, $\norm{H_1\e^{\i vx}G_0^{\frac{1}{2}}}_2 \leq \norm{H_1}_2 \leq \mathscr{R}$ and $\norm{U_\phi H_1\e^{\i vx}G_0^{\frac{1}{2}}}_2 \leq \mathscr{R}$. Since $H = H_0+H_1$ and $H_\phi = U_\phi H_0+U_\phi H_1$ and $\sqrt{N_0} \geq 1$, we obtain the bound for $K \in \{H,H_\phi\}$.
\end{proof}

\begin{lemma}
\label{lemma:first-second}
Put $C_p^{(1)} \ov{\mathrm{def}}{=} 2\sqrt{N_0}m_{N_0+1}$ and $C_p^{(2)} \ov{\mathrm{def}}{=} C_p^{\mathrm{low}}+3m_{N_0+2}+\frac{2N_0m_{N_0+2}^2}{k_p}$, where the numbers $m_k$ are defined in \eqref{def-mk}. For any $K \in \{H,H_\phi\}$, we have
\begin{align}
\bnorm{D\Phi_f(x)[K]G_0^{\frac{1}{2}}}_2
&\leq C_p^{(1)}\big(\mathscr{T}+\mathscr{R}\big),
\label{first}
\\
\Tr\big(G_0D^2\Phi_f(x)[H,H_\phi]\big)
&\geq \frac{k_p}{2}\mathscr{T}^2-C_p^{(2)}\mathscr{R}^2.
\label{second}
\end{align}
\end{lemma}

\begin{proof}
By Lemma \ref{lemma:Duhamel}, we have
$$
D\Phi_f(x)[K]G_0^{\frac{1}{2}}
= \frac{1}{2\pi}\int_\R \hat{f}(\xi)\i\xi\int_0^1 \e^{\i\xi tx}K\e^{\i\xi(1-t)x}G_0^{\frac{1}{2}} \d t \d \xi.
$$
Since $\e^{\i\xi tx}$ is unitary, Lemma \ref{lemma:transport} gives $\norm{\e^{\i\xi tx}K\e^{\i\xi(1-t)x}G_0^{\frac{1}{2}}}_2 \leq 2\sqrt{N_0}(1+|\xi|)^{N_0}(\mathscr{T}+\mathscr{R})$ for any $t \in [0,1]$. Integrating, we obtain \eqref{first}.

Now, we prove \eqref{second}. By bilinearity, we have
\begin{align*}
D^2\Phi_f(x)[H,H_\phi]
&= D^2\Phi_f(x)[H_0,U_\phi H_0]+D^2\Phi_f(x)[H_0,U_\phi H_1] \\
&\qquad +D^2\Phi_f(x)[H_1,U_\phi H_0]+D^2\Phi_f(x)[H_1,U_\phi H_1].
\end{align*}
The first term of this sum is estimated by Lemma \ref{lemma:low}. Consider one of the three other terms $D^2\Phi_f(x)[K_1,K_2]$, where at least one of $K_1,K_2$ belongs to $\{H_1,U_\phi H_1\}$. By Lemma \ref{lemma:Duhamel}, $\Tr(G_0D^2\Phi_f(x)[K_1,K_2])$ is equal to
$$
\frac{1}{2\pi}\int_\R \hat{f}(\xi)(\i\xi)^2\int_{\Delta_2} \Big(\Tr\big(G_0\e^{\i v_0x}K_1\e^{\i v_1x}K_2\e^{\i v_2x}\big)+\Tr\big(G_0\e^{\i v_0x}K_2\e^{\i v_1x}K_1\e^{\i v_2x}\big)\Big) \d t_1 \d t_2 \d \xi,
$$
where $v_k \ov{\mathrm{def}}{=} \xi t_k$ satisfies $|v_k| \leq |\xi|$. Let $K,K'$ be two selfadjoint matrices. Using the cyclicity of the trace and \eqref{CS-trace} with $X_1 = K\e^{-\i v_0x}G_0^{\frac{1}{2}}$, $M = \e^{\i v_1x}$ and $X_2 = K'\e^{\i v_2x}G_0^{\frac{1}{2}}$, we obtain
\begin{align*}
\big|\Tr\big(G_0\e^{\i v_0x}K\e^{\i v_1x}K'\e^{\i v_2x}\big)\big|
&= \big|\Tr\big(G_0^{\frac{1}{2}}\e^{\i v_0x}K \cdot \e^{\i v_1x} \cdot K'\e^{\i v_2x}G_0^{\frac{1}{2}}\big)\big| \\
&\leq \bnorm{K\e^{-\i v_0x}G_0^{\frac{1}{2}}}_2\bnorm{K'\e^{\i v_2x}G_0^{\frac{1}{2}}}_2.
\end{align*}
If $K \in \{H_0,U_\phi H_0\}$, the corresponding factor is at most $(1+|\xi|)^{N_0}(\sqrt{N_0}\mathscr{T}+\mathscr{R})$ by Lemma \ref{lemma:transport}. If $K \in \{H_1,U_\phi H_1\}$, it is at most $\norm{H_1}_2 \leq \mathscr{R}$. Since the area of $\Delta_2$ is $\frac{1}{2}$, the sum of the three terms considered has modulus at most
$$
\frac{1}{2\pi}\int_\R |\hat{f}(\xi)||\xi|^2 \Big(2(1+|\xi|)^{N_0}\big(\sqrt{N_0}\mathscr{T}+\mathscr{R}\big)\mathscr{R}+\mathscr{R}^2\Big) \d \xi
\leq m_{N_0+2}\big(2\sqrt{N_0}\mathscr{T}\mathscr{R}+3\mathscr{R}^2\big).
$$
With \eqref{low}, we obtain $\Tr(G_0D^2\Phi_f(x)[H,H_\phi]) \geq k_p\mathscr{T}^2-(C_p^{\mathrm{low}}+3m_{N_0+2})\mathscr{R}^2-2\sqrt{N_0}m_{N_0+2}\mathscr{T}\mathscr{R}$. By Young's inequality, we have $2\sqrt{N_0}m_{N_0+2}\mathscr{T}\mathscr{R} \leq \frac{k_p}{2}\mathscr{T}^2+\frac{2N_0m_{N_0+2}^2}{k_p}\mathscr{R}^2$. This gives \eqref{second}.
\end{proof}

\subsection{The other variable}
\label{subsec:other}

\begin{lemma}
\label{lemma:other-variable}
For any selfadjoint matrix $K \in M_{2n}$, we have
\begin{equation}
\label{other-variable}
\big|\Tr\big(KD\Phi_G(y)[B]\big)\big|
\leq 2\bnorm{KG_0^{\frac{1}{2}}}_2\mathscr{N}
\quad \text{and} \quad
\big|\Tr\big(KD\Phi_G(y)[B_{-\phi}]\big)\big|
\leq 2\bnorm{KG_0^{\frac{1}{2}}}_2\mathscr{N}.
\end{equation}
Moreover, we have
\begin{equation}
\label{resolvent-pairing}
\big|\Tr\big(f(x)D^2\Phi_G(y)[B,B_{-\phi}]\big)\big|
\leq 2\norm{f}_\infty\mathscr{N}^2.
\end{equation}
\end{lemma}

\begin{proof}
Since $\omega$ commutes with $U_\phi$, we have $\norm{\omega^{\frac{1}{2}}B_{-\phi}\omega^{\frac{1}{2}}}_2 = \norm{U_\phi^*\omega^{\frac{1}{2}}B\omega^{\frac{1}{2}}}_2 = \mathscr{N}$. Hence it suffices to prove the first inequality of \eqref{other-variable} for an arbitrary selfadjoint matrix $B$, with $\mathscr{N} = \norm{\omega^{\frac{1}{2}}B\omega^{\frac{1}{2}}}_2$. By \eqref{DG-1}, we have $D\Phi_G(y)[B] = \omega^2yB\omega^2+\omega^2By\omega^2$. Since $\omega$ commutes with $y$, we have $\omega^2yB\omega^2 = (y\omega)(\omega B\omega)\omega$, hence
$$
\Tr\big(K\omega^2yB\omega^2\big)
= \Tr\big(\omega K(y\omega) \cdot (\omega B\omega)\big).
$$
By the Cauchy--Schwarz inequality for the Hilbert--Schmidt inner product, the modulus of this trace is at most $\norm{\omega Ky\omega}_2\norm{\omega B\omega}_2 \leq \norm{Ky\omega}_2\norm{\omega B\omega}_2$. Since $(y\omega)(y\omega)^* = y^2\omega^2 = G_0$ by \eqref{G-resolvents}, we have $\norm{Ky\omega}_2^2 = \Tr(Ky\omega\omega yK) = \Tr(KG_0K) = \norm{KG_0^{\frac{1}{2}}}_2^2$. Moreover, $\norm{\omega B\omega}_2 = \norm{\omega^{\frac{1}{2}}(\omega^{\frac{1}{2}}B\omega^{\frac{1}{2}})\omega^{\frac{1}{2}}}_2 \leq \mathscr{N}$ since $\norm{\omega} \leq 1$. Finally, the adjoint of $K\omega^2yB\omega^2$ is $\omega^2By\omega^2K$, whose trace is $\Tr(K\omega^2By\omega^2)$. Hence the second summand has trace equal to the complex conjugate of the first one. This proves \eqref{other-variable}.

Now, we prove \eqref{resolvent-pairing}. Fix $\epsi \in \{+,-\}$ and put $\cal{G} \ov{\mathrm{def}}{=} \cal{G}_\epsi$. The matrix $\cal{G}$ is a function of $y$, hence normal and commuting with $\omega$, and $|\cal{G}| = \omega$. Thus $\cal{G} = \upsilon\omega = \omega^{\frac{1}{2}}\upsilon\omega^{\frac{1}{2}}$ for a unitary $\upsilon$ which is a function of $y$. For any selfadjoint $B'$ with $\norm{\omega^{\frac{1}{2}}B'\omega^{\frac{1}{2}}}_2 = \mathscr{N}$, we obtain
$$
\cal{G}B\cal{G}B'\cal{G}
= \big(\cal{G}B\omega^{\frac{1}{2}}\big)\upsilon\big(\omega^{\frac{1}{2}}B'\cal{G}\big).
$$
By H\"older's inequality, its trace norm is at most $\norm{\cal{G}B\omega^{\frac{1}{2}}}_2\norm{\omega^{\frac{1}{2}}B'\cal{G}}_2$. We have $\norm{\cal{G}B\omega^{\frac{1}{2}}}_2 = \norm{\upsilon\omega^{\frac{1}{2}}(\omega^{\frac{1}{2}}B\omega^{\frac{1}{2}})}_2 \leq \mathscr{N}$ and $\norm{\omega^{\frac{1}{2}}B'\cal{G}}_2 = \norm{(\omega^{\frac{1}{2}}B'\omega^{\frac{1}{2}})\omega^{\frac{1}{2}}\upsilon}_2 \leq \mathscr{N}$. The same bound holds after exchanging $B$ and $B'$. With $B' = B_{-\phi}$, \eqref{DG-2} gives $\norm{D^2\Phi_G(y)[B,B_{-\phi}]}_1 \leq \frac{1}{2} \cdot 2 \cdot 2\mathscr{N}^2 = 2\mathscr{N}^2$. Since $|\Tr(f(x)M)| \leq \norm{f(x)}\norm{M}_1 \leq \norm{f}_\infty\norm{M}_1$ for any $M \in M_{2n}$, we obtain \eqref{resolvent-pairing}.
\end{proof}

\subsection{The lower bound at a fixed scale}
\label{subsec:scale}

\begin{prop}
\label{prop:scale}
Put $k \ov{\mathrm{def}}{=} \frac{k_p}{8}$, $C_p^{(3)} \ov{\mathrm{def}}{=} C_p^{(2)}+\frac{k_p}{2}$ and $C_p^{(4)} \ov{\mathrm{def}}{=} \frac{32(C_p^{(1)})^2}{k_p}+2\norm{f}_\infty$. With the notation of Section \ref{subsec:setting}, we have
\begin{equation}
\label{scale}
D^2I_s(Z,W)[h,R_\phi h]
\geq ks^{p-2}\Tr\big(H^2G_0\big)-C_p^{(3)}s^{p-2}\mathscr{R}^2-C_p^{(4)}s^{2-p}\mathscr{N}^2.
\end{equation}
\end{prop}

\begin{proof}
We estimate the three lines of \eqref{second-variation-Is}. The first line is at least $s^{p-2}(\frac{k_p}{2}\mathscr{T}^2-C_p^{(2)}\mathscr{R}^2)$ by \eqref{second}. The matrices $D\Phi_f(x)[H]$ and $D\Phi_f(x)[H_\phi]$ are selfadjoint, since $f$ is real and $H,H_\phi$ are selfadjoint. By \eqref{other-variable} and \eqref{first}, the modulus of the second line is at most $4C_p^{(1)}(\mathscr{T}+\mathscr{R})\mathscr{N}$. By \eqref{resolvent-pairing}, the modulus of the third line is at most $2\norm{f}_\infty s^{2-p}\mathscr{N}^2$. By Young's inequality, we have
\begin{align*}
4C_p^{(1)}(\mathscr{T}+\mathscr{R})\mathscr{N}
&\leq \frac{k_p}{8}s^{p-2}(\mathscr{T}+\mathscr{R})^2+\frac{32(C_p^{(1)})^2}{k_p}s^{2-p}\mathscr{N}^2 \\
&\leq \frac{k_p}{4}s^{p-2}\big(\mathscr{T}^2+\mathscr{R}^2\big)+\frac{32(C_p^{(1)})^2}{k_p}s^{2-p}\mathscr{N}^2.
\end{align*}
We deduce that
$$
D^2I_s(Z,W)[h,R_\phi h]
\geq \frac{k_p}{4}s^{p-2}\mathscr{T}^2-\Big(C_p^{(2)}+\frac{k_p}{4}\Big)s^{p-2}\mathscr{R}^2-C_p^{(4)}s^{2-p}\mathscr{N}^2.
$$
Finally, we have $\Tr(H^2G_0) = \norm{HG_0^{\frac{1}{2}}}_2^2$ and
$$
\bnorm{HG_0^{\frac{1}{2}}}_2
\leq \bnorm{H_0G_0^{\frac{1}{2}}}_2+\bnorm{H_1G_0^{\frac{1}{2}}}_2
\leq \norm{V_0}_2+\norm{H_1}_2
\leq \mathscr{T}+\mathscr{R}.
$$
Hence $\Tr(H^2G_0) \leq 2\mathscr{T}^2+2\mathscr{R}^2$, that is $\frac{k_p}{4}\mathscr{T}^2 \geq \frac{k_p}{8}\Tr(H^2G_0)-\frac{k_p}{4}\mathscr{R}^2$. This proves \eqref{scale}.
\end{proof}

\section{Integration in scale and the Bellman inequality}
\label{sec:Bellman}

\subsection{Integration in the scale variable}
\label{subsec:integration}

We keep the notation of Section \ref{subsec:setting}, and we now let the scale $s$ vary. The quantities $\mathscr{R}$ and $\mathscr{N}$ of \eqref{def-T-R-N} become functions $\mathscr{R}(s)$ and $\mathscr{N}(s)$ of $s > 0$. For any $Z,W,a \in M_n$, we put
\begin{equation}
\label{def-S}
\mathscr{S}(W;a)
\ov{\mathrm{def}}{=} \Tr\big(H^2|Y|^{2-q}\big)
= \Tr\big(aa^*|W^*|^{2-q}\big)+\Tr\big(a^*a|W|^{2-q}\big),
\end{equation}
where the second equality follows from $H^2 = \diag(aa^*,a^*a)$ and $|Y| = \diag(|W^*|,|W|)$, see Lemma \ref{lemma:dilation}. Recall the constants $c_r^\flat$ of Lemma \ref{lemma:energy} and $\delta$ of Lemma \ref{lemma:low}.

\begin{lemma}
\label{lemma:scale-integrals}
Let $Z,W,a,b \in M_n$.
\begin{enumerate}
\item Put $C_p^{(5)} \ov{\mathrm{def}}{=} \frac{8}{p}\big(\frac{\delta^{2-p}}{p-2}+\frac{\delta^{2N_0+2-p}}{2N_0+2-p}\big)$. We have
\begin{equation}
\label{integral-R}
\int_0^\infty s^{p-2}\mathscr{R}(s)^2\frac{\d s}{s}
\leq C_p^{(5)}\cal{E}_p(Z;a).
\end{equation}

\item Assume that $W$ is invertible and put $C_p^{(6)} \ov{\mathrm{def}}{=} \frac{p-1}{(p-2)c_q^\flat}$. We have
\begin{equation}
\label{integral-N}
\int_0^\infty s^{2-p}\mathscr{N}(s)^2\frac{\d s}{s}
\leq C_p^{(6)}\cal{E}_q(W;b).
\end{equation}

\item Put $\varkappa_p \ov{\mathrm{def}}{=} \int_0^\infty \frac{u^{p-3}}{1+u^{2p-2}} \d u$, which is finite since $p > 2$. The change of variables $u \mapsto \frac{1}{u}$ shows that $\varkappa_p$ is equal to the constant $K_p$ of Lemma \ref{lemma:correction-elementary}. We have
\begin{equation}
\label{integral-S}
\int_0^\infty s^{p-2}\Tr\bigg(H^2G\bigg(\frac{Y}{s^{p-1}}\bigg)\bigg)\frac{\d s}{s}
= \varkappa_p\mathscr{S}(W;a).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
1. Let $(e_i)$ be an orthonormal basis of eigenvectors of $X$ with eigenvalues $\lambda_i$. It is also an eigenbasis of $x = \frac{X}{s}$ for any $s > 0$, with eigenvalues $\frac{\lambda_i}{s}$, and the numbers $M_{ij} = \max\{|\lambda_i|,|\lambda_j|\}$ of \eqref{def-Mij} do not depend on $s$. The projection $L$ is the orthogonal projection onto the span of the vectors $e_i$ with $|\lambda_i| \leq \delta s$. Hence, in this basis, $(H_1)_{ij} = H_{ij}$ if $M_{ij} > \delta s$ and $(H_1)_{ij} = 0$ otherwise, while $(H_0x^{N_0})_{ij} = H_{ij}(\frac{\lambda_j}{s})^{N_0}$ if $M_{ij} \leq \delta s$ and $(H_0x^{N_0})_{ij} = 0$ otherwise. We deduce that
$$
\norm{H_1}_2^2
= \sum_{i,j} |H_{ij}|^2\mathbf{1}_{\{s < \frac{M_{ij}}{\delta}\}},
\quad
\bnorm{H_0x^{N_0}}_2^2
\leq \sum_{i,j} |H_{ij}|^2\Big(\frac{M_{ij}}{s}\Big)^{2N_0}\mathbf{1}_{\{s \geq \frac{M_{ij}}{\delta}\}},
$$
where the terms with $M_{ij} = 0$ vanish in both sums. For $M_{ij} > 0$, we have
$$
\int_0^{\frac{M_{ij}}{\delta}} s^{p-2}\frac{\d s}{s}
= \frac{\delta^{2-p}}{p-2}M_{ij}^{p-2}
\quad \text{and} \quad
\int_{\frac{M_{ij}}{\delta}}^\infty s^{p-2}\Big(\frac{M_{ij}}{s}\Big)^{2N_0}\frac{\d s}{s}
= \frac{\delta^{2N_0+2-p}}{2N_0+2-p}M_{ij}^{p-2},
$$
where the second integral converges since $2N_0 > p-2$. Since $\mathscr{R}^2 \leq 2\norm{H_1}_2^2+2\norm{H_0x^{N_0}}_2^2$, we obtain
$$
\int_0^\infty s^{p-2}\mathscr{R}(s)^2\frac{\d s}{s}
\leq 2\Big(\frac{\delta^{2-p}}{p-2}+\frac{\delta^{2N_0+2-p}}{2N_0+2-p}\Big)\sum_{i,j} M_{ij}^{p-2}|H_{ij}|^2.
$$
By Lemma \ref{lemma:energy} with $r = p$ and $c_p^\flat = \frac{p}{4}$, the last sum is at most $\frac{4}{p}\cal{E}_p(Z;a)$. This proves \eqref{integral-R}.

2. Let $(e_i)$ be an orthonormal basis of eigenvectors of $Y$ with eigenvalues $\mu_i$, which are nonzero since $W$ is invertible, and let $M_{ij} \ov{\mathrm{def}}{=} \max\{|\mu_i|,|\mu_j|\} > 0$. Put $\varsigma \ov{\mathrm{def}}{=} s^{p-1}$. In this basis, $\omega$ is diagonal with entries $\omega_i = (1+\frac{\mu_i^2}{\varsigma^2})^{-\frac{1}{2}}$, which satisfy $\omega_i \leq \min\{1,\frac{\varsigma}{|\mu_i|}\}$. Hence
$$
\mathscr{N}(s)^2
= \sum_{i,j} \omega_i\omega_j|B_{ij}|^2
\leq \sum_{i,j} \min\Big\{1,\frac{\varsigma}{M_{ij}}\Big\}|B_{ij}|^2,
$$
since both factors are at most one and the factor associated with the eigenvalue of larger modulus is at most $\frac{\varsigma}{M_{ij}}$. We have $s^{2-p} = \varsigma^{\frac{2-p}{p-1}} = \varsigma^{q-2}$ and $\frac{\d s}{s} = \frac{1}{p-1}\frac{\d\varsigma}{\varsigma}$. For any $M > 0$, we have
\begin{align*}
\frac{1}{p-1}\int_0^\infty \varsigma^{q-2}\min\Big\{1,\frac{\varsigma}{M}\Big\}\frac{\d\varsigma}{\varsigma}
&= \frac{1}{p-1}\bigg(\frac{1}{M}\int_0^M \varsigma^{q-2} \d \varsigma+\int_M^\infty \varsigma^{q-3} \d \varsigma\bigg) \\
&= \frac{1}{p-1}\Big(\frac{1}{q-1}+\frac{1}{2-q}\Big)M^{q-2},
\end{align*}
where the convergence uses both $q > 1$ and $q < 2$. Since $\frac{1}{q-1} = p-1$ and $(p-1)(2-q) = p-2$, the last coefficient is $1+\frac{1}{p-2} = \frac{p-1}{p-2}$. With Lemma \ref{lemma:energy} for $r = q$, we obtain
$$
\int_0^\infty s^{2-p}\mathscr{N}(s)^2\frac{\d s}{s}
\leq \frac{p-1}{p-2}\sum_{i,j} M_{ij}^{q-2}|B_{ij}|^2
\leq \frac{p-1}{(p-2)c_q^\flat}\cal{E}_q(W;b).
$$

3. In an orthonormal eigenbasis of $Y$ with eigenvalues $\mu_i$, the matrix $G(\frac{Y}{s^{p-1}})$ is diagonal with entries $G(\frac{\mu_i}{s^{p-1}})$. If $\mu_i = 0$, these entries vanish. If $\mu_i \neq 0$, the change of variables $s = |\mu_i|^{\frac{1}{p-1}}u$ gives
$$
\int_0^\infty s^{p-2}G\Big(\frac{\mu_i}{s^{p-1}}\Big)\frac{\d s}{s}
= \int_0^\infty \frac{s^{p-2}\mu_i^2}{\mu_i^2+s^{2p-2}}\frac{\d s}{s}
= |\mu_i|^{\frac{p-2}{p-1}}\int_0^\infty \frac{u^{p-3}}{1+u^{2p-2}} \d u
= \varkappa_p|\mu_i|^{2-q},
$$
since $\frac{p-2}{p-1} = 2-q$. The integral $\varkappa_p$ converges since $p-3 > -1$ and $p-3-(2p-2) = -p-1 < -1$. Since the integrand of \eqref{integral-S} is the finite sum $\sum_i (H^2)_{ii}G(\frac{\mu_i}{s^{p-1}})$ of nonnegative functions, we can integrate term by term and we obtain $\varkappa_p\sum_i (H^2)_{ii}|\mu_i|^{2-q} = \varkappa_p\Tr(H^2|Y|^{2-q})$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:main}}
\label{subsec:proof-main}

For any $Z,W,a,b \in M_n$ with $W$ invertible, we put
\begin{equation}
\label{def-total-energy}
\cal{E}(Z,W;a,b)
\ov{\mathrm{def}}{=} \cal{E}_p(Z;a)+\cal{E}_q(W;b).
\end{equation}

\begin{lemma}
\label{lemma:pairing-S}
Put $C_p^{(8)} \ov{\mathrm{def}}{=} (2c_q^\flat)^{-\frac{1}{2}}$. For any $W,a,b \in M_n$ with $W$ invertible, we have
\begin{equation}
\label{pairing-S}
|\Tr(ab^*)|
\leq C_p^{(8)}\sqrt{\mathscr{S}(W;a)\cal{E}_q(W;b)}.
\end{equation}
\end{lemma}

\begin{proof}
Choose $\vartheta \in \R$ with $\e^{\i\vartheta}\Tr(ab^*) = |\Tr(ab^*)|$ and put $a' \ov{\mathrm{def}}{=} \e^{\i\vartheta}a$ and $H' \ov{\mathrm{def}}{=} \widehat{a'}$. We have
$$
\Tr(H'B)
= \Tr\bigg(
\begin{bmatrix}
0 & a' \\
a'^* & 0
\end{bmatrix}
\begin{bmatrix}
0 & b \\
b^* & 0
\end{bmatrix}
\bigg)
= \Tr(a'b^*)+\Tr(a'^*b)
= 2\Re\Tr(a'b^*)
= 2|\Tr(ab^*)|.
$$
Moreover $H'^2 = \diag(a'a'^*,a'^*a') = H^2$, hence $\mathscr{S}(W;a') = \mathscr{S}(W;a)$. Let $(e_i)$ be an orthonormal basis of eigenvectors of $Y$ with nonzero eigenvalues $\mu_i$ and put $M_{ij} = \max\{|\mu_i|,|\mu_j|\}$. By the Cauchy--Schwarz inequality, we have
$$
|\Tr(H'B)|
= \bigg|\sum_{i,j} H'_{ij}B_{ji}\bigg|
\leq \bigg(\sum_{i,j} M_{ij}^{2-q}|H'_{ij}|^2\bigg)^{\frac{1}{2}}\bigg(\sum_{i,j} M_{ij}^{q-2}|B_{ij}|^2\bigg)^{\frac{1}{2}}.
$$
Using $M_{ij}^{2-q} \leq |\mu_i|^{2-q}+|\mu_j|^{2-q}$ and $|H'_{ij}| = |H'_{ji}|$, we obtain
$$
\sum_{i,j} M_{ij}^{2-q}|H'_{ij}|^2
\leq 2\sum_{i,j} |\mu_j|^{2-q}|H'_{ij}|^2
= 2\sum_j |\mu_j|^{2-q}(H'^2)_{jj}
= 2\Tr\big(H'^2|Y|^{2-q}\big)
= 2\mathscr{S}(W;a).
$$
By Lemma \ref{lemma:energy} with $r = q$, we have $\sum_{i,j} M_{ij}^{q-2}|B_{ij}|^2 \leq \frac{1}{c_q^\flat}\cal{E}_q(W;b)$. We conclude that $2|\Tr(ab^*)| \leq \sqrt{2\mathscr{S}(W;a)}\sqrt{\frac{1}{c_q^\flat}\cal{E}_q(W;b)}$, which is \eqref{pairing-S}.
\end{proof}

\begin{proof}[of Theorem \ref{thm:main}]
Put $C_p^{(7)} \ov{\mathrm{def}}{=} \max\{C_p^{(3)}C_p^{(5)},C_p^{(4)}C_p^{(6)}\}$ and
\begin{equation}
\label{def-gamma-p}
\gamma_p
\ov{\mathrm{def}}{=} \frac{1}{\pi C_p^{(7)}}.
\end{equation}
Fix $0 < \eta \leq \frac{\phi_p}{2}$ and put $Q(Z,W) \ov{\mathrm{def}}{=} F_p(Z)+F_q(W)+\gamma_p\eta\cal{C}(Z,W)$ for $Z,W \in M_n$.

\emph{Elementary properties.} The function $Q$ is nonnegative since $F_p,F_q \geq 0$ and $\cal{C} \geq 0$ by Lemma \ref{lemma:correction-elementary}. By Lemma \ref{lemma:Fr-regularity} and Lemma \ref{lem:regularity}, the function $Q$ is of class $C^1$ on $M_n \times M_n$, and of class $C^2$ on the open set of pairs $(Z,W)$ with $W$ invertible. By \eqref{correction-upper}, we have $Q(Z,W) \leq F_p(Z)+(1+2\gamma_p\eta K_p\norm{f}_\infty)F_q(W)$, which gives the upper bound of Theorem \ref{thm:main} with the constant $C_p^{\mathrm{up}} \ov{\mathrm{def}}{=} 2\gamma_pK_p\norm{f}_\infty$.

\emph{The rotated Hessian at invertible $W$.} Let $Z,W \in M_n$ with $W$ invertible, let $h = (a,b) \in M_n \times M_n$ and let $\phi \in \R$ with $|\phi| \leq \phi_p-\eta$. Since $F_p$ and $F_q$ act on different variables, we have
$$
D^2Q(Z,W)[h,R_\phi h]
= D^2F_p(Z)[a,\e^{\i\phi}a]+D^2F_q(W)[b,\e^{-\i\phi}b]+\gamma_p\eta D^2\cal{C}(Z,W)[h,R_\phi h].
$$
By Lemma \ref{lemma:margin}, the sum of the first two terms is at least $\sin(\eta)\cal{E}(Z,W;a,b)$. Since $0 < \eta < \frac{\pi}{2}$ and the sine function is concave on $[0,\frac{\pi}{2}]$, we have $\sin\eta \geq \frac{2\eta}{\pi}$. By Lemma \ref{lem:regularity}, we can differentiate under the integral, hence $D^2\cal{C}(Z,W)[h,R_\phi h] = \int_0^\infty D^2I_s(Z,W)[h,R_\phi h] \frac{\d s}{s}$. Since $|\phi| \leq \phi_p$, we have $\cos\phi \geq \cos\phi_p = 1-\frac{2}{p}$, and Proposition \ref{prop:scale} applies at each scale. Integrating \eqref{scale} and using Lemma \ref{lemma:scale-integrals}, we obtain
\begin{align*}
D^2\cal{C}(Z,W)[h,R_\phi h]
&\geq k\varkappa_p\mathscr{S}(W;a)-C_p^{(3)}C_p^{(5)}\cal{E}_p(Z;a)-C_p^{(4)}C_p^{(6)}\cal{E}_q(W;b) \\
&\geq k\varkappa_p\mathscr{S}(W;a)-C_p^{(7)}\cal{E}(Z,W;a,b).
\end{align*}
With the choice \eqref{def-gamma-p}, we deduce that
\begin{equation}
\label{coercivity}
D^2Q(Z,W)[h,R_\phi h]
\geq \Big(\frac{2}{\pi}-\gamma_pC_p^{(7)}\Big)\eta\cal{E}+\gamma_pk\varkappa_p\eta\mathscr{S}
= \frac{\eta}{\pi}\cal{E}+\frac{k\varkappa_p}{\pi C_p^{(7)}}\eta\mathscr{S}
\geq c'_p\eta\big(\cal{E}+\mathscr{S}\big),
\end{equation}
where $\cal{E} = \cal{E}(Z,W;a,b)$, $\mathscr{S} = \mathscr{S}(W;a)$ and $c'_p \ov{\mathrm{def}}{=} \min\{\frac{1}{\pi},\frac{k\varkappa_p}{\pi C_p^{(7)}}\}$. By Lemma \ref{lemma:pairing-S} and the inequality $2\sqrt{\alpha\beta} \leq \alpha+\beta$, we have $\cal{E}+\mathscr{S} \geq \mathscr{S}+\cal{E}_q(W;b) \geq \frac{2}{C_p^{(8)}}|\Tr(ab^*)|$. Putting $c_p \ov{\mathrm{def}}{=} \frac{2c'_p}{C_p^{(8)}}$, we obtain
\begin{equation}
\label{Hessian-final}
D^2Q(Z,W)[h,R_\phi h]
\geq c_p\eta|\Tr(ab^*)|.
\end{equation}
This proves the last assertion of Theorem \ref{thm:main}.

\emph{The increment inequality.} Let $\zeta = (Z,W) \in M_n \times M_n$, let $h = (a,b)$ and let $|\phi| \leq \phi_p-\eta$. We first assume that $W$ is invertible. Consider the continuous function $g \co [0,1] \to \R$ defined by $g(t) \ov{\mathrm{def}}{=} DQ(\zeta+th)[R_\phi h]$. The function $t \mapsto \det(W+tb)$ is a polynomial which does not vanish at $t = 0$. Hence it has finitely many zeros $0 < t_1 < \cdots < t_m \leq 1$ in $[0,1]$. Put $t_0 \ov{\mathrm{def}}{=} 0$ and $t_{m+1} \ov{\mathrm{def}}{=} 1$. On each open interval $(t_l,t_{l+1})$, the matrix $W+tb$ is invertible, the function $g$ is differentiable and $g'(t) = D^2Q(\zeta+th)[h,R_\phi h] \geq c_p\eta|\Tr(ab^*)|$ by \eqref{Hessian-final}. By the mean value theorem on compact subintervals and by continuity of $g$, we obtain $g(t_{l+1})-g(t_l) \geq c_p\eta|\Tr(ab^*)|(t_{l+1}-t_l)$ for any $0 \leq l \leq m$. Summing over $l$, we obtain $g(1)-g(0) \geq c_p\eta|\Tr(ab^*)|$, which is \eqref{inc}.

Now, we consider an arbitrary $W \in M_n$. The polynomial $\epsi \mapsto \det(W+\epsi I)$ is not identically zero, hence there exists a sequence $(\epsi_k)$ of positive numbers converging to zero such that $W+\epsi_kI$ is invertible for any $k$. By the first case, \eqref{inc} holds at the pairs $(Z,W+\epsi_kI)$. Since $DQ$ is continuous, letting $k \to \infty$ gives \eqref{inc} at $(Z,W)$.
\end{proof}

\section{Transfer and the bilinear embedding}
\label{sec:transfer}

\subsection{Selfadjoint Kraus decompositions}
\label{subsec:Kraus}

\begin{lemma}
\label{lemma:Kraus}
Let $T \co M_n \to M_n$ be a unital completely positive map such that $T^\dagger = T$. There exist an integer $m \geq 1$ and selfadjoint matrices $\ell_1,\ldots,\ell_m \in M_n$ such that
\begin{equation}
\label{Kraus-selfadjoint}
T(z)
= \sum_{j=1}^m \ell_jz\ell_j,
\quad z \in M_n,
\quad \text{and} \quad
\sum_{j=1}^m \ell_j^2
= I.
\end{equation}
Consequently, if we put $\partial_j(z) \ov{\mathrm{def}}{=} \i[\ell_j,z]$ for $z \in M_n$, we have
\begin{equation}
\label{I-T-derivations}
(I-T)(z)
= -\frac{1}{2}\sum_{j=1}^m \partial_j^2(z)
\quad \text{and} \quad
\la \partial_j(z),w \ra
= -\la z,\partial_j(w) \ra,
\quad z,w \in M_n.
\end{equation}
\end{lemma}

\begin{proof}
Let $(e_k)$ be the canonical basis of $\Cbb^n$ and let $(E_{kl})$ be the matrix units of $M_n$. The matrix $\sum_{k,l} E_{kl} \ot E_{kl}$ of $M_n \ot M_n$ is equal to $\xi\xi^*$ with $\xi \ov{\mathrm{def}}{=} \sum_k e_k \ot e_k$, hence it is positive. Since $T$ is completely positive, the matrix $C_T \ov{\mathrm{def}}{=} \sum_{k,l} E_{kl} \ot T(E_{kl})$ is positive. By the spectral theorem, we can write $C_T = \sum_{j=1}^{m'} w_jw_j^*$ with vectors $w_j \in \Cbb^n \ot \Cbb^n$. Write $w_j = \sum_k e_k \ot w_j^{(k)}$ with $w_j^{(k)} \in \Cbb^n$, and let $v_j \in M_n$ be the matrix whose $k$-th column is $w_j^{(k)}$, that is $v_je_k = w_j^{(k)}$. The block of index $(k,l)$ of $C_T$ is $T(E_{kl}) = \sum_j w_j^{(k)}w_j^{(l)*} = \sum_j v_jE_{kl}v_j^*$. By linearity, we obtain $T(z) = \sum_j v_jzv_j^*$ for any $z \in M_n$.

For any $z,w \in M_n$, we have $\la T(z),w \ra = \sum_j \Tr(v_jzv_j^*w^*) = \sum_j \Tr(z(v_j^*wv_j)^*) = \la z,\sum_j v_j^*wv_j \ra$. Hence $T^\dagger(w) = \sum_j v_j^*wv_j$, and the assumption $T = T^\dagger$ gives $T(z) = \frac{1}{2}\sum_j (v_jzv_j^*+v_j^*zv_j)$. Write $v_j = \alpha_j+\i\beta_j$ with $\alpha_j \ov{\mathrm{def}}{=} \frac{v_j+v_j^*}{2}$ and $\beta_j \ov{\mathrm{def}}{=} \frac{v_j-v_j^*}{2\i}$ selfadjoint. We have
$$
v_jzv_j^*+v_j^*zv_j
= (\alpha_j+\i\beta_j)z(\alpha_j-\i\beta_j)+(\alpha_j-\i\beta_j)z(\alpha_j+\i\beta_j)
= 2\alpha_jz\alpha_j+2\beta_jz\beta_j,
$$
since the cross terms cancel. Hence $T(z) = \sum_j (\alpha_jz\alpha_j+\beta_jz\beta_j)$, and the family $(\ell_j)$ consisting of the matrices $\alpha_j$ and $\beta_j$ gives the first identity of \eqref{Kraus-selfadjoint}. The second identity follows from $T(I) = I$.

Using $\sum_j \ell_j^2 = I$ twice, we obtain
$$
(I-T)(z)
= \frac{1}{2}\sum_j \big(\ell_j^2z+z\ell_j^2-2\ell_jz\ell_j\big)
= \frac{1}{2}\sum_j [\ell_j,[\ell_j,z]]
= -\frac{1}{2}\sum_j \partial_j^2(z),
$$
since $\partial_j^2(z) = \i[\ell_j,\i[\ell_j,z]] = -[\ell_j,[\ell_j,z]]$. Finally, since $\ell_j$ is selfadjoint, we have
\begin{align*}
\la \partial_j(z),w \ra
&= \i\Tr\big(\ell_jzw^*-z\ell_jw^*\big)
\quad \text{and} \\
\la z,\partial_j(w) \ra
&= \Tr\big(z(\i\ell_jw-\i w\ell_j)^*\big)
= -\i\Tr\big(zw^*\ell_j-z\ell_jw^*\big),
\end{align*}
and the cyclicity of the trace gives $\Tr(zw^*\ell_j) = \Tr(\ell_jzw^*)$. This proves the skew-adjointness of $\partial_j$.
\end{proof}

\subsection{The generator inequality}
\label{subsec:generator-inequality}

For any linear map $T \co M_n \to M_n$ and any pair $\zeta = (Z,W)$, we write $T\zeta \ov{\mathrm{def}}{=} (T(Z),T(W))$.

\begin{prop}
\label{prop:generator-inequality}
Let $p > 2$, $0 < \eta \leq \frac{\phi_p}{2}$ and let $Q$ and $c_p$ be as in Theorem \ref{thm:main}. Let $(\e^{-tA})_{t \geq 0}$ be a trace-symmetric quantum Markov semigroup on $M_n$. For any $\zeta = (Z,W) \in M_n \times M_n$ and any $\phi \in \R$ with $|\phi| \leq \phi_p-\eta$, we have
\begin{equation}
\label{generator-inequality}
DQ(\zeta)\big[R_\phi(A\zeta)\big]
\geq c_p\eta|\la AZ,W \ra|.
\end{equation}
\end{prop}

\begin{proof}
We regard $\cal{V} \ov{\mathrm{def}}{=} M_n \times M_n$ as a real Euclidean space with the inner product $((Z,W),(Z',W')) \mapsto \Re\la Z,Z' \ra+\Re\la W,W' \ra$. Let $\rho \co \cal{V} \to [0,\infty)$ be a smooth radial function with compact support and integral one, and put $\rho_\epsi(\zeta) \ov{\mathrm{def}}{=} \epsi^{-4n^2}\rho(\frac{\zeta}{\epsi})$ for $\epsi > 0$. Consider the convolution $Q_\epsi \ov{\mathrm{def}}{=} Q * \rho_\epsi$. It is a smooth function on $\cal{V}$. Since $Q$ is of class $C^1$, we have $DQ_\epsi = (DQ) * \rho_\epsi$, and $DQ_\epsi \to DQ$ uniformly on compact subsets of $\cal{V}$ as $\epsi \to 0$.

\emph{Step 1: invariance.} For any unitary $U \in M_n$, consider the map $\Psi_U \co \cal{V} \to \cal{V}$, $(Z,W) \mapsto (UZU^*,UWU^*)$. It is linear and orthogonal. Since $F_p(UZU^*) = F_p(Z)$, $F_q(UWU^*) = F_q(W)$ and $\cal{C}(UZU^*,UWU^*) = \cal{C}(Z,W)$ by Lemma \ref{lemma:correction-elementary}, we have $Q \circ \Psi_U = Q$. Since $\rho_\epsi$ is radial, we have $\rho_\epsi \circ \Psi_U = \rho_\epsi$, hence $Q_\epsi \circ \Psi_U = Q_\epsi$.

\emph{Step 2: the increment inequality for $Q_\epsi$.} For any $\zeta \in \cal{V}$, any $h = (a,b) \in \cal{V}$ and any $|\phi| \leq \phi_p-\eta$, we have by \eqref{inc}
$$
\big(DQ_\epsi(\zeta+h)-DQ_\epsi(\zeta)\big)[R_\phi h]
= \int_{\cal{V}} \rho_\epsi(\zeta')\big(DQ(\zeta-\zeta'+h)-DQ(\zeta-\zeta')\big)[R_\phi h] \d\zeta'
\geq c_p\eta|\Tr(ab^*)|.
$$
Applying this inequality to $th$ for $t > 0$, dividing by $t^2$ and letting $t \to 0$, we obtain $D^2Q_\epsi(\zeta)[h,R_\phi h] \geq c_p\eta|\Tr(ab^*)|$.

\emph{Step 3: the generator inequality for $Q_\epsi$.} Fix $t \geq 0$ and put $T \ov{\mathrm{def}}{=} \e^{-tA}$. By Lemma \ref{lemma:QMS}, the map $T$ is unital, completely positive and satisfies $T^\dagger = T$. Let $\ell_1,\ldots,\ell_m$ and $\partial_1,\ldots,\partial_m$ be given by Lemma \ref{lemma:Kraus}, and put $\partial_j\zeta \ov{\mathrm{def}}{=} (\partial_j(Z),\partial_j(W))$. For any $\theta \in \R$, the matrix $\e^{\i\theta\ell_j}$ is unitary and $\frac{\d}{\d\theta}\Psi_{\e^{\i\theta\ell_j}}(\zeta)|_{\theta=0} = \partial_j\zeta$. By Step 1, the function $\theta \mapsto Q_\epsi(\Psi_{\e^{\i\theta\ell_j}}(\zeta))$ is constant. Differentiating at $\theta = 0$, we obtain $DQ_\epsi(\zeta)[\partial_j\zeta] = 0$ for any $\zeta \in \cal{V}$. Differentiating this identity in the direction $R_\phi\partial_j\zeta$ and using the linearity of $\zeta \mapsto \partial_j\zeta$, we obtain
$$
D^2Q_\epsi(\zeta)\big[\partial_j\zeta,R_\phi\partial_j\zeta\big]+DQ_\epsi(\zeta)\big[\partial_jR_\phi\partial_j\zeta\big]
= 0.
$$
Since $\partial_j$ is complex linear, it commutes with $R_\phi$, hence $\partial_jR_\phi\partial_j\zeta = R_\phi\partial_j^2\zeta$. Summing over $j$ and using Step 2 with $h = \partial_j\zeta$, we obtain
\begin{align*}
-DQ_\epsi(\zeta)\Big[R_\phi\sum_j \partial_j^2\zeta\Big]
&= \sum_j D^2Q_\epsi(\zeta)\big[\partial_j\zeta,R_\phi\partial_j\zeta\big] \\
&\geq c_p\eta\sum_j \big|\Tr\big(\partial_j(Z)\partial_j(W)^*\big)\big| \\
&\geq c_p\eta\bigg|\sum_j \la \partial_j(Z),\partial_j(W) \ra\bigg|.
\end{align*}
By \eqref{I-T-derivations}, we have $-\sum_j \partial_j^2\zeta = 2(I-T)\zeta$ and $\sum_j \la \partial_j(Z),\partial_j(W) \ra = -\sum_j \la \partial_j^2(Z),W \ra = 2\la (I-T)(Z),W \ra$. We conclude that
$$
DQ_\epsi(\zeta)\big[R_\phi(I-T)\zeta\big]
\geq c_p\eta\big|\la (I-T)(Z),W \ra\big|.
$$

\emph{Step 4: conclusion.} Letting $\epsi \to 0$, we obtain $DQ(\zeta)[R_\phi(I-\e^{-tA})\zeta] \geq c_p\eta|\la (I-\e^{-tA})(Z),W \ra|$ for any $t > 0$. Dividing by $t$, which is legitimate since $DQ(\zeta)$ is real linear, and letting $t \to 0$, we obtain \eqref{generator-inequality}, since $\frac{1}{t}(I-\e^{-tA}) \to A$.
\end{proof}

\subsection{The bilinear embedding}
\label{subsec:embedding}

\begin{thm}
\label{thm:embedding}
Let $p > 2$ and $q = \frac{p}{p-1}$. There exists a constant $C_p > 0$, depending only on $p$ and $\chi$, such that for any integer $n \geq 1$, any trace-symmetric quantum Markov semigroup $(T_t)_{t \geq 0} = (\e^{-tA})_{t \geq 0}$ on $M_n$, any $0 < \eta \leq \frac{\phi_p}{2}$, any $\phi \in \R$ with $|\phi| \leq \phi_p-\eta$ and any $u,v \in M_n$, we have, with the complex times of Lemma \ref{lemma:QMS},
\begin{equation}
\label{embed}
\int_0^\infty \big|\la AT_{t\e^{\i\phi}}u,T_{t\e^{-\i\phi}}v \ra\big| \d t
\leq C_p\eta^{-1}\norm{u}_{p}\norm{v}_{q}.
\end{equation}
\end{thm}

\begin{proof}
Let $Q$ and $c_p$ be as in Theorem \ref{thm:main}, and let $C_p^{\mathrm{up}}$ be the constant of the upper bound of Theorem \ref{thm:main}. Put $u(t) \ov{\mathrm{def}}{=} T_{t\e^{\i\phi}}u$ and $v(t) \ov{\mathrm{def}}{=} T_{t\e^{-\i\phi}}v$ for $t \geq 0$. By Lemma \ref{lemma:QMS}, these functions are differentiable with $u'(t) = -\e^{\i\phi}Au(t)$ and $v'(t) = -\e^{-\i\phi}Av(t)$. In other words, $(u'(t),v'(t)) = -R_\phi(A(u(t),v(t)))$. Since $Q$ is of class $C^1$, the function $t \mapsto Q(u(t),v(t))$ is of class $C^1$ and, by Proposition \ref{prop:generator-inequality},
$$
\frac{\d}{\d t}Q(u(t),v(t))
= -DQ(u(t),v(t))\big[R_\phi(A(u(t),v(t)))\big]
\leq -c_p\eta\big|\la Au(t),v(t) \ra\big|.
$$
Integrating on $[0,\tau]$ for $\tau > 0$ and using $Q \geq 0$, we obtain
$$
c_p\eta\int_0^\tau \big|\la Au(t),v(t) \ra\big| \d t
\leq Q(u,v)-Q(u(\tau),v(\tau))
\leq Q(u,v)
\leq (1+C_p^{\mathrm{up}}\eta)\big(\norm{u}_p^p+\norm{v}_q^q\big).
$$
Since $\eta \leq \frac{\phi_p}{2}$, letting $\tau \to \infty$ gives
$$
\int_0^\infty \big|\la AT_{t\e^{\i\phi}}u,T_{t\e^{-\i\phi}}v \ra\big| \d t
\leq \frac{1+C_p^{\mathrm{up}}\frac{\phi_p}{2}}{c_p}\eta^{-1}\big(\norm{u}_p^p+\norm{v}_q^q\big).
$$
If $u = 0$ or $v = 0$, the left-hand side vanishes. Otherwise, for any $\lambda > 0$, we replace $(u,v)$ by $(\lambda u,\lambda^{-1}v)$. The left-hand side does not change, and the right-hand side becomes proportional to $\lambda^p\norm{u}_p^p+\lambda^{-q}\norm{v}_q^q$. Choose $\lambda$ with $\lambda^{p+q} = \norm{v}_q^q\norm{u}_p^{-p}$. Since $p+q = pq$, we have $\lambda^p\norm{u}_p^p = \lambda^{-q}\norm{v}_q^q = \norm{v}_q\norm{u}_p^{p-\frac{p}{q}} = \norm{u}_p\norm{v}_q$, since $p-\frac{p}{q} = 1$. This gives \eqref{embed} with $C_p \ov{\mathrm{def}}{=} \frac{2+C_p^{\mathrm{up}}\phi_p}{c_p}$.
\end{proof}

Neither a dilation of the semigroup nor a lower bound on its spectral gap is used in this proof.

\section{Laplace multipliers and imaginary powers}
\label{sec:imaginary}

In this section, we fix $p > 2$ and we denote by $C_p$ the constant of Theorem \ref{thm:embedding}. We put $\eta_0 \ov{\mathrm{def}}{=} \frac{\phi_p}{2}$. Let $(T_t)_{t \geq 0} = (\e^{-tA})_{t \geq 0}$ be a trace-symmetric quantum Markov semigroup on $M_n$, with spectral decomposition $A = \sum_\lambda \lambda P_\lambda$ and with the projection $P_0$ of Lemma \ref{lemma:QMS}.

\subsection{Laplace transform type multipliers}
\label{subsec:Laplace}

For any bounded measurable function $M \co (0,\infty) \to \Cbb$, we put
\begin{equation}
\label{def-Laplace}
\widetilde{M}(\lambda)
\ov{\mathrm{def}}{=} \lambda\int_0^\infty M(t)\e^{-t\lambda} \d t
\quad (\lambda > 0),
\quad
\widetilde{M}(0)
\ov{\mathrm{def}}{=} 0.
\end{equation}
We have $|\widetilde{M}(\lambda)| \leq \norm{M}_\infty$ for any $\lambda \geq 0$.

\begin{prop}
\label{prop:Laplace}
For any bounded measurable function $M \co (0,\infty) \to \Cbb$, we have
\begin{equation}
\label{Laplace-bound}
\bnorm{\widetilde{M}(A)}_{S^p_n \to S^p_n}
\leq 2C_p\eta_0^{-1}\norm{M}_\infty.
\end{equation}
\end{prop}

\begin{proof}
Let $u,v \in M_n$. Since $\widetilde{M}(0) = 0$ and the sum over $\lambda$ is finite, we have
$$
\big\la \widetilde{M}(A)u,v \big\ra
= \sum_{\lambda > 0} \lambda\int_0^\infty M(t)\e^{-t\lambda} \d t \la P_\lambda u,v \ra
= \int_0^\infty M(t)\la AT_tu,v \ra \d t.
$$
The change of variables $t \mapsto 2t$ and the relations $T_{2t} = T_tT_t$ and $T_t^\dagger = T_t$ of Lemma \ref{lemma:QMS}, together with the commutation of $A$ with $T_t$, give
$$
\big\la \widetilde{M}(A)u,v \big\ra
= 2\int_0^\infty M(2t)\la AT_{2t}u,v \ra \d t
= 2\int_0^\infty M(2t)\la AT_tu,T_tv \ra \d t.
$$
By Theorem \ref{thm:embedding} with $\phi = 0$ and $\eta = \eta_0$, which satisfy $|\phi| \leq \phi_p-\eta_0$, we obtain $|\la \widetilde{M}(A)u,v \ra| \leq 2\norm{M}_\infty C_p\eta_0^{-1}\norm{u}_p\norm{v}_q$. By the duality \eqref{duality}, this gives \eqref{Laplace-bound}.
\end{proof}

\subsection{Imaginary powers}
\label{subsec:imaginary}

For any $\sigma \in \R$, we put $A^{\i\sigma}(I-P_0) \ov{\mathrm{def}}{=} \sum_{\lambda > 0} \lambda^{\i\sigma}P_\lambda$. We use the principal branch of the logarithm on $\Cbb \backslash (-\infty,0]$, so that $|w^{-\i\sigma}| = \e^{\sigma\arg w}$ for any $w$ with $\Re w > 0$. We put
\begin{equation}
\label{def-Msigma}
M_\sigma(w)
\ov{\mathrm{def}}{=} \Gamma(1-\i\sigma)^{-1}w^{-\i\sigma},
\quad \Re w > 0.
\end{equation}
For any $\phi \in (-\frac{\pi}{2},\frac{\pi}{2})$, we denote by $\gamma_\phi$ the ray $\{t\e^{\i\phi} : t > 0\}$, oriented from $0$ to $\infty$.

\begin{lemma}
\label{lemma:Gamma-contour}
For any $\sigma \in \R$, any $\lambda > 0$ and any $\phi \in (-\frac{\pi}{2},\frac{\pi}{2})$, we have
\begin{equation}
\label{Gamma-contour}
\lambda^{\i\sigma}
= \int_{\gamma_\phi} M_\sigma(w)\lambda\e^{-w\lambda} \d w
= 2\int_{\gamma_\phi} M_\sigma(2z)\lambda\e^{-2z\lambda} \d z.
\end{equation}
Moreover, $|\Gamma(1-\i\sigma)|^2 = \frac{\pi\sigma}{\sinh(\pi\sigma)}$ for $\sigma \neq 0$, and with $C_\Gamma \ov{\mathrm{def}}{=} (\frac{2\sinh\pi}{\pi})^{\frac{1}{2}}$, we have
\begin{equation}
\label{Gamma-bound}
|\Gamma(1-\i\sigma)|^{-1}
\leq C_\Gamma(1+|\sigma|)^{-\frac{1}{2}}\e^{\frac{\pi|\sigma|}{2}},
\quad \sigma \in \R.
\end{equation}
\end{lemma}

\begin{proof}
On the positive half-line, the change of variables $w = \frac{t}{\lambda}$ gives $\int_0^\infty w^{-\i\sigma}\lambda\e^{-w\lambda} \d w = \lambda^{\i\sigma}\int_0^\infty t^{-\i\sigma}\e^{-t} \d t = \lambda^{\i\sigma}\Gamma(1-\i\sigma)$. This is \eqref{Gamma-contour} for $\phi = 0$. The function $w \mapsto w^{-\i\sigma}\lambda\e^{-w\lambda}$ is holomorphic on the right half-plane. Suppose that $\phi > 0$, the case $\phi < 0$ being symmetric. For $0 < \epsi < \varrho$, apply the Cauchy theorem on the boundary of the region $\{w : \epsi < |w| < \varrho,\ 0 < \arg w < \phi\}$. On the arc $|w| = \epsi$, the integrand has modulus at most $\e^{|\sigma|\frac{\pi}{2}}\lambda$ and the arc has length $\phi\epsi$, so its contribution tends to zero as $\epsi \to 0$. On the arc $|w| = \varrho$, we have $|\e^{-w\lambda}| = \e^{-\varrho\lambda\cos(\arg w)} \leq \e^{-\varrho\lambda\cos\phi}$, so its contribution is at most $\phi\varrho\e^{|\sigma|\frac{\pi}{2}}\lambda\e^{-\varrho\lambda\cos\phi}$, which tends to zero as $\varrho \to \infty$. This gives the first equality of \eqref{Gamma-contour}. The second follows from the change of variables $w = 2z$.

The reflection formula $\Gamma(1+z)\Gamma(1-z) = \frac{\pi z}{\sin(\pi z)}$ with $z = \i\sigma$ gives $\Gamma(1+\i\sigma)\Gamma(1-\i\sigma) = \frac{\pi\i\sigma}{\sin(\pi\i\sigma)} = \frac{\pi\sigma}{\sinh(\pi\sigma)}$. Since $\Gamma(1+\i\sigma) = \ovl{\Gamma(1-\i\sigma)}$, this is the formula for $|\Gamma(1-\i\sigma)|^2$. If $|\sigma| \geq 1$, we have $|\sigma| \geq \frac{1+|\sigma|}{2}$, hence $|\Gamma(1-\i\sigma)|^{-2} = \frac{\sinh(\pi|\sigma|)}{\pi|\sigma|} \leq \frac{\e^{\pi|\sigma|}}{2\pi|\sigma|} \leq \frac{\e^{\pi|\sigma|}}{\pi(1+|\sigma|)}$. If $|\sigma| \leq 1$, then $|\Gamma(1-\i\sigma)|^{-2} \leq \frac{\sinh\pi}{\pi}$, while $(1+|\sigma|)^{-1}\e^{\pi|\sigma|} \geq \frac{1}{2}$. In both cases, we obtain \eqref{Gamma-bound}.
\end{proof}

\begin{prop}
\label{prop:imaginary}
There exists a constant $C^{\mathrm{im}}_p > 0$, depending only on $p$ and $\chi$, such that for any $n$, any semigroup as above and any $\sigma \in \R$, we have
\begin{equation}
\label{imag}
\bnorm{A^{\i\sigma}(I-P_0)}_{S^p_n \to S^p_n}
\leq C^{\mathrm{im}}_p(1+|\sigma|)^{\frac{1}{2}}\e^{\theta_p|\sigma|}.
\end{equation}
\end{prop}

\begin{proof}
Let $\phi \in (-\frac{\pi}{2},\frac{\pi}{2})$ and $u,v \in M_n$. By \eqref{Gamma-contour} applied to each eigenvalue $\lambda > 0$ of $A$, and since $AP_0 = 0$, we have
$$
\big\la A^{\i\sigma}(I-P_0)u,v \big\ra
= \sum_{\lambda > 0} \lambda^{\i\sigma}\la P_\lambda u,v \ra
= 2\int_{\gamma_\phi} M_\sigma(2z)\la AT_{2z}u,v \ra \d z
= 2\int_{\gamma_\phi} M_\sigma(2z)\la AT_zu,T_{\ovl{z}}v \ra \d z,
$$
where we used $T_{2z} = T_zT_z$ and $T_z^\dagger = T_{\ovl{z}}$ from Lemma \ref{lemma:QMS}. Parametrizing $\gamma_\phi$ by $z = t\e^{\i\phi}$, we have $|\d z| = \d t$ and $|M_\sigma(2t\e^{\i\phi})| = |\Gamma(1-\i\sigma)|^{-1}\e^{\sigma\phi}$. Hence
$$
\big|\big\la A^{\i\sigma}(I-P_0)u,v \big\ra\big|
\leq 2|\Gamma(1-\i\sigma)|^{-1}\e^{\sigma\phi}\int_0^\infty \big|\la AT_{t\e^{\i\phi}}u,T_{t\e^{-\i\phi}}v \ra\big| \d t.
$$
Now, we choose
$$
\eta
\ov{\mathrm{def}}{=} \frac{\phi_p}{2(1+|\sigma|)}
\quad \text{and} \quad
\phi
\ov{\mathrm{def}}{=} -\sgn(\sigma)(\phi_p-\eta),
$$
with $\sgn(0) \ov{\mathrm{def}}{=} 0$. Then $0 < \eta \leq \frac{\phi_p}{2}$ and $|\phi| \leq \phi_p-\eta$. By Theorem \ref{thm:embedding} and \eqref{Gamma-bound}, we obtain
$$
\big|\big\la A^{\i\sigma}(I-P_0)u,v \big\ra\big|
\leq 2C_\Gamma(1+|\sigma|)^{-\frac{1}{2}}\e^{\frac{\pi|\sigma|}{2}+\sigma\phi}C_p\frac{2(1+|\sigma|)}{\phi_p}\norm{u}_p\norm{v}_q.
$$
We have $\frac{\pi|\sigma|}{2}+\sigma\phi = |\sigma|(\frac{\pi}{2}-\phi_p)+|\sigma|\eta = \theta_p|\sigma|+\eta|\sigma| \leq \theta_p|\sigma|+\frac{\phi_p}{2}$. By the duality \eqref{duality}, we obtain \eqref{imag} with $C^{\mathrm{im}}_p \ov{\mathrm{def}}{=} \frac{4C_\Gamma C_p}{\phi_p}\e^{\frac{\phi_p}{2}}$.
\end{proof}

\begin{remark}
\label{rem:loss}
\normalfont
The previous proof uses a single inverse power of the angular margin $\eta$ in \eqref{embed}. A loss $\eta^{-\nu}$ in \eqref{embed}, with $\nu > 0$, would instead give the polynomial factor $(1+|\sigma|)^{\nu-\frac{1}{2}}$ in \eqref{imag}, and the sufficient threshold $J > \nu+\frac{1}{2}$ in the proof of Theorem \ref{thm:multiplier} below.
\end{remark}

\section{Mellin decay and the multiplier theorem}
\label{sec:Mellin}

\subsection{Boundary values}
\label{subsec:boundary-values}

Let $0 < \theta < \frac{\pi}{2}$ and $m \in H^\infty(\Sigma_\theta)$. The map $\Lambda(z) \ov{\mathrm{def}}{=} z^{\frac{\pi}{2\theta}}$, defined with the principal branch, is a conformal bijection from $\Sigma_\theta$ onto the right half-plane $\Sigma_{\frac{\pi}{2}}$. By Fatou's theorem for bounded holomorphic functions on a half-plane, the function $m \circ \Lambda^{-1}$ has nontangential limits at almost every point of the imaginary axis. The map $\Lambda$ extends to a smooth diffeomorphism with nonvanishing derivative from a neighbourhood of any point $x\e^{\pm \i\theta}$ with $x > 0$ onto a neighbourhood of its image. Hence it maps nontangential approach regions to nontangential approach regions and null sets of the rays to null sets of the imaginary axis. Consequently, for almost every $x > 0$, the function $m$ has a nontangential limit $m(x\e^{\pm \i\theta})$ at the point $x\e^{\pm \i\theta}$. In particular, for almost every $x > 0$, we have $m(x\e^{\i\alpha}) \to m(x\e^{\pm \i\theta})$ as $\alpha \to \pm\theta$ with $|\alpha| < \theta$, since the arc $\alpha \mapsto x\e^{\i\alpha}$ meets the ray orthogonally. These boundary values are used in \eqref{boundary}. They are bounded by $\sup_{\Sigma_\theta}|m|$.

\subsection{A Mellin estimate}
\label{subsec:Mellin-estimate}

We fix once and for all a smooth function $\beta \co \R \to [0,\infty)$ supported in $(\frac{1}{2},2)$ and positive on $[\frac{2}{3},\frac{3}{2}]$, and a smooth function $\psi_2 \co \R \to [0,1]$ supported in $(\frac{1}{8},8)$ and equal to one on $[\frac{1}{4},4]$. In the sequel, the constants may depend on these two fixed functions, as on the fixed functions $\chi$ and $\psi$, without further mention.

\begin{lemma}
\label{lemma:Mellin}
Let $0 < \theta < \frac{\pi}{2}$, $J \geq 0$ and $m \in H^\infty(\Sigma_\theta;J)$. For any $\sigma \in \R$ and any $t > 0$, put
\begin{equation}
\label{def-gsigma}
g_\sigma(t)
\ov{\mathrm{def}}{=} \int_0^\infty (t\lambda)^{\frac{1}{2}}\e^{-t\lambda}m(\lambda)\lambda^{-\i\sigma}\frac{\d\lambda}{\lambda}.
\end{equation}
There exists a constant $C_{\theta,J} > 0$, depending only on $\theta$, $J$ and $\psi$, such that for any $\sigma \in \R$, we have
\begin{equation}
\label{mellin}
\sup_{t > 0}|g_\sigma(t)|
\leq C_{\theta,J}\norm{m}_{\theta;J}(1+|\sigma|)^{-J}\e^{-\theta|\sigma|}.
\end{equation}
\end{lemma}

\begin{proof}
Fix $t > 0$ and $\sigma \in \R$. Put $\theta_\sigma \ov{\mathrm{def}}{=} -\theta$ if $\sigma \geq 0$ and $\theta_\sigma \ov{\mathrm{def}}{=} \theta$ if $\sigma < 0$, so that $\sigma\theta_\sigma = -\theta|\sigma|$.

\emph{Step 1: rotation of the contour.} The function $\Phi(\lambda) \ov{\mathrm{def}}{=} (t\lambda)^{\frac{1}{2}}\e^{-t\lambda}m(\lambda)\lambda^{-\i\sigma-1}$ is holomorphic on $\Sigma_\theta$. Let $\alpha$ be a real number between $0$ and $\theta_\sigma$, with $|\alpha| < \theta$. For $0 < \epsi < \varrho$, apply the Cauchy theorem on the boundary of the region $\{\epsi < |\lambda| < \varrho\}$ between the rays of angles $0$ and $\alpha$. On the arc $|\lambda| = \epsi$, we have $|\Phi(\lambda)| \leq (t\epsi)^{\frac{1}{2}}\norm{m}_\infty\e^{\theta|\sigma|}\epsi^{-1}$, and the length of this arc is at most $\theta\epsi$, so its contribution tends to zero as $\epsi \to 0$. On the arc $|\lambda| = \varrho$, we have $|\e^{-t\lambda}| \leq \e^{-t\varrho\cos\theta}$, and the contribution tends to zero as $\varrho \to \infty$. Parametrizing the ray of angle $\alpha$ by $\lambda = r\e^{\i\alpha}$, we have $\frac{\d\lambda}{\lambda} = \frac{\d r}{r}$, and we obtain
$$
g_\sigma(t)
= \int_0^\infty (tr\e^{\i\alpha})^{\frac{1}{2}}\e^{-tr\e^{\i\alpha}}m(r\e^{\i\alpha})(r\e^{\i\alpha})^{-\i\sigma}\frac{\d r}{r}.
$$
Now, we let $\alpha \to \theta_\sigma$. By Section \ref{subsec:boundary-values}, the integrand converges for almost every $r > 0$. It is dominated by the integrable function $r \mapsto (tr)^{\frac{1}{2}}\e^{-tr\cos\theta}\norm{m}_\infty\e^{\theta|\sigma|}r^{-1}$. By dominated convergence, we obtain the same formula with $\alpha = \theta_\sigma$ and with the boundary values of $m$. Since $(r\e^{\i\theta_\sigma})^{-\i\sigma} = \e^{\sigma\theta_\sigma}r^{-\i\sigma} = \e^{-\theta|\sigma|}r^{-\i\sigma}$, we obtain
\begin{equation}
\label{Mellin-rotated}
g_\sigma(t)
= \e^{-\theta|\sigma|}\int_0^\infty (tr\e^{\i\theta_\sigma})^{\frac{1}{2}}\e^{-tr\e^{\i\theta_\sigma}}m(r\e^{\i\theta_\sigma})r^{-\i\sigma}\frac{\d r}{r}.
\end{equation}

\emph{Step 2: dyadic decomposition.} Recall the function $\beta$ fixed at the beginning of Section \ref{subsec:Mellin-estimate}. Since the intervals $[\frac{2}{3}2^k,\frac{3}{2}2^k]$, $k \in \Z$, cover $(0,\infty)$, the smooth function $\sum_{k \in \Z} \beta(2^{-k}u)$ is positive on $(0,\infty)$. It is invariant under $u \mapsto 2u$, and the sum is locally finite. Put $\rho_0(u) \ov{\mathrm{def}}{=} \beta(u)(\sum_{k \in \Z} \beta(2^{-k}u))^{-1}$ for $u > 0$. Then $\rho_0$ is smooth, supported in $(\frac{1}{2},2)$, and $\sum_{k \in \Z} \rho_0(2^{-k}u) = 1$ for any $u > 0$. Inserting this partition of unity with $u = tr$ in \eqref{Mellin-rotated}, and using the change of variables $r = \frac{2^kx}{t}$ in the term of index $k$, we obtain $g_\sigma(t) = \e^{-\theta|\sigma|}\sum_{k \in \Z} \cal{I}_k$, where
$$
\cal{I}_k
\ov{\mathrm{def}}{=} \Big(\frac{2^k}{t}\Big)^{-\i\sigma}\e^{\frac{\i\theta_\sigma}{2}}\int_0^\infty \rho_0(x)(2^kx)^{\frac{1}{2}}\e^{-2^kx\e^{\i\theta_\sigma}}m\Big(\frac{2^k}{t}\e^{\i\theta_\sigma}x\Big)x^{-\i\sigma}\frac{\d x}{x}.
$$
The interchange of the sum and the integral is justified by the integrable domination of Step 1, since $\sum_k \rho_0(2^{-k}u) = 1$ with nonnegative terms. Put $R_k \ov{\mathrm{def}}{=} \frac{2^k}{t}$ and
$$
a_k(x)
\ov{\mathrm{def}}{=} \rho_0(x)2^{\frac{k}{2}}x^{-\frac{1}{2}}\e^{-2^k\e^{\i\theta_\sigma}x},
\quad x > 0.
$$
Since $\psi = 1$ on $[\frac{1}{2},2] \supset \supp\rho_0$, we have $|\cal{I}_k| = |\int_\R m_k(x)b_k(x) \d x|$, where $m_k(x) \ov{\mathrm{def}}{=} \psi(x)m(R_k\e^{\i\theta_\sigma}x)$ and $b_k(x) \ov{\mathrm{def}}{=} a_k(x)x^{-\i\sigma}$, both functions being extended by zero on $(-\infty,0]$. By \eqref{boundary}, we have $\norm{m_k}_{H^J(\R)} \leq \norm{m}_{\theta;J}$.

\emph{Step 3: duality.} For any $N \geq 0$, put $\norm{b}_{H^{-N}(\R)} \ov{\mathrm{def}}{=} (\frac{1}{2\pi}\int_\R (1+\xi^2)^{-N}|\hat{b}(\xi)|^2 \d \xi)^{\frac{1}{2}}$. By Plancherel's theorem and the Cauchy--Schwarz inequality with the weights $(1+\xi^2)^{\pm\frac{J}{2}}$, we have $|\int_\R m_kb_k \d x| \leq \norm{m_k}_{H^J(\R)}\norm{b_k}_{H^{-J}(\R)}$.

\emph{Step 4: estimate of $b_k$.} Fix an integer $N > J$ and put $D_k \ov{\mathrm{def}}{=} 2^{\frac{k}{2}}(1+2^k)^N\e^{-2^{k-1}\cos\theta}$. For $x \in [\frac{1}{2},2]$, we have $|\e^{-2^k\e^{\i\theta_\sigma}x}| = \e^{-2^kx\cos\theta} \leq \e^{-2^{k-1}\cos\theta}$, and each derivative of $x \mapsto \e^{-2^k\e^{\i\theta_\sigma}x}$ brings a factor of modulus $2^k$. By the Leibniz rule, there exists a constant $C_N$ depending only on $N$ and $\rho_0$ such that $|a_k^{(l)}(x)| \leq C_ND_k$ for any $x > 0$ and any $0 \leq l \leq N$. In particular $\norm{b_k}_{H^{-J}(\R)} \leq \norm{b_k}_{\L^2(\R)} \leq \sqrt{\frac{3}{2}}C_ND_k$. Suppose now that $|\sigma| \geq 1$. For $x > 0$, we have $x\frac{\d}{\d x}x^{-\i\sigma} = -\i\sigma x^{-\i\sigma}$. Let $\Theta$ be a smooth function with compact support on $\R$. Integrating by parts $N$ times, the boundary terms vanishing since $a_k$ is supported in $(\frac{1}{2},2)$, we obtain
\begin{align*}
\int_\R b_k\Theta \d x
&= (-\i\sigma)^{-N}\int_0^\infty a_k(x)\Theta(x)\Big(x\frac{\d}{\d x}\Big)^Nx^{-\i\sigma} \d x \\
&= (-\i\sigma)^{-N}\int_0^\infty x^{-\i\sigma}\Big(-\frac{\d}{\d x}x\Big)^N(a_k\Theta)(x) \d x.
\end{align*}
The function $(-\frac{\d}{\d x}x)^N(a_k\Theta)$ is a linear combination, with coefficients depending only on $N$, of the functions $x^l(a_k\Theta)^{(l)}$ with $0 \leq l \leq N$. On $[\frac{1}{2},2]$, the Leibniz rule and the previous bound on the derivatives of $a_k$ give $|\int_\R b_k\Theta \d x| \leq C'_ND_k|\sigma|^{-N}\sum_{i=0}^N \norm{\Theta^{(i)}}_{\L^2(\R)} \leq C''_ND_k|\sigma|^{-N}\norm{\Theta}_{H^N(\R)}$. By density of smooth compactly supported functions in $H^N(\R)$, we deduce that $\norm{b_k}_{H^{-N}(\R)} \leq C''_ND_k|\sigma|^{-N}$. With the case $|\sigma| \leq 1$, we obtain $\norm{b_k}_{H^{-N}(\R)} \leq C'''_ND_k(1+|\sigma|)^{-N}$ for any $\sigma \in \R$. By H\"older's inequality with the exponents $\frac{N}{N-J}$ and $\frac{N}{J}$ on the Fourier side, we have
$$
\norm{b_k}_{H^{-J}(\R)}^2
= \frac{1}{2\pi}\int_\R |\hat{b}_k|^{2(1-\frac{J}{N})}\big((1+\xi^2)^{-N}|\hat{b}_k|^2\big)^{\frac{J}{N}} \d \xi
\leq \norm{b_k}_{\L^2(\R)}^{2(1-\frac{J}{N})}\norm{b_k}_{H^{-N}(\R)}^{\frac{2J}{N}}.
$$
We conclude that $\norm{b_k}_{H^{-J}(\R)} \leq C_{N,J}D_k(1+|\sigma|)^{-J}$.

\emph{Step 5: summation.} We have $D_k \leq 2^{\frac{k}{2}}2^N$ for $k \leq 0$, and $D_k \leq 2^{\frac{k}{2}}2^{(k+1)N}\e^{-2^{k-1}\cos\theta}$ for $k \geq 0$. Since $\cos\theta > 0$, the series $\sum_{k \in \Z} D_k$ converges. By Steps 2, 3 and 4, we obtain $|g_\sigma(t)| \leq \e^{-\theta|\sigma|}\norm{m}_{\theta;J}C_{N,J}(1+|\sigma|)^{-J}\sum_k D_k$, uniformly in $t > 0$. This proves \eqref{mellin}.
\end{proof}

\subsection{Proof of the upper estimates of Theorem \ref{thm:multiplier}}
\label{subsec:proof-multiplier}

\begin{lemma}
\label{lemma:Mellin-inversion}
Let $0 < \theta < \frac{\pi}{2}$, $J \geq 0$ and $m \in H^\infty(\Sigma_\theta;J)$. For any $\lambda > 0$, we have
\begin{equation}
\label{Mellin-inversion}
m(\lambda)
= \frac{2^{\frac{1}{2}}}{\pi\Gamma(\frac{3}{2})}\int_\R \widetilde{g_\sigma}(\lambda)\lambda^{\i\sigma} \d \sigma,
\end{equation}
where $\widetilde{g_\sigma}$ is defined by \eqref{def-Laplace} with $M = g_\sigma$, and where the integral converges absolutely.
\end{lemma}

\begin{proof}
Fix $t > 0$ and consider the function $F_t(u) \ov{\mathrm{def}}{=} (t\e^u)^{\frac{1}{2}}\e^{-t\e^u}m(\e^u)$ on $\R$. It is continuous since $m$ is holomorphic on $\Sigma_\theta$, and it is integrable since $|F_t(u)| \leq \norm{m}_\infty(t\e^u)^{\frac{1}{2}}\e^{-t\e^u}$. With the change of variables $\lambda = \e^u$, we have $g_\sigma(t) = \int_\R F_t(u)\e^{-\i\sigma u} \d u = \widehat{F_t}(\sigma)$. By \eqref{mellin}, this Fourier transform is integrable on $\R$. By the Fourier inversion theorem, we obtain $F_t(u) = \frac{1}{2\pi}\int_\R g_\sigma(t)\e^{\i\sigma u} \d \sigma$ for any $u \in \R$, that is
$$
\int_\R g_\sigma(t)\lambda^{\i\sigma} \d \sigma
= 2\pi(t\lambda)^{\frac{1}{2}}\e^{-t\lambda}m(\lambda),
\quad \lambda > 0.
$$
Multiply both sides by $\lambda\e^{-t\lambda}$ and integrate over $t \in (0,\infty)$. By \eqref{mellin}, we have
$$
\int_\R \int_0^\infty |g_\sigma(t)|\lambda\e^{-t\lambda} \d t \d \sigma
\leq \int_\R \sup_{t > 0}|g_\sigma(t)| \d \sigma
< \infty.
$$
Hence Fubini's theorem applies, and the left-hand side becomes $\int_\R \widetilde{g_\sigma}(\lambda)\lambda^{\i\sigma} \d \sigma$. On the right-hand side, we have
$$
2\pi m(\lambda)\lambda^{\frac{3}{2}}\int_0^\infty t^{\frac{1}{2}}\e^{-2t\lambda} \d t
= 2\pi m(\lambda)\lambda^{\frac{3}{2}}\frac{\Gamma(\frac{3}{2})}{(2\lambda)^{\frac{3}{2}}}
= \pi 2^{-\frac{1}{2}}\Gamma\Big(\frac{3}{2}\Big)m(\lambda).
$$
This proves \eqref{Mellin-inversion}.
\end{proof}

\begin{proof}[of the upper estimates in Theorem \ref{thm:multiplier}]
Let $1 < r < \infty$ with $r \neq 2$ and $J > \frac{3}{2}$. We put $p \ov{\mathrm{def}}{=} \max\{r,r^*\}$ and $q \ov{\mathrm{def}}{=} p^* = \min\{r,r^*\}$, so that $p > 2$ and $r \in \{p,q\}$. Recall that $\theta_r = \theta_p = \theta_q$ by \eqref{angles}.

\emph{The case $r = p > 2$ for ordinary norms.} Let $(\e^{-tA})_{t \geq 0}$ be a trace-symmetric quantum Markov semigroup on $M_n$ and let $m \in H^\infty(\Sigma_{\theta_p};J)$ with an assigned value $m(0)$. By Lemma \ref{lemma:Mellin-inversion} with $\theta = \theta_p$, and since the spectral calculus of $A$ is a finite sum, we have
$$
m(A)(I-P_0)
= \sum_{\lambda > 0} m(\lambda)P_\lambda
= \frac{2^{\frac{1}{2}}}{\pi\Gamma(\frac{3}{2})}\int_\R \widetilde{g_\sigma}(A)A^{\i\sigma}(I-P_0) \d \sigma,
$$
where we used $\widetilde{g_\sigma}(0) = 0$. The integrand is a continuous function of $\sigma$ with values in the finite-dimensional space of linear maps on $M_n$, by dominated convergence applied at each eigenvalue $\lambda > 0$. By Proposition \ref{prop:Laplace}, Proposition \ref{prop:imaginary} and \eqref{mellin}, we have
$$
\bnorm{\widetilde{g_\sigma}(A)A^{\i\sigma}(I-P_0)}_{S^p_n \to S^p_n}
\leq 2C_p\eta_0^{-1}\sup_{t > 0}|g_\sigma(t)| \cdot C^{\mathrm{im}}_p(1+|\sigma|)^{\frac{1}{2}}\e^{\theta_p|\sigma|}
\leq C(1+|\sigma|)^{\frac{1}{2}-J}\norm{m}_{\theta_p;J},
$$
where $C$ depends only on $p$, $J$, $\chi$ and $\psi$. Since $J > \frac{3}{2}$, the function $\sigma \mapsto (1+|\sigma|)^{\frac{1}{2}-J}$ is integrable on $\R$. Hence $\norm{m(A)(I-P_0)}_{S^p_n \to S^p_n} \leq C'\norm{m}_{\theta_p;J}$. Since $m(A) = m(A)(I-P_0)+m(0)P_0$ and $P_0$ is a contraction on $S^p_n$ by Lemma \ref{lemma:QMS}, we obtain
\begin{equation}
\label{ordinary-estimate}
\norm{m(A)}_{S^p_n \to S^p_n}
\leq C'\norm{m}_{\theta_p;J}+|m(0)|.
\end{equation}

\emph{The case $r = q < 2$ for ordinary norms.} Recall that $\theta_q = \theta_p$. For $m \in H^\infty(\Sigma_{\theta_p};J)$, put $m^\#(z) \ov{\mathrm{def}}{=} \ovl{m(\ovl{z})}$ for $z \in \Sigma_{\theta_p}$ and $m^\#(0) \ov{\mathrm{def}}{=} \ovl{m(0)}$. The function $m^\#$ is bounded and holomorphic on $\Sigma_{\theta_p}$. Since the projections $P_\lambda$ are orthogonal and the eigenvalues $\lambda$ are real, we have $m(A)^\dagger = \sum_\lambda \ovl{m(\lambda)}P_\lambda = m^\#(A)$. For $x > 0$ and $R > 0$, the boundary values satisfy $m^\#(R\e^{\pm \i\theta_p}x) = \ovl{m(R\e^{\mp \i\theta_p}x)}$. Since $\psi$ is real and $\norm{\ovl{g}}_{H^J(\R)} = \norm{g}_{H^J(\R)}$, we obtain $\norm{m^\#}_{\theta_p;J} = \norm{m}_{\theta_p;J}$, the two terms of the sum \eqref{boundary} being exchanged. By \eqref{norm-adjoint} and \eqref{ordinary-estimate}, we obtain $\norm{m(A)}_{S^q_n \to S^q_n} = \norm{m^\#(A)}_{S^p_n \to S^p_n} \leq C'\norm{m}_{\theta_p;J}+|m(0)|$.

\emph{Complete boundedness.} Let $r \in \{p,q\}$ and $k \geq 1$. By Lemma \ref{lemma:QMS}, the family $(\Id_{M_k} \ot \e^{-tA})_{t \geq 0}$ is a trace-symmetric quantum Markov semigroup on $M_{kn}$ with $m(\Id_{M_k} \ot A) = \Id_{M_k} \ot m(A)$. Since the previous estimates are uniform over all dimensions and all such semigroups, we obtain $\norm{\Id_{M_k} \ot m(A)}_{S^r_{kn} \to S^r_{kn}} \leq C'\norm{m}_{\theta_r;J}+|m(0)|$. By \eqref{cb-amplification}, we obtain $\norm{m(A)}_{\cb(S^r_n)} \leq C'\norm{m}_{\theta_r;J}+|m(0)| \leq \max\{C',1\}\big(\norm{m}_{\theta_r;J}+|m(0)|\big)$. This proves \eqref{main-estimate} with $C_{r,J} \ov{\mathrm{def}}{=} \max\{C',1\}$.

\emph{The case $r = 2$.} Let $m \co [0,\infty) \to \Cbb$ be a bounded Borel function and $k \geq 1$. The operator $\Id_{M_k} \ot A$ is selfadjoint on the Hilbert space $S^2_{kn}$, hence $\norm{m(\Id_{M_k} \ot A)}_{S^2_{kn} \to S^2_{kn}} = \max_{\lambda \in \sigma(A)} |m(\lambda)| \leq \max\{\sup_{\lambda > 0}|m(\lambda)|,|m(0)|\}$. By \eqref{cb-amplification} with $r = 2$, we obtain the last assertion of Theorem \ref{thm:multiplier}.

\emph{Larger sectors.} Let $\theta_r < \theta < \frac{\pi}{2}$ and $m \in H^\infty(\Sigma_\theta)$. We apply \eqref{main-estimate} with $J = 2$ to the restriction of $m$ to $\Sigma_{\theta_r}$. By Lemma \ref{lemma:Cauchy} below, applied with $\theta_r$ in place of $\theta$ and $\theta$ in place of $\theta'$, we have $\norm{m}_{\theta_r;2} \leq C_{\theta_r,\theta,2}\sup_{\Sigma_\theta}|m|$. With \eqref{main-estimate}, we obtain the second assertion of Theorem \ref{thm:multiplier} with the constant $C_{r,\theta} \ov{\mathrm{def}}{=} C_{r,2}\max\{C_{\theta_r,\theta,2},1\}$.
\end{proof}

\begin{lemma}
\label{lemma:Cauchy}
Let $0 < \theta < \theta' < \frac{\pi}{2}$ and let $J \geq 0$. There exists a constant $C_{\theta,\theta',J}$, depending also on $\psi$, such that for any bounded holomorphic function $m$ on $\Sigma_{\theta'}$, we have $\norm{m}_{\theta;J} \leq C_{\theta,\theta',J}\sup_{\Sigma_{\theta'}}|m|$.
\end{lemma}

\begin{proof}
Fix an integer $N \geq J$ and put $\varepsilon_0 \ov{\mathrm{def}}{=} \frac{1}{2}\sin(\theta'-\theta)$. Let $R > 0$ and $x \in [\frac{1}{4},4]$, and put $z \ov{\mathrm{def}}{=} R\e^{\i\theta}x$. The distance from $z$ to the boundary of $\Sigma_{\theta'}$ is $|z|\sin(\theta'-\theta)$, hence the closed disc of center $z$ and radius $\varepsilon_0|z|$ is contained in $\Sigma_{\theta'}$. By the Cauchy estimates, we have $|m^{(l)}(z)| \leq l!(\varepsilon_0|z|)^{-l}\sup_{\Sigma_{\theta'}}|m|$ for any $l \geq 0$. Hence, for any $0 \leq l \leq N$, the derivative of order $l$ of the function $x \mapsto m(R\e^{\i\theta}x)$ is $(R\e^{\i\theta})^lm^{(l)}(R\e^{\i\theta}x)$, whose modulus is at most $l!(\varepsilon_0x)^{-l}\sup|m| \leq l!(\frac{4}{\varepsilon_0})^l\sup|m|$. Since $\psi$ is smooth and supported in $(\frac{1}{4},4)$, the function $\psi(\cdot)m(R\e^{\i\theta}\cdot)$ has its derivatives of order at most $N$ bounded by $C\sup|m|$, with $C$ independent of $R$, and it is supported in $(\frac{1}{4},4)$. Hence its $H^N(\R)$-norm, and a fortiori its $H^J(\R)$-norm, is bounded by $C'\sup|m|$. The same argument applies to the ray of angle $-\theta$. In this situation, the boundary values on the rays of angles $\pm\theta$ are the values of $m$ itself.
\end{proof}

\section{Sharpness of the uniform angle}
\label{sec:sharpness}

In this section, we prove the third assertion of Theorem \ref{thm:multiplier}. Fix $1 < r < \infty$ with $r \neq 2$ and $0 < \theta < \theta_r$. Since $\theta < \theta_r = \frac{\pi}{2}-\phi_r$, we can choose $\phi$ with
\begin{equation}
\label{choice-phi-sharp}
\phi_r < \phi < \frac{\pi}{2}-\theta.
\end{equation}

\paragraph{A two-point semigroup}
The following two-point semigroup is a classical example in the study of analyticity angles, see \cite{Kri11}. Let $U_{\flip} \ov{\mathrm{def}}{=} \begin{bmatrix} 0 & 1 \\ 1 & 0 \end{bmatrix} \in M_2$ and consider the map $\Ad U_{\flip} \co M_2 \to M_2$, $x \mapsto U_{\flip}xU_{\flip}$. We put
$$
A_{\flip}
\ov{\mathrm{def}}{=} \frac{1}{2}\big(\Id_{M_2}-\Ad U_{\flip}\big).
$$
Since $(\Ad U_{\flip})^2 = \Id_{M_2}$, we have $A_{\flip}^2 = A_{\flip}$, hence for any $z \in \Cbb$
\begin{equation}
\label{flip-semigroup}
\e^{-zA_{\flip}}
= \Id_{M_2}+(\e^{-z}-1)A_{\flip}
= \frac{1+\e^{-z}}{2}\Id_{M_2}+\frac{1-\e^{-z}}{2}\Ad U_{\flip}.
\end{equation}
For $t \geq 0$, the map $\e^{-tA_{\flip}}$ is a convex combination of the unital completely positive maps $\Id_{M_2}$ and $\Ad U_{\flip}$, hence it is unital and completely positive. Since $\la U_{\flip}xU_{\flip},y \ra = \Tr(U_{\flip}xU_{\flip}y^*) = \Tr(x(U_{\flip}yU_{\flip})^*) = \la x,U_{\flip}yU_{\flip} \ra$, the semigroup $(\e^{-tA_{\flip}})_{t \geq 0}$ is trace-symmetric. For any $h \in \Cbb$, consider the diagonal matrix $x_h \ov{\mathrm{def}}{=} \diag(1+h,1-h)$. We have $U_{\flip}x_hU_{\flip} = \diag(1-h,1+h)$, hence $A_{\flip}(x_h) = \diag(h,-h)$ and, by \eqref{flip-semigroup},
\begin{equation}
\label{flip-action}
\e^{-zA_{\flip}}(x_h)
= x_h+(\e^{-z}-1)\diag(h,-h)
= x_{\e^{-z}h},
\quad z \in \Cbb.
\end{equation}

\paragraph{Second-order expansion of the norm}
For any $h \in \Cbb$, we put
$$
\Upsilon(h)
\ov{\mathrm{def}}{=} \frac{1}{2}\big(|1+h|^r+|1-h|^r\big)
= \frac{1}{2}\norm{x_h}_r^r.
$$
Write $h = u+\i v$ with $u,v \in \R$. We have $|1 \pm h|^2 = 1+w_\pm$ with $w_\pm \ov{\mathrm{def}}{=} \pm 2u+u^2+v^2$. For $|h| \leq \frac{1}{4}$, we have $|w_\pm| \leq \frac{9}{16}$, and the Taylor expansion $(1+w)^{\frac{r}{2}} = 1+\frac{r}{2}w+\frac{r(r-2)}{8}w^2+O_r(|w|^3)$ gives
\begin{align*}
\frac{1}{2}\sum_\pm (1+w_\pm)^{\frac{r}{2}}
&= 1+\frac{r}{2}(u^2+v^2)+\frac{r(r-2)}{8} \cdot \frac{w_+^2+w_-^2}{2}+O_r(|h|^3) \\
&= 1+\frac{r}{2}(u^2+v^2)+\frac{r(r-2)}{2}u^2+O_r(|h|^3),
\end{align*}
since $\frac{w_+^2+w_-^2}{2} = 4u^2+(u^2+v^2)^2$. We put
\begin{equation}
\label{expansion-N}
\Upsilon_2(h)
\ov{\mathrm{def}}{=} \frac{r}{2}\big((r-1)u^2+v^2\big)
\quad \text{and} \quad
\Upsilon_4(h)
\ov{\mathrm{def}}{=} \Upsilon(h)-1-\Upsilon_2(h).
\end{equation}
The function $\Upsilon$ is real analytic on the disc $|h| < 1$ and even, hence its Taylor expansion at zero contains no term of odd degree. By the previous computation, its Taylor polynomial of degree three at zero is $1+\Upsilon_2$. Consequently, the function $\Upsilon_4$ is real analytic on the disc $|h| < 1$ and all its partial derivatives of order at most three vanish at zero. Taylor's formula with integral remainder of order four for $\Upsilon_4$, and of order three for its first partial derivatives, on the compact disc $|h| \leq \frac{1}{4}$, gives a constant $C_r$ such that $|\Upsilon_4(h)| \leq C_r|h|^4$ and $|\nabla\Upsilon_4(h)| \leq C_r|h|^3$ for $|h| \leq \frac{1}{4}$.

\paragraph{Growth at a fixed complex time}
For $h \in \Cbb$ with $0 < |h| \leq \frac{1}{8}$, consider the function $\nu(t) \ov{\mathrm{def}}{=} \Upsilon(\e^{-t\e^{\i\phi}}h)$ for $t \geq 0$ small. The curve $t \mapsto h(t) \ov{\mathrm{def}}{=} \e^{-t\e^{\i\phi}}h$ satisfies $h'(t) = -\e^{\i\phi}h(t)$, hence $|h'(0)| = |h|$. Writing $-\e^{\i\phi}h = -(u\cos\phi-v\sin\phi)-\i(u\sin\phi+v\cos\phi)$, we obtain from \eqref{expansion-N}
\begin{align*}
\nu'(0)
&= -r(r-1)u(u\cos\phi-v\sin\phi)-rv(u\sin\phi+v\cos\phi)+O_r(|h|^4) \\
&= -r\Big(\big((r-1)u^2+v^2\big)\cos\phi-(r-2)uv\sin\phi\Big)+O_r(|h|^4).
\end{align*}
Now, we choose $u = \epsi$ and $v = \sgn(r-2)\sqrt{r-1}\epsi$ with $\epsi > 0$. Then $(r-1)u^2+v^2 = 2(r-1)\epsi^2$ and $(r-2)uv = |r-2|\sqrt{r-1}\epsi^2$, hence
$$
\nu'(0)
= r\sqrt{r-1}\epsi^2\cos(\phi)\Big(|r-2|\tan\phi-2\sqrt{r-1}\Big)+O_r(\epsi^4).
$$
Recall that $\cos\phi_r = |1-\frac{2}{r}|$ and $\sin\phi_r = \frac{2\sqrt{r-1}}{r}$, so that $\tan\phi_r = \frac{2\sqrt{r-1}}{|r-2|}$. By \eqref{choice-phi-sharp}, we have $\tan\phi > \tan\phi_r$, hence the last parenthesis is positive. For $\epsi$ small enough, we deduce that $\nu'(0) > 0$. Since $\nu$ is differentiable, there exists $t_0 > 0$ with $\nu(t_0) > \nu(0)$. With \eqref{flip-action}, we conclude that
\begin{equation}
\label{ratio-b}
b
\ov{\mathrm{def}}{=} \frac{\norm{\e^{-t_0\e^{\i\phi}A_{\flip}}(x_h)}_r}{\norm{x_h}_r}
= \bigg(\frac{\nu(t_0)}{\nu(0)}\bigg)^{\frac{1}{r}}
> 1.
\end{equation}
This ratio does not depend on the normalization of the trace.

\begin{proof}[of the third assertion of Theorem \ref{thm:multiplier}]
For any integer $l \geq 1$, consider $M_2^{\ot l} = M_{2^l}$ and the operator
$$
A_{\flip,l}
\ov{\mathrm{def}}{=} \sum_{k=1}^l \Id_{M_2}^{\ot(k-1)} \ot A_{\flip} \ot \Id_{M_2}^{\ot(l-k)}.
$$
The summands commute, hence $\e^{-zA_{\flip,l}} = (\e^{-zA_{\flip}})^{\ot l}$ for any $z \in \Cbb$. In particular, for $t \geq 0$, the map $\e^{-tA_{\flip,l}}$ is unital and completely positive as a tensor product of such maps, and it is trace-symmetric for the trace of $M_{2^l}$. Indeed, for any linear maps $S_1,\ldots,S_l$ on $M_2$ which are selfadjoint for the pairing \eqref{pairing}, and any $x_k,y_k \in M_2$, we have $\la (S_1 \ot \cdots \ot S_l)(x_1 \ot \cdots \ot x_l),y_1 \ot \cdots \ot y_l \ra = \prod_{k=1}^l \la S_kx_k,y_k \ra = \prod_{k=1}^l \la x_k,S_ky_k \ra$, and the elementary tensors span $M_{2^l}$. Thus $(\e^{-tA_{\flip,l}})_{t \geq 0}$ is a trace-symmetric quantum Markov semigroup on $M_{2^l}$.

Consider the function $m(z) \ov{\mathrm{def}}{=} \exp(-t_0\e^{\i\phi}z)$ on $\Cbb$. For any $z \in \Sigma_\theta$, we have $|\arg z+\phi| < \theta+\phi < \frac{\pi}{2}$ by \eqref{choice-phi-sharp}, hence $|m(z)| = \exp(-t_0|z|\cos(\phi+\arg z)) \leq 1$. Moreover $m(0) = 1$, and the spectral calculus gives $m(A_{\flip,l}) = \e^{-t_0\e^{\i\phi}A_{\flip,l}} = (\e^{-t_0\e^{\i\phi}A_{\flip}})^{\ot l}$. Since the singular values of a tensor product of matrices are the products of their singular values, we have $\norm{y_1 \ot \cdots \ot y_l}_r = \prod_k \norm{y_k}_r$. With \eqref{ratio-b}, we obtain
$$
\norm{m(A_{\flip,l})}_{S^r_{2^l} \to S^r_{2^l}}
\geq \frac{\norm{(\e^{-t_0\e^{\i\phi}A_{\flip}}(x_h))^{\ot l}}_r}{\norm{x_h^{\ot l}}_r}
= b^l
\xrightarrow[l \to \infty]{} \infty,
$$
whereas $\sup_{\Sigma_\theta}|m|+|m(0)| \leq 2$. Hence no estimate $\norm{m(A)}_{S^r_n \to S^r_n} \leq C(\sup_{\Sigma_\theta}|m|+|m(0)|)$ can hold uniformly over all dimensions and all trace-symmetric quantum Markov semigroups.
\end{proof}

\begin{remark}
\normalfont
The function $m$ of the previous proof is bounded and holomorphic on the sector $\Sigma_{\theta''}$ for any $\theta < \theta'' < \frac{\pi}{2}-\phi$. By Lemma \ref{lemma:Cauchy}, its boundary norm $\norm{m}_{\theta;J}$ is finite for any $J \geq 0$, and it does not depend on $l$. Hence even the boundary Sobolev estimate of the form \eqref{main-estimate} fails uniformly at any angle $0 < \theta < \theta_r$.
\end{remark}

\section{Applications and approximation}
\label{sec:applications}

\subsection{Time-dependent generators}
\label{subsec:path}

\begin{cor}
\label{cor:path}
Let $p > 2$, $q = \frac{p}{p-1}$, $0 < \eta \leq \frac{\phi_p}{2}$ and $\tau_0 > 0$. Let $t \mapsto A(t)$ be a continuous map from $[0,\tau_0]$ into the space of linear maps on $M_n$ such that, for any $t$, the operator $-A(t)$ is the generator of a trace-symmetric quantum Markov semigroup on $M_n$. Let $\varphi \co [0,\tau_0] \to \R$ be a continuous function with $|\varphi(t)| \leq \phi_p-\eta$ for any $t$. Let $u,v \co [0,\tau_0] \to M_n$ be the solutions of the linear differential equations
$$
u'(t)
= -\e^{\i\varphi(t)}A(t)u(t),
\quad
v'(t)
= -\e^{-\i\varphi(t)}A(t)v(t).
$$
Then, with the constant $C_p$ of Theorem \ref{thm:embedding}, we have
\begin{equation}
\label{path-estimate}
\int_0^{\tau_0} \big|\la A(t)u(t),v(t) \ra\big| \d t
\leq C_p\eta^{-1}\norm{u(0)}_p\norm{v(0)}_q.
\end{equation}
\end{cor}

\begin{proof}
Let $Q$ be the function of Theorem \ref{thm:main} associated with $\eta$. It does not depend on the semigroup nor on the angle. The functions $u$ and $v$ are of class $C^1$, and $(u'(t),v'(t)) = -R_{\varphi(t)}(A(t)(u(t),v(t)))$. By Proposition \ref{prop:generator-inequality} applied at each time $t$ with the generator $-A(t)$ and the angle $\varphi(t)$, we obtain
$$
\frac{\d}{\d t}Q(u(t),v(t))
= -DQ(u(t),v(t))\big[R_{\varphi(t)}(A(t)(u(t),v(t)))\big]
\leq -c_p\eta\big|\la A(t)u(t),v(t) \ra\big|.
$$
Integrating on $[0,\tau_0]$ and using $Q \geq 0$, we obtain $c_p\eta\int_0^{\tau_0} |\la A(t)u(t),v(t) \ra| \d t \leq Q(u(0),v(0))$. For any $\lambda > 0$, the functions $\lambda u$ and $\lambda^{-1}v$ solve the same linear equations with initial values $\lambda u(0)$ and $\lambda^{-1}v(0)$, by uniqueness of the solutions of linear differential equations with continuous coefficients. The normalization at the end of the proof of Theorem \ref{thm:embedding} gives \eqref{path-estimate}.
\end{proof}

\subsection{Schur multipliers}
\label{subsec:Schur}

Let $\cal{X}$ be a countable set. We denote by $S^r(\ell^2_{\cal{X}})$ the Schatten class on the Hilbert space $\ell^2_{\cal{X}}$, equipped with its canonical operator space structure \cite{Pis98}, and by $(e_{ij})_{i,j \in \cal{X}}$ its matrix units. For any finite subset $F \subset \cal{X}$, we identify $M_F \ov{\mathrm{def}}{=} \Span\{e_{ij} : i,j \in F\}$ with the matrix algebra $M_{|F|}$.

\begin{cor}
\label{cor:schur}
Let $(d_{ij})_{i,j \in \cal{X}}$ be a real symmetric array with $d_{ii} = 0$ for any $i \in \cal{X}$ such that, for any $t > 0$ and any finite subset $F \subset \cal{X}$, the matrix $[\e^{-td_{ij}}]_{i,j \in F}$ is positive semidefinite. Let $1 < r < \infty$ with $r \neq 2$, let $J > \frac{3}{2}$ and let $m \in H^\infty(\Sigma_{\theta_r};J)$ with an assigned value $m(0)$. Then the Schur multiplier $\cal{M}_m \co e_{ij} \mapsto m(d_{ij})e_{ij}$ extends to a completely bounded map on $S^r(\ell^2_{\cal{X}})$ with
$$
\norm{\cal{M}_m}_{\cb(S^r(\ell^2_{\cal{X}}))}
\leq C_{r,J}\big(\norm{m}_{\theta_r;J}+|m(0)|\big),
$$
where $C_{r,J}$ is the constant of Theorem \ref{thm:multiplier}.
\end{cor}

\begin{proof}
For any $i,j$, the positivity of the matrix $\begin{bmatrix} 1 & \e^{-td_{ij}} \\ \e^{-td_{ij}} & 1 \end{bmatrix}$ gives $\e^{-td_{ij}} \leq 1$, hence $d_{ij} \geq 0$. Thus $m(d_{ij})$ is well-defined, using the assigned value $m(0)$ when $d_{ij} = 0$.

Fix a finite subset $F \subset \cal{X}$ and $t \geq 0$. Consider the Schur multiplier $T_t \co M_F \to M_F$, $[x_{ij}] \mapsto [\e^{-td_{ij}}x_{ij}]$. Since $K \ov{\mathrm{def}}{=} [\e^{-td_{ij}}]_{i,j \in F}$ is positive semidefinite, we can write $K = \sum_k \xi_k\xi_k^*$ with vectors $\xi_k \in \Cbb^F$, hence $T_t(x) = \sum_k \diag(\xi_k)x\diag(\xi_k)^*$, which shows that $T_t$ is completely positive. It is unital since $d_{ii} = 0$. We have $T_{t+t'} = T_tT_{t'}$, and the map $t \mapsto T_t$ is continuous. Since the coefficients $\e^{-td_{ij}}$ are real, we have $\la T_t(x),y \ra = \sum_{i,j} \e^{-td_{ij}}x_{ij}\ovl{y_{ij}} = \la x,T_t(y) \ra$. Hence $(T_t)_{t \geq 0}$ is a trace-symmetric quantum Markov semigroup on $M_F$. Each matrix unit $e_{ij}$ is an eigenvector of its generator with $A(e_{ij}) = d_{ij}e_{ij}$, hence $m(A)$ is the restriction of $\cal{M}_m$ to $M_F$. By Theorem \ref{thm:multiplier}, we obtain $\norm{\cal{M}_m|_{M_F}}_{\cb(S^r_F)} \leq C_{r,J}(\norm{m}_{\theta_r;J}+|m(0)|)$.

The finitely supported matrices are dense in $S^r(\ell^2_{\cal{X}})$ since $1 < r < \infty$, and each of them belongs to some $M_F$. Hence $\cal{M}_m$ extends to a bounded map on $S^r(\ell^2_{\cal{X}})$ with the same bound. For the complete boundedness, we use \eqref{Pisier-cb} with both operator spaces equal to $S^r(\ell^2_{\cal{X}})$, and the complete isometry $S^r_k[S^r(\ell^2_{\cal{X}})] = S^r(\Cbb^k \ot_2 \ell^2_{\cal{X}})$ of \cite[Theorem 1.9 p.~25]{Pis98}. The finitely supported elements are dense in the last space, and on $M_k \ot M_F$, the map $\Id_{M_k} \ot \cal{M}_m$ is bounded by the previous estimate at the matrix level $k$.
\end{proof}

\begin{remark}
\label{rem:Schoenberg}
\normalfont
By a classical theorem of Schoenberg, the hypothesis of Corollary \ref{cor:schur} on the real symmetric array $(d_{ij})$ with zero diagonal means that this array is conditionally negative definite, that is $\sum_{i,j \in F} c_i\ovl{c_j}d_{ij} \leq 0$ for any finite subset $F \subset \cal{X}$ and any complex numbers $(c_i)_{i \in F}$ with $\sum_{i \in F} c_i = 0$. For related results on the functional calculus of Schur multipliers, see \cite{JMX06}.
\end{remark}

\begin{example}
\label{example:Gaussian}
\normalfont
Let $\cal{X} = \Z$ and $d_{ij} \ov{\mathrm{def}}{=} (i-j)^2$. For any $t > 0$ and any finite subset $F \subset \Z$, we have
$$
\e^{-t(i-j)^2}
= \e^{-ti^2}\e^{-tj^2}\sum_{k \geq 0} \frac{(2t)^k}{k!}i^kj^k.
$$
Each matrix $[i^kj^k]_{i,j \in F}$ is positive semidefinite of rank one, hence the series is positive semidefinite, and the congruence by the positive diagonal matrix $\diag(\e^{-ti^2})_{i \in F}$ preserves positivity. Hence Corollary \ref{cor:schur} applies to the Gaussian Schur multipliers $e_{ij} \mapsto m((i-j)^2)e_{ij}$.
\end{example}

\subsection{A finite approximation principle}
\label{subsec:approximation}

Let $\cal{M}$ be a von Neumann algebra equipped with a normal semifinite faithful trace $\tau$, and let $\L^r(\cal{M})$ be the associated noncommutative $\L^r$-spaces. We use the pairing $\la x,y \ra \ov{\mathrm{def}}{=} \tau(xy^*)$ and the following standard facts of tracial noncommutative integration. For any $1 < r < \infty$ and any $z \in \L^2(\cal{M})$, we have
\begin{equation}
\label{duality-semifinite}
\norm{z}_{\L^r(\cal{M})}
= \sup\big\{|\la z,y \ra| : y \in \L^2(\cal{M}) \cap \L^{r^*}(\cal{M}),\ \norm{y}_{\L^{r^*}(\cal{M})} \leq 1\big\},
\end{equation}
where the left-hand side is infinite if $z \notin \L^r(\cal{M})$. The space $\L^2(\cal{M}) \cap \L^r(\cal{M})$ is dense in $\L^r(\cal{M})$. A trace-preserving conditional expectation onto a von Neumann subalgebra on which the trace is semifinite is a contraction on each $\L^r$-space. For any integer $k \geq 1$, we equip $M_k \ot \cal{M}$ with the trace $\Tr \ot \tau$.

\paragraph{Hypotheses}
Let $(T_t)_{t \geq 0}$ be a family of maps on $\cal{M}$ satisfying the following conditions.
\begin{enumerate}
\item[(H1)] Each $T_t$ is a normal unital completely positive map with $T_0 = \Id_{\cal{M}}$ and $T_{t+t'} = T_tT_{t'}$.

\item[(H2)] For any $k \geq 1$, the maps $\Id_{M_k} \ot T_t$ induce a strongly continuous semigroup of selfadjoint contractions on $\L^2(M_k \ot \cal{M})$ and contractions on $\L^r(M_k \ot \cal{M})$ for any $1 \leq r \leq \infty$.
\end{enumerate}
We denote by $A_2$ the positive selfadjoint operator on $\L^2(\cal{M})$ such that $T_t = \e^{-tA_2}$ on $\L^2(\cal{M})$, and by $P_0$ the orthogonal projection onto its kernel. For any bounded Borel function $m$ on $[0,\infty)$, the operator $m(A_2)$ is defined by the spectral theorem.

\begin{prop}
\label{prop:approx}
Suppose that (H1) and (H2) hold and that there exists an increasing net $(e_\iota)$ of projections of $\cal{M}$ with $\tau(e_\iota) < \infty$, converging strongly to $I$, such that for each $\iota$, the algebra $e_\iota\cal{M}e_\iota$ admits a net $(\cal{A}_\kappa)$ of unital finite-dimensional $*$-subalgebras with trace-preserving conditional expectations $\E_\kappa \co e_\iota\cal{M}e_\iota \to \cal{A}_\kappa$ converging strongly to the identity on $\L^2(e_\iota\cal{M}e_\iota)$. Let $1 < r < \infty$ with $r \neq 2$, let $J > \frac{3}{2}$ and let $m \in H^\infty(\Sigma_{\theta_r};J)$ with an assigned value $m(0)$. Then there exists a constant $C > 0$, depending only on $r$, $J$, $\chi$ and $\psi$, such that for any $k \geq 1$ and any $x \in \L^2(M_k \ot \cal{M}) \cap \L^r(M_k \ot \cal{M})$, we have
$$
\bnorm{(\Id_{M_k} \ot m(A_2))(x)}_{\L^r(M_k \ot \cal{M})}
\leq C\big(\norm{m}_{\theta_r;J}+|m(0)|\big)\norm{x}_{\L^r(M_k \ot \cal{M})}.
$$
For $r = 2$, the operator $m(A_2)$ has norm at most $\max\{\sup_{\lambda > 0}|m(\lambda)|,|m(0)|\}$ on $\L^2(\cal{M})$ for any bounded Borel function $m$ on $[0,\infty)$.
\end{prop}

The hypothesis of Proposition \ref{prop:approx} holds in particular if $\cal{M}$ is the weak closure of an increasing union of unital finite-dimensional $*$-subalgebras with trace-preserving conditional expectations converging strongly to the identity on $\L^2(\cal{M})$ and if $\tau$ is finite. We state the approximation requirements separately in order to distinguish the spectral multiplier assertion from an identification of sectorial calculi, which we do not claim. The proof uses the following elementary facts.

\begin{lemma}
\label{lemma:limits}
Let $(\cal{N},\tau)$ be a von Neumann algebra with a normal semifinite faithful trace and let $1 < r < \infty$.
\begin{enumerate}
\item Let $(Y_i)$ be a net of bounded operators on $\L^2(\cal{N})$ converging strongly to a bounded operator $Y$. Suppose that $\norm{Y_ix}_r \leq K\norm{x}_r$ for any $i$ and any $x \in \L^2(\cal{N}) \cap \L^r(\cal{N})$. Then $\norm{Yx}_r \leq K\norm{x}_r$ for any $x \in \L^2(\cal{N}) \cap \L^r(\cal{N})$.

\item Let $(X_i)$ be a net of positive selfadjoint operators on $\L^2(\cal{N})$ with $\norm{X_i} \leq c$, converging strongly to an operator $X$. Then $g(X_i) \to g(X)$ strongly for any continuous function $g$ on $[0,c]$.

\item Let $B$ be a positive selfadjoint operator on $\L^2(\cal{N})$ and let $(g_k)_{k \geq 1}$ be a sequence of Borel functions on $[0,\infty)$, uniformly bounded, converging pointwise to a function $g$. Then $g_k(B) \to g(B)$ strongly.
\end{enumerate}
\end{lemma}

\begin{proof}
1. For any $y \in \L^2(\cal{N}) \cap \L^{r^*}(\cal{N})$, we have $|\la Yx,y \ra| = \lim_i |\la Y_ix,y \ra| \leq K\norm{x}_r\norm{y}_{r^*}$. We conclude with \eqref{duality-semifinite}.

2. The limit $X$ is positive selfadjoint with $\norm{X} \leq c$, so the spectra of all these operators are contained in $[0,c]$. For any polynomial $\pi$, we have $\pi(X_i) \to \pi(X)$ strongly, since products of uniformly bounded strongly convergent nets converge strongly. For $\epsi > 0$, choose a polynomial $\pi$ with $\sup_{[0,c]}|g-\pi| \leq \epsi$. Then $\norm{g(X_i)-\pi(X_i)} \leq \epsi$ and $\norm{g(X)-\pi(X)} \leq \epsi$, which gives the assertion.

3. For any $x \in \L^2(\cal{N})$, the spectral theorem gives $\norm{g_k(B)x-g(B)x}_2^2 = \int_{[0,\infty)} |g_k-g|^2 \d\mu_x$, where $\mu_x$ is the finite spectral measure of $x$. This tends to zero by the dominated convergence theorem, which applies since $(g_k)$ is a sequence.
\end{proof}

\begin{proof}[of Proposition \ref{prop:approx}]
The case $r = 2$ follows from the spectral theorem. We fix $r \neq 2$ and put $\theta \ov{\mathrm{def}}{=} \theta_r$. Throughout the proof, we consider the matrix level $k = 1$. For a general level $k$, the hypotheses hold for the algebra $M_k \ot \cal{M}$ with the trace $\Tr \ot \tau$, the maps $\Id_{M_k} \ot T_t$, the projections $I_k \ot e_\iota$, the algebras $M_k \ot \cal{A}_\kappa$ and the conditional expectations $\Id_{M_k} \ot \E_\kappa$, and the generator on $\L^2(M_k \ot \cal{M}) = M_k \ot \L^2(\cal{M})$ is $\Id_{M_k} \ot A_2$. Hence the case of level $k$ follows from the case of level one applied to these data.

\emph{Step 1: regularized symbols.} For any integer $j \geq 1$, consider the function
$$
m_j(z)
\ov{\mathrm{def}}{=} m(z)\frac{z}{z+j^{-1}}\frac{j}{j+z},
\quad z \in \Sigma_\theta,
\quad m_j(0) \ov{\mathrm{def}}{=} 0.
$$
It is bounded and holomorphic on $\Sigma_\theta$, continuous on $[0,\infty)$, and $m_j(\lambda) \to m(\lambda)$ for any $\lambda > 0$. We claim that $\norm{m_j}_{\theta;J} \leq C_J\norm{m}_{\theta;J}$ with $C_J$ independent of $j$. Let $R > 0$ and let $\zeta \ov{\mathrm{def}}{=} R\e^{\pm \i\theta}x$ with $x \in [\frac{1}{8},8]$. Since $\Re\zeta > 0$, we have $|\zeta+c| \geq \max\{|\zeta|,c\}$ for any $c > 0$. For any integer $l \geq 0$, we have
$$
\frac{\d^l}{\d x^l}\frac{c}{\zeta+c}
= \frac{(-1)^ll!c(R\e^{\pm \i\theta})^l}{(\zeta+c)^{l+1}},
\quad
\bigg|\frac{\d^l}{\d x^l}\frac{c}{\zeta+c}\bigg|
\leq l!\frac{c}{|\zeta+c|}\Big(\frac{R}{|\zeta|}\Big)^l
\leq l!8^l,
$$
since $|\zeta| = Rx \geq \frac{R}{8}$. With $\frac{z}{z+j^{-1}} = 1-\frac{j^{-1}}{z+j^{-1}}$ and $c = j^{-1}$, and with $\frac{j}{j+z}$ and $c = j$, we see that all derivatives of order at most $N$ of the two factors, as functions of $x \in [\frac{1}{8},8]$, are bounded uniformly in $j$ and $R$. Recall the function $\psi_2$ fixed at the beginning of Section \ref{subsec:Mellin-estimate}, and let $\varrho_{j,R}$ be the product of $\psi_2$ with the two factors. Choose an integer $N > J+1$. By $N$ integrations by parts, the Fourier transforms of the functions $\varrho_{j,R}$ satisfy $\int_\R (1+|\xi|)^J|\widehat{\varrho_{j,R}}(\xi)| \d \xi \leq C$ uniformly in $j$ and $R$. Since $\psi(\cdot)m_j(R\e^{\pm \i\theta}\cdot) = \varrho_{j,R} \cdot \psi(\cdot)m(R\e^{\pm \i\theta}\cdot)$, the inequality $(1+|\xi|)^J \leq 2^J(1+|\xi-\xi'|)^J(1+|\xi'|)^J$ and Young's convolution inequality give $\norm{\psi m_j(R\e^{\pm \i\theta}\cdot)}_{H^J(\R)} \leq C'\norm{\psi m(R\e^{\pm \i\theta}\cdot)}_{H^J(\R)}$. This proves the claim.

\emph{Step 2: finite-dimensional tracial algebras.} Let $\cal{A}$ be a finite-dimensional von Neumann algebra with a faithful trace $\tau_{\cal{A}}$, and let $V \co \cal{A} \to \cal{A}$ be a unital completely positive map which is selfadjoint for $\tau_{\cal{A}}$. Fix $s > 0$. We claim that
\begin{equation}
\label{finite-dim-bound}
\bnorm{m_j\big(\tfrac{I-V}{s}\big)}_{\L^r(\cal{A}) \to \L^r(\cal{A})}
\leq C\norm{m}_{\theta;J}
\end{equation}
with $C$ depending only on $r$, $J$, $\chi$ and $\psi$. Multiplying $\tau_{\cal{A}}$ by a positive constant changes all $\L^r$-norms by the same factor and does not change operator norms. Hence we can assume $\tau_{\cal{A}}(I) = 1$.

We first prove the analogue of \eqref{finite-dim-bound} on the hyperfinite $\mathrm{II}_1$ factor $\cal{R} \ov{\mathrm{def}}{=} \ovl{\bigotimes}_{k \geq 1}(M_2,\frac{1}{2}\Tr)$, the infinite tensor product with respect to the normalized traces, equipped with its normalized trace $\tau$. Let $V_{\cal{R}}$ be a normal unital completely positive map on $\cal{R}$ which is selfadjoint for $\tau$. We have $\tau(V_{\cal{R}}(x)) = \tau(xV_{\cal{R}}(I)^*) = \tau(x)$. The Kadison--Schwarz inequality $V_{\cal{R}}(x)^*V_{\cal{R}}(x) \leq V_{\cal{R}}(x^*x)$, proved in Lemma \ref{lemma:Schwarz} for matrix algebras and valid with the same proof for unital completely positive maps on any von Neumann algebra, gives $\norm{V_{\cal{R}}(x)}_2 \leq \norm{x}_2$. Thus $V_{\cal{R}}$ induces a selfadjoint contraction on $\L^2(\cal{R})$, and $\frac{I-V_{\cal{R}}}{s}$ is a positive selfadjoint operator of norm at most $\frac{2}{s}$. The same argument applies to all the unital completely positive maps below which are selfadjoint for a finite trace. Put $\cal{A}_l \ov{\mathrm{def}}{=} M_2^{\ot l} \ot I$ and let $\E_l$ be the trace-preserving conditional expectation onto $\cal{A}_l$. By density of the finite tensors, $\E_l \to \Id$ strongly on $\L^2(\cal{R})$. The map $V_l \ov{\mathrm{def}}{=} \E_lV_{\cal{R}}|_{\cal{A}_l}$ is a unital completely positive map on $\cal{A}_l = M_{2^l}$, selfadjoint for the normalized trace. Its Poisson semigroup
$$
\e^{-t\frac{I-V_l}{s}}
= \e^{-\frac{t}{s}}\sum_{i \geq 0} \frac{t^i}{s^ii!}V_l^i,
\quad t \geq 0,
$$
is a convex combination of unital completely positive maps, hence a trace-symmetric quantum Markov semigroup on $M_{2^l}$. By Theorem \ref{thm:multiplier} and Step 1, we have $\norm{m_j(\frac{I-V_l}{s})}_{S^r_{2^l} \to S^r_{2^l}} \leq C_{r,J}C_J\norm{m}_{\theta;J}$, since $m_j(0) = 0$. The normalization of the trace does not change this operator norm. Since $m_j(0) = 0$, the operator $m_j(\E_l\frac{I-V_{\cal{R}}}{s}\E_l)$ on $\L^2(\cal{R})$ is equal to $m_j(\frac{I-V_l}{s})\E_l$, which is bounded on $\L^r(\cal{R})$ by $C_{r,J}C_J\norm{m}_{\theta;J}$, since $\E_l$ is a contraction on $\L^r(\cal{R})$ and $\L^r(\cal{A}_l)$ is isometrically contained in $\L^r(\cal{R})$. The operators $\E_l\frac{I-V_{\cal{R}}}{s}\E_l$ are positive with norm at most $\frac{2}{s}$ and converge strongly to $\frac{I-V_{\cal{R}}}{s}$. By Lemma \ref{lemma:limits}, we obtain \eqref{finite-dim-bound} for $V_{\cal{R}}$ on $\cal{R}$.

Now, we return to a general finite-dimensional algebra $\cal{A} = \bigoplus_{i=1}^{i_0} M_{n_i}$ with $\tau_{\cal{A}} = \sum_i \alpha_i\frac{1}{n_i}\Tr_{n_i}$, where $\alpha_i > 0$ and $\sum_i \alpha_i = 1$. The factor $\cal{R}$ contains a diffuse abelian von Neumann subalgebra on which the trace induces a nonatomic probability measure. Hence there exist pairwise orthogonal projections $f_{i,a} \in \cal{R}$, $1 \leq i \leq i_0$, $1 \leq a \leq n_i$, with sum $I$ and with $\tau(f_{i,a}) = \frac{\alpha_i}{n_i}$. In the finite factor $\cal{R}$, projections with the same trace are equivalent. Choose partial isometries $w_{i,a}$ with $w_{i,a}^*w_{i,a} = f_{i,1}$ and $w_{i,a}w_{i,a}^* = f_{i,a}$, and put $\epsi^{(i)}_{ab} \ov{\mathrm{def}}{=} w_{i,a}w_{i,b}^*$. These matrix units define a unital $*$-homomorphism $\pi \co \cal{A} \to \cal{R}$ with $\tau \circ \pi = \tau_{\cal{A}}$. Let $\E_\pi$ be the trace-preserving conditional expectation onto $\pi(\cal{A})$ and put $V_{\cal{R}} \ov{\mathrm{def}}{=} \pi \circ V \circ \pi^{-1} \circ \E_\pi$. This map is normal, unital and completely positive. For any $x,y \in \cal{R}$, since $\E_\pi$ is selfadjoint for the trace and $V$ is selfadjoint for $\tau_{\cal{A}}$, we have
$$
\tau\big(V_{\cal{R}}(x)y^*\big)
= \tau_{\cal{A}}\big(V(\pi^{-1}\E_\pi x)(\pi^{-1}\E_\pi y)^*\big)
= \tau_{\cal{A}}\big((\pi^{-1}\E_\pi x)V(\pi^{-1}\E_\pi y)^*\big)
= \tau\big(xV_{\cal{R}}(y)^*\big).
$$
By the previous case, \eqref{finite-dim-bound} holds for $V_{\cal{R}}$ on $\L^r(\cal{R})$. The subspace $\L^2(\pi(\cal{A}))$ is invariant under the selfadjoint operator $\frac{I-V_{\cal{R}}}{s}$, whose restriction to it is $\pi \circ \frac{I-V}{s} \circ \pi^{-1}$. Hence $m_j(\frac{I-V_{\cal{R}}}{s})$ restricts to $\pi \circ m_j(\frac{I-V}{s}) \circ \pi^{-1}$. Since $\pi$ is isometric from $\L^r(\cal{A})$ onto $\L^r(\pi(\cal{A})) \subset \L^r(\cal{R})$, we obtain \eqref{finite-dim-bound}.

\emph{Step 3: finite corners.} Fix $\iota$, put $e \ov{\mathrm{def}}{=} e_\iota$, and fix $s > 0$. We put $d_e \ov{\mathrm{def}}{=} e-eT_s(e)e$. Since $0 \leq T_s(e) \leq T_s(I) = I$, we have $0 \leq d_e \leq e$. Consider the map $V_e \co e\cal{M}e \to e\cal{M}e$ defined by
\begin{equation}
\label{def-Ve}
V_e(x)
\ov{\mathrm{def}}{=} eT_s(x)e+\frac{\tau(d_ex)}{\tau(d_e)}d_e,
\end{equation}
where the last term is omitted if $d_e = 0$. The map $x \mapsto eT_s(x)e$ is completely positive, and $x \mapsto \tau(d_ex)d_e$ is completely positive as the product of the positive functional $y \mapsto \tau(d_ey)$ with the positive element $d_e$. Moreover $V_e(e) = eT_s(e)e+d_e = e$, since $\tau(d_ee) = \tau(d_e)$. For any $x,y \in e\cal{M}e$, we have $\tau(eT_s(x)ey^*) = \tau(T_s(x)y^*) = \tau(xT_s(y)^*) = \tau(x(eT_s(y)e)^*)$ and $\tau(d_ex)\tau(d_ey^*) = \tau(x\ovl{\tau(d_ey)}d_e)$, since $d_e$ is selfadjoint. Hence $V_e$ is a normal unital completely positive map on the finite von Neumann algebra $e\cal{M}e$, selfadjoint for the restriction of $\tau$. For each $\kappa$, the map $V_\kappa \ov{\mathrm{def}}{=} \E_\kappa V_e|_{\cal{A}_\kappa}$ is a unital completely positive map on $\cal{A}_\kappa$, selfadjoint for the trace, and by Step 2, the operator $m_j(\frac{I-V_\kappa}{s})$ is bounded on $\L^r(\cal{A}_\kappa)$ by $C\norm{m}_{\theta;J}$. As in Step 2, we have $m_j(\E_\kappa\frac{I-V_e}{s}\E_\kappa) = m_j(\frac{I-V_\kappa}{s})\E_\kappa$, and Lemma \ref{lemma:limits} gives
$$
\bnorm{m_j\big(\tfrac{I-V_e}{s}\big)}_{\L^r(e\cal{M}e) \to \L^r(e\cal{M}e)}
\leq C\norm{m}_{\theta;J}.
$$

\emph{Step 4: removal of the corners.} Denote by $P_e$ the map $x \mapsto exe$, which is the orthogonal projection of $\L^2(\cal{M})$ onto $\L^2(e\cal{M}e)$ and a contraction on $\L^r(\cal{M})$. The operator $X_e \ov{\mathrm{def}}{=} \frac{I-V_e}{s}P_e$ on $\L^2(\cal{M})$, where $V_e$ acts on $\L^2(e\cal{M}e)$, is positive with norm at most $\frac{2}{s}$. Since $m_j(0) = 0$, we have $m_j(X_e) = m_j(\frac{I-V_e}{s})P_e$, which is bounded on $\L^r(\cal{M})$ by $C\norm{m}_{\theta;J}$ by Step 3. We claim that $V_eP_e \to T_s$ strongly on $\L^2(\cal{M})$ along the net $(e_\iota)$. For any $z \in \L^2(\cal{M})$, we have $\norm{z-eze}_2 \leq \norm{(I-e)z}_2+\norm{z(I-e)}_2$. The left and right actions of $\cal{M}$ on $\L^2(\cal{M})$ are normal, and $I-e$ decreases to zero strongly along the net. Hence $\norm{(I-e)z}_2^2 = \la (I-e)z,z \ra \to 0$ and $\norm{z(I-e)}_2^2 = \la z(I-e),z \ra \to 0$, so that $\norm{z-eze}_2 \to 0$. Consequently
\begin{align*}
\norm{eT_s(eze)e-T_s(z)}_2
&\leq \norm{eT_s(eze-z)e}_2+\norm{eT_s(z)e-T_s(z)}_2 \\
&\leq \norm{eze-z}_2+\norm{eT_s(z)e-T_s(z)}_2
\to 0.
\end{align*}
For the second term of \eqref{def-Ve}, put $\varpi(x) \ov{\mathrm{def}}{=} \frac{\tau(d_ex)}{\tau(d_e)}d_e$ for $x \in e\cal{M}e$. By the Cauchy--Schwarz inequality, $|\tau(d_ex)| = |\la xd_e^{\frac{1}{2}},d_e^{\frac{1}{2}} \ra| \leq \tau(d_e^{\frac{1}{2}}x^*xd_e^{\frac{1}{2}})^{\frac{1}{2}}\tau(d_e)^{\frac{1}{2}}$. Since $\tau(d_e^2) \leq \tau(d_e)$, we obtain
$$
\norm{\varpi(x)}_2^2
= \frac{|\tau(d_ex)|^2\tau(d_e^2)}{\tau(d_e)^2}
\leq \tau\big(d_e^{\frac{1}{2}}x^*xd_e^{\frac{1}{2}}\big),
$$
and in particular $\norm{\varpi(x)}_2 \leq \norm{x}_2$. Let $x \in \cal{M}$ with $x = e'xe'$ for a projection $e' \in \cal{M}$ with $\tau(e') < \infty$. Then $x^*x = e'x^*xe' \leq \norm{x}^2e'$, hence $(exe)^*(exe) = ex^*exe \leq ex^*xe \leq \norm{x}^2ee'e$. Since $d_e^{\frac{1}{2}} = d_e^{\frac{1}{2}}e = ed_e^{\frac{1}{2}}$, we deduce that $d_e^{\frac{1}{2}}(exe)^*(exe)d_e^{\frac{1}{2}} \leq \norm{x}^2d_e^{\frac{1}{2}}e'd_e^{\frac{1}{2}}$. With $g_e \ov{\mathrm{def}}{=} I-T_s(e) = T_s(I-e)$, we obtain
$$
\norm{\varpi(exe)}_2^2
\leq \norm{x}^2\tau\big(d_e^{\frac{1}{2}}e'd_e^{\frac{1}{2}}\big)
= \norm{x}^2\tau(e'eg_eee')
\leq \norm{x}^2\Big(\tau(e'g_ee')^{\frac{1}{2}}+\norm{(I-e)e'}_2\Big)^2,
$$
where we used $d_e = eg_ee$, $\tau(e'eg_eee') = \norm{g_e^{\frac{1}{2}}ee'}_2^2$, $ee' = e'-(I-e)e'$ and $\norm{g_e^{\frac{1}{2}}} \leq 1$. As $e$ increases to $I$, the operators $T_s(I-e)$ decrease to zero in the weak* topology by normality of $T_s$, hence $\tau(e'g_ee') \to 0$, since $y \mapsto \tau(e'ye')$ is a normal positive functional on $\cal{M}$. Moreover $\norm{(I-e)e'}_2^2 = \tau(e'(I-e)e') \to 0$ for the same reason. Since such elements $x$ are dense in $\L^2(\cal{M})$ and the maps $\varpi \circ P_e$ are uniformly bounded, we deduce that $\varpi(P_ez) \to 0$ for any $z \in \L^2(\cal{M})$. This proves the claim. Consequently, $X_e \to \frac{I-T_s}{s}$ strongly. By Lemma \ref{lemma:limits}, we obtain $\norm{m_j(\frac{I-T_s}{s})x}_r \leq C\norm{m}_{\theta;J}\norm{x}_r$ for any $x \in \L^2(\cal{M}) \cap \L^r(\cal{M})$.

\emph{Step 5: conclusion.} By the spectral theorem, $m_j(\frac{I-T_s}{s}) = g_s(A_2)$ with $g_s(\lambda) \ov{\mathrm{def}}{=} m_j(\frac{1-\e^{-s\lambda}}{s})$. For the sequence $s_l \ov{\mathrm{def}}{=} \frac{1}{l}$, $l \geq 1$, we have $g_{s_l}(\lambda) \to m_j(\lambda)$ as $l \to \infty$ for any $\lambda \geq 0$, and these functions are bounded by $\sup|m|$. By Lemma \ref{lemma:limits}, we obtain $\norm{m_j(A_2)x}_r \leq C\norm{m}_{\theta;J}\norm{x}_r$. As $j \to \infty$, we have $m_j(\lambda) \to m(\lambda)$ for $\lambda > 0$ and $m_j(0) = 0$, hence $m_j(A_2) \to m(A_2)(I-P_0)$ strongly. Moreover $P_0$ is the strong limit of the sequence $(T_l)_{l \geq 1}$ by the third point of Lemma \ref{lemma:limits}, applied to the functions $\lambda \mapsto \e^{-l\lambda}$, which converge pointwise to the indicator function of $\{0\}$. Hence $P_0$ is bounded on $\L^r(\cal{M})$ by one, by the first point of Lemma \ref{lemma:limits} and (H2). Since $m(A_2) = m(A_2)(I-P_0)+m(0)P_0$, we obtain the assertion with $C$ replaced by $\max\{C,1\}$.
\end{proof}

\section{A limitation of the power correction and open questions}
\label{sec:questions}

\subsection{The power correction}
\label{subsec:power-correction}

The scale integral in \eqref{cor} avoids an obstruction which appears for a correction given by a single power. Let $p > 2$, $q = \frac{p}{p-1}$ and put $\alpha \ov{\mathrm{def}}{=} 1-\frac{2}{p}$. For any $Z,W \in M_n$, we put
\begin{equation}
\label{def-power-correction}
\cal{P}_p(Z,W)
\ov{\mathrm{def}}{=} \frac{1}{2}\sum_{(U,V) \in \{(Z,W),(Z^*,W^*)\}} \Tr\Big(|U|^2\big(|U|^p+|V|^q\big)^\alpha\Big),
\end{equation}
where both terms of the sum are counted, even when they coincide. If $Z$ and $W$ are invertible, the matrix $|U|^p+|V|^q$ is positive definite for each of the two pairs $(U,V)$, and the maps $U \mapsto |U|^p = (U^*U)^{\frac{p}{2}}$, $V \mapsto |V|^q = (V^*V)^{\frac{q}{2}}$ and $y \mapsto y^\alpha$ are of class $C^2$ on the relevant open sets of matrices by Lemma \ref{lemma:DK}, applied on open intervals of $(0,\infty)$ containing the spectra. Hence the function $\cal{P}_p$ is of class $C^2$ on the open set of pairs of invertible matrices. In the case $p = 4$, we have $\alpha = \frac{1}{2}$, and the expression under the trace is a quartic square-root expression.

\begin{prop}
\label{prop:failure}
Let $p > 4$ and $q = \frac{p}{p-1}$. For any constant $M \geq 0$, there exist invertible matrices $Z,W \in M_2$ and matrices $a,b \in M_2$ such that, with $h \ov{\mathrm{def}}{=} (a,b)$, we have
$$
D^2\cal{P}_p(Z,W)[h,h]
< -M\big(\cal{E}_p(Z;a)+\cal{E}_q(W;b)\big).
$$
\end{prop}

\begin{proof}
Put $\varrho \ov{\mathrm{def}}{=} \frac{p}{2}$, so that $\varrho > 2$, $p = 2\varrho$ and $\alpha = 1-\frac{1}{\varrho} \in (\frac{1}{2},1)$. Consider the matrices
$$
J_0
\ov{\mathrm{def}}{=}
\begin{bmatrix}
0 & 1 \\
1 & 0
\end{bmatrix}
\quad \text{and} \quad
E_{22}
\ov{\mathrm{def}}{=}
\begin{bmatrix}
0 & 0 \\
0 & 1
\end{bmatrix}.
$$
We have $J_0^2 = I$ and $J_0E_{22}+E_{22}J_0 = J_0$. For any $0 < t \leq \frac{1}{2}$, we put
\begin{equation}
\label{choice-failure}
Z
\ov{\mathrm{def}}{=} tJ_0,
\quad
W
\ov{\mathrm{def}}{=} \diag(1,t^{p-1}),
\quad
a
\ov{\mathrm{def}}{=} E_{22},
\quad
b
\ov{\mathrm{def}}{=} uJ_0
\quad \text{with} \quad
u
\ov{\mathrm{def}}{=} -t^{\varrho-1}.
\end{equation}

\emph{Step 1: reduction to a function of one variable.} For any real number $s$, the matrices $Z+sa$ and $W+sb$ are selfadjoint, and $\det(Z+sa) = -t^2 \neq 0$. The matrix $W+sb = \begin{bmatrix} 1 & su \\ su & t^{p-1} \end{bmatrix}$ is positive definite if $s^2u^2 < t^{p-1}$. For such $s$, the two terms of the sum \eqref{def-power-correction} at the pair $(Z+sa,W+sb)$ coincide, and we obtain
$$
\cal{F}(s)
\ov{\mathrm{def}}{=} \cal{P}_p(Z+sa,W+sb)
= \Tr\big(K(s)f_\alpha(\Omega(s))\big),
$$
where
\begin{gather*}
K(s)
\ov{\mathrm{def}}{=} (Z+sa)^2,
\quad
P(s)
\ov{\mathrm{def}}{=} K(s)^{\varrho},
\quad
Y(s)
\ov{\mathrm{def}}{=} (W+sb)^q, \\
\Omega(s)
\ov{\mathrm{def}}{=} P(s)+Y(s)
\quad \text{and} \quad
f_\alpha(y)
\ov{\mathrm{def}}{=} y^\alpha.
\end{gather*}
Here we used $|Z+sa|^2 = K(s)$ and $|Z+sa|^p = K(s)^{\frac{p}{2}} = P(s)$. By the chain rule, we have $D^2\cal{P}_p(Z,W)[h,h] = \cal{F}''(0)$. In the same way, we have $F_p(Z+sa) = \Tr P(s)$ and $F_q(W+sb) = \Tr Y(s)$, hence
\begin{equation}
\label{energies-trace}
\cal{E}_p(Z;a)
= \Tr P''(0)
\quad \text{and} \quad
\cal{E}_q(W;b)
= \Tr Y''(0).
\end{equation}
In the sequel, all derivatives are taken at $s = 0$, and we write $K = K(0)$, $K' = K'(0)$, and so on.

\emph{Step 2: the first variable.} We have
$$
K(s)
= t^2J_0^2+st(J_0E_{22}+E_{22}J_0)+s^2E_{22}^2
= t^2I+stJ_0+s^2E_{22}.
$$
Hence $K = t^2I$, $K' = tJ_0$ and $K'' = 2E_{22}$. Put $N(s) \ov{\mathrm{def}}{=} stJ_0+s^2E_{22}$. For $|s|$ small enough, we have $\norm{N(s)} < t^2$, and the binomial series gives
$$
P(s)
= t^{2\varrho}\Big(I+\frac{N(s)}{t^2}\Big)^{\varrho}
= t^p\sum_{j=0}^\infty \binom{\varrho}{j}t^{-2j}N(s)^j.
$$
Since $N(0) = 0$, only the terms $j = 1$ and $j = 2$ contribute to the first two derivatives at $s = 0$. Using $N'(0) = tJ_0$, $N''(0) = 2E_{22}$ and $\frac{\d^2}{\d s^2}N(s)^2|_{s=0} = 2N'(0)^2 = 2t^2I$, we obtain
\begin{equation}
\label{P-derivatives}
\begin{split}
P'
&= t^p \cdot \varrho t^{-2} \cdot tJ_0
= \varrho t^{p-1}J_0, \\
P''
&= t^p\Big(\varrho t^{-2} \cdot 2E_{22}+\frac{\varrho(\varrho-1)}{2}t^{-4} \cdot 2t^2I\Big)
= t^{p-2}\big(\varrho(\varrho-1)I+2\varrho E_{22}\big).
\end{split}
\end{equation}
In particular $P''$ is a positive diagonal matrix and $\Tr P'' = t^{p-2}(2\varrho(\varrho-1)+2\varrho) = 2\varrho^2t^{p-2}$.

\emph{Step 3: the second variable.} Consider the function $g(y) \ov{\mathrm{def}}{=} y^q$ on $(0,\infty)$ and put
$$
\lambda_1
\ov{\mathrm{def}}{=} 1,
\quad
\lambda_2
\ov{\mathrm{def}}{=} t^{p-1},
\quad
d
\ov{\mathrm{def}}{=} 1-t^{p-1}
\quad \text{and} \quad
\Lambda_t
\ov{\mathrm{def}}{=} g^{[1]}(\lambda_1,\lambda_2)
= \frac{1-t^{(p-1)q}}{1-t^{p-1}}
= \frac{1-t^p}{d},
$$
where we used $(p-1)q = p$. The matrix $W = \diag(\lambda_1,\lambda_2)$ is diagonal in the canonical basis and the direction $b = uJ_0$ has the entries $b_{11} = b_{22} = 0$ and $b_{12} = b_{21} = u$. By \eqref{DK-1}, we have $Y' = u\Lambda_tJ_0$. By \eqref{DK-2}, the diagonal entries of $Y''$ are
$$
(Y'')_{11}
= 2g^{[2]}(\lambda_1,\lambda_2,\lambda_1)u^2
\quad \text{and} \quad
(Y'')_{22}
= 2g^{[2]}(\lambda_2,\lambda_1,\lambda_2)u^2,
$$
and the off-diagonal entries vanish, since $b_{11} = b_{22} = 0$. By the symmetry of $g^{[2]}$, we have $g^{[2]}(\lambda_1,\lambda_2,\lambda_1) = g^{[2]}(\lambda_1,\lambda_1,\lambda_2)$ and $g^{[2]}(\lambda_2,\lambda_1,\lambda_2) = g^{[2]}(\lambda_1,\lambda_2,\lambda_2)$. By \eqref{divided-2-quotient} and $g^{[1]}(\lambda,\lambda) = g'(\lambda)$, using $g'(1) = q$ and $g'(t^{p-1}) = qt^{(p-1)(q-1)} = qt$, we obtain
\begin{equation}
\label{Y-derivatives}
Y'
= u\Lambda_tJ_0
\quad \text{and} \quad
Y''
= \frac{2u^2}{d}\diag(q-\Lambda_t,\Lambda_t-qt).
\end{equation}
Since $g$ is convex, its second divided differences are nonnegative by \eqref{divided-2}. Hence $Y''$ is a positive diagonal matrix, and $\Tr Y'' = \frac{2u^2}{d}(q-qt) = \frac{2qt^{p-2}(1-t)}{1-t^{p-1}} \leq 2qt^{p-2}$, where we used $u^2 = t^{2\varrho-2} = t^{p-2}$ and $1-t \leq 1-t^{p-1}$.

\emph{Step 4: the energies.} By \eqref{energies-trace}, Step 2 and Step 3, we obtain
\begin{equation}
\label{energies-failure}
\cal{E}_p(Z;a)+\cal{E}_q(W;b)
= \Tr \Omega''
\leq Bt^{p-2},
\quad \text{where} \quad
B
\ov{\mathrm{def}}{=} 2\varrho^2+2q.
\end{equation}

\emph{Step 5: the matrix $\Omega$.} At $s = 0$, we have $P = t^pI$ and $Y = \diag(1,t^{(p-1)q}) = \diag(1,t^p)$. Hence
$$
\Omega
= \diag(\mu_1,\mu_2)
\quad \text{with} \quad
\mu_1
\ov{\mathrm{def}}{=} 1+t^p
\quad \text{and} \quad
\mu_2
\ov{\mathrm{def}}{=} 2t^p.
$$
Moreover $\Omega' = VJ_0$ with $V \ov{\mathrm{def}}{=} \varrho t^{p-1}+u\Lambda_t$, and $\Omega'' = P''+Y''$ is a positive diagonal matrix. Finally, we put
$$
\Delta
\ov{\mathrm{def}}{=} f_\alpha^{[1]}(\mu_1,\mu_2)
= \frac{(1+t^p)^\alpha-(2t^p)^\alpha}{1-t^p}.
$$

\emph{Step 6: the second derivative of $\cal{F}$.} The product rule gives
$$
\cal{F}''(0)
= \Tr\big(K''f_\alpha(\Omega)\big)+2\Tr\Big(K'\frac{\d}{\d s}f_\alpha(\Omega(s))\Big)+\Tr\Big(K\frac{\d^2}{\d s^2}f_\alpha(\Omega(s))\Big)
\ov{\mathrm{def}}{=} H_1+H_2+H_3.
$$
We compute these three terms.
\begin{enumerate}
\item We have $H_1 = 2\Tr(E_{22}f_\alpha(\Omega)) = 2f_\alpha(\mu_2) = 2(2t^p)^\alpha = 2^{1+\alpha}t^{p-2}$, since $p\alpha = p-2$. Hence $H_1 \leq 4t^{p-2}$.

\item By \eqref{DK-1}, we have $\frac{\d}{\d s}f_\alpha(\Omega(s))|_{s=0} = \Delta VJ_0$. Hence $H_2 = 2\Tr(tJ_0 \cdot \Delta VJ_0) = 2t\Delta V\Tr(J_0^2) = 4t\Delta V$.

\item Since $K = t^2I$, we have $H_3 = t^2\frac{\d^2}{\d s^2}\Tr f_\alpha(\Omega(s))|_{s=0}$. By the chain rule and \eqref{DK-trace}, we have
$$
\frac{\d^2}{\d s^2}\Tr f_\alpha(\Omega(s))\Big|_{s=0}
= \Tr\big(f_\alpha'(\Omega)\Omega''\big)+D^2(\Tr \circ \Phi_{f_\alpha})(\Omega)[\Omega',\Omega'].
$$
By \eqref{DK-trace-diagonal}, the second term is equal to $\sum_{i,j=1}^2 (f_\alpha')^{[1]}(\mu_i,\mu_j)|(\Omega')_{ij}|^2$. The function $f_\alpha'(y) = \alpha y^{\alpha-1}$ is decreasing on $(0,\infty)$, since $\alpha < 1$. Hence its divided differences are nonpositive, and this second term is nonpositive. Since $\Omega$ and $\Omega''$ are diagonal, we have $\Tr(f_\alpha'(\Omega)\Omega'') = f_\alpha'(\mu_1)(\Omega'')_{11}+f_\alpha'(\mu_2)(\Omega'')_{22}$. Since $\mu_1 \geq 1 \geq 2t^p = \mu_2$ and $f_\alpha'$ is decreasing, we have $f_\alpha'(\mu_1) \leq f_\alpha'(\mu_2) = \alpha(2t^p)^{\alpha-1} = \alpha2^{\alpha-1}t^{-2}$, where we used $p(\alpha-1) = -2$. Since the diagonal entries of $\Omega''$ are nonnegative, we deduce that
$$
H_3
\leq t^2f_\alpha'(\mu_2)\Tr \Omega''
= \alpha2^{\alpha-1}\Tr \Omega''
\leq \Tr \Omega''.
$$
\end{enumerate}

\emph{Step 7: estimates of $\Delta$ and $V$.} Since $(1+t^p)^\alpha \geq 1$, $0 < 1-t^p \leq 1$ and $2^\alpha t^{p-2} \leq 2t^{p-2} \leq 2 \cdot 2^{-2} = \frac{1}{2}$, where we used $t \leq \frac{1}{2}$ and $p-2 > 2$, we have
$$
\Delta
\geq (1+t^p)^\alpha-(2t^p)^\alpha
\geq 1-2^\alpha t^{p-2}
\geq \frac{1}{2}.
$$
Moreover $\Lambda_t \geq 1$, since $t^p \leq t^{p-1}$. With $u = -t^{\varrho-1}$ and $p-1 = (\varrho-1)+\varrho$, we obtain
$$
V
= \varrho t^{p-1}-t^{\varrho-1}\Lambda_t
\leq \varrho t^{p-1}-t^{\varrho-1}
= t^{\varrho-1}\big(\varrho t^{\varrho}-1\big).
$$
Suppose that $t^{\varrho} \leq \frac{1}{2\varrho}$. Then $V \leq -\frac{1}{2}t^{\varrho-1} < 0$, and with $\Delta \geq \frac{1}{2}$, we obtain $H_2 = 4t\Delta V \leq 4t \cdot \frac{1}{2} \cdot (-\frac{1}{2}t^{\varrho-1}) = -t^{\varrho}$.

\emph{Step 8: conclusion.} Suppose that $t \leq \frac{1}{2}$ and $t^{\varrho} \leq \frac{1}{2\varrho}$. By Steps 4, 6 and 7, we have
\begin{equation}
\label{upper-failure}
\cal{F}''(0)
= H_1+H_2+H_3
\leq 4t^{p-2}-t^{\varrho}+\cal{E}_p(Z;a)+\cal{E}_q(W;b).
\end{equation}
Let $M \geq 0$ and suppose that $\cal{F}''(0) \geq -M(\cal{E}_p(Z;a)+\cal{E}_q(W;b))$. By \eqref{upper-failure} and \eqref{energies-failure}, we obtain
$$
t^{\varrho}
\leq 4t^{p-2}+(1+M)\big(\cal{E}_p(Z;a)+\cal{E}_q(W;b)\big)
\leq \big(4+(1+M)B\big)t^{p-2}.
$$
Since $p-2 = 2\varrho-2$, dividing by $t^{\varrho}$ gives $1 \leq (4+(1+M)B)t^{\varrho-2}$. Now, we choose
$$
t
\ov{\mathrm{def}}{=} \frac{1}{2}\big(5+(1+M)B\big)^{-\frac{1}{\varrho-2}}.
$$
Then $t \leq \frac{1}{2}$, and $t^{\varrho-2} = 2^{-(\varrho-2)}(5+(1+M)B)^{-1} < (4+(1+M)B)^{-1}$, which contradicts the previous inequality. It remains to check the condition $t^{\varrho} \leq \frac{1}{2\varrho}$. Since $t < 1$ and $B \geq 2\varrho^2$, we have $t^{\varrho} \leq t^{\varrho-2} \leq \frac{1}{5+B} \leq \frac{1}{2\varrho^2} \leq \frac{1}{2\varrho}$. Consequently, for this value of $t$, we have $\cal{F}''(0) < -M(\cal{E}_p(Z;a)+\cal{E}_q(W;b))$. Since $\cal{F}''(0) = D^2\cal{P}_p(Z,W)[h,h]$, the proof is complete.
\end{proof}

\begin{remark}
\label{rem:failure}
\normalfont
In particular, for $p > 4$, there exists no constant $\gamma > 0$ such that the function $F_p+F_q+\gamma\cal{P}_p$ satisfies a lower bound of the form $D^2(F_p+F_q+\gamma\cal{P}_p)(Z,W)[h,h] \geq 0$ at all pairs of invertible matrices of $M_2$. Indeed, by \eqref{def-energy}, we have $D^2F_p(Z)[a,a]+D^2F_q(W)[b,b] = \cal{E}_p(Z;a)+\cal{E}_q(W;b)$, and Proposition \ref{prop:failure} with $M = \frac{1}{\gamma}$ gives invertible $Z,W$ and a direction $h$ at which $D^2(F_p+F_q+\gamma\cal{P}_p)(Z,W)[h,h] = \cal{E}_p(Z;a)+\cal{E}_q(W;b)+\gamma D^2\cal{P}_p(Z,W)[h,h] < 0$. Proposition \ref{prop:failure} concerns a specific correction. It places no restriction on Theorem \ref{thm:multiplier}.
\end{remark}

\paragraph{AI statement.}
The authors acknowledge having used a calculator.

\paragraph{Competing interests} The authors declare that they have no competing interests.

\paragraph{Data availability} No data sets were generated during this study.


{\footnotesize

\vspace{0.2cm}

\noindent C\'edric Arhancet\\
\noindent 6 rue Didier Daurat, 81000 Albi, France\\
URL: \href{http://sites.google.com/site/cedricarhancet}{https://sites.google.com/site/cedricarhancet}\\
cedric.arhancet@protonmail.com\\
ORCID: 0000-0002-5179-6972

\vspace{0.2cm}

\noindent Christoph Kriegler\\
Universit\'e Clermont Auvergne\\
CNRS\\
LMBP\\
F-63000 CLERMONT-FERRAND\\
FRANCE \\
URL: \href{https://lmbp.uca.fr/~kriegler/indexenglish.html}{https://lmbp.uca.fr/{\raise.17ex\hbox{$\scriptstyle\sim$}}\hspace{-0.1cm} kriegler/indexenglish.html}\\
christoph.kriegler@uca.fr \\
ORCID: 0000-0001-8120-6251
}

\end{document}